\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[unicode,breaklinks,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}

\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\ }

\newtheorem{hypothesis}{Hypothesis}

\title[Foulkes inequalities near a rectangle]{Foulkes inequalities near a rectangle}
\subjclass[2020]{Primary 05E05, 20G05}
\keywords{Plethysm, Foulkes' conjecture, symmetric powers, weight multiplicities}
\hypersetup{bookmarksdepth=2,pdftitle={Foulkes inequalities near a rectangle},pdfauthor={Mingchang Liu}}
\DeclareMathOperator{\SL}{SL}
\begin{document}
\begin{abstract}
For $a\le b$ and $\lambda\vdash ab$ let $S,T$ be the
multiplicities of $s_\lambda$ in $h_a[h_b]$ and $h_b[h_a]$.
For all sufficiently large $a$ we prove $S\le T$ when
$b-a=O(\log a)$ and $O(a\log a)$ boxes lie outside $(b^a)$,
with no restriction on their distribution. A repeated row
lets us describe each added factor by two horizontal strips.
For $b>a$ and $S>0$ we prove a superpolynomial lower bound
on $T/S$ when $\lambda_1\ge b+2a^{0.98}$, the median $\mu$ is
at least $2a^{1-10^{-6}}$, $(b-a)\mu=O(a\log a)$ and the
logarithmic spread is $O(\log a)$. We reduce the uniform
asymptotic conjecture to six hypotheses.
\end{abstract}
\maketitle

\section{Introduction}
For $1\le a\le b$ and $\lambda\vdash ab$ put
\[
 S=[s_\lambda]h_a[h_b],\qquad T=[s_\lambda]h_b[h_a].
\]
Foulkes \cite{Foulkes} conjectured that $S\le T$. For $a=1$ both sides are equal.
Suppose $a\ge2$. For the rectangle
$\lambda=(b^a)$, the Schur module on $a$ letters is
$\det^b$. Permuting the $a$ coordinates acts by $\sgn^b$,
so $S$ is one or zero according as $b$ is even or odd.
How many boxes can we move and still compare the two multiplicities?

Write $x_+=\max(x,0)$ and put
\[
 g=b-a,\qquad E=\sum_{i=1}^{a}(\lambda_i-b)_+ .
\]
The excess $E$ counts the boxes to the right of the rectangle.
For $\ell(\lambda)\le a$ it is also the number of boxes missing
from the rectangle. We impose this height bound whenever we
speak of moving boxes. If $\ell(\lambda)>a$ then $S=0$ by
Pieri's rule, and the comparison is automatic.

\begin{mainthm}[Bounded total excess]\label{main:excess}
For each $C>0$ and all sufficiently large $a$, we have
$[s_\lambda]h_a[h_b]\le [s_\lambda]h_b[h_a]$ for every
$\lambda\vdash ab$ satisfying
\[
        0\le b-a\le C\log a,\qquad E\le Ca\log a .
\]
\end{mainthm}

For example one can move all the boxes of $\lfloor\log a\rfloor$
rows to the top row at $b=a+1$. One can also move a few boxes
in each of many rows. These examples call for different arguments.
When the first row has a long overhang, we use it to distinguish
new positions after averaging over permutations. A short first
row can leave no such mark. We then complement in the width of
the diagram and estimate the projection onto a common space of
highest vectors.

\begin{proof}[Deduction of Theorem~\ref{main:excess} from the first-row estimates]
Equality holds for $g=0$. Increase $C$ to at least one and take
$\ell(\lambda)\le a$. Theorem~\ref{th:narrow} supplies a number
$\beta>0$ depending only on $C$. It gives the comparison when
$\lambda_1-b\le a^\beta$. In the complementary range apply
Proposition~\ref{prop:power} with $\epsilon=\beta$.
\end{proof}

We work over $\C$. Thus $S$ counts the copies of
$\mathbf S_\lambda V$ in $\Sym^a(\Sym^b V)$ for $\dim V\ge\ell(\lambda)$,
and $T$ counts them after interchanging $a$ and $b$. We follow
\cite{Mac,FH} for symmetric functions and representations,
\cite{Fulton} for tableaux and branching, and \cite{Eisenbud}
for the Koszul complex. We address the inequality of multiplicities.
Injectivity of the canonical map is a separate question
\cite[p.~93]{Howe}.

\topic{Earlier comparisons}
For fixed $a$, Brion \cite{Brion} proved the inequality for all
sufficiently large $b$. Quadratic stabilization of the Foulkes--Howe
map \cite{OpenAI,PengQ} gives a bound of order $a^2$ in that
direction. Several research drafts in the public repository
\texttt{Vandamnson/foulkes-research-results} have no named author.
Of these, \cite{Degrees,Groups} propose
successive sufficient bounds of order $a^{3/2}$ and $a(\log a)^2$
for ordinary multiplicities. In the other direction, Peng
\cite{Peng} gives a threshold on $a$ for each fixed dimension.
Our range includes adjacent degrees with the height growing as
fast as $a$. The strict comparison of \cite{Liu} concerns a
family in which a sufficiently large maximum part occurs in
all but logarithmically many rows of the larger rank. Theorem~\ref{main:excess}
allows arbitrary distributions of the excess and asserts a weak
inequality. For other restrictions on counterexamples see
\cite{Rows,Absolute,Thin}.

Two drafts treat nearby ranges uniformly in $a\le b$ for
large $b$. With $E$ as above, \cite[Corollary~2]{Moved}
proposes $E\le b+\sqrt b/(2\cdot10^6)$, and
\cite[Theorem~7]{Paired} proposes $\lambda_1\le b+2$.
At small gaps we also give a finite comparison by cofactors
(Lemma~\ref{cofactor}). The drafts \cite[Sections~8--9]{Lift}
and \cite[Theorem~2]{Surplus} cover gap one for $\lambda_a\ge2$
and gap two for $\lambda_a\ge6$, respectively. At gap two
the cofactor argument reaches $\lambda_a=5$ for $a\ge5$.

Theorem~\ref{main:excess} allows $E$ of order $a\log a$
with no bound on the length of an individual overhang beyond
the total excess. It requires $g=O(\log a)$.

\subsection{A quantitative comparison}
The second theorem permits a large first row even when a positive
fraction of the boxes lie outside the rectangle. Write $L=\log a$,
$\mu=\lambda_{\lfloor a/2\rfloor+1}$ and, padding by zeros, put
\[
 J_n=\sum_{i=1}^{\lfloor n/2\rfloor}
       \log\left(1+\frac{\lambda_i-\lambda_{n+1-i}}n\right)
 \qquad(n\ge a).
\]
Each opposite pair differing by at least $a$ contributes at
least $\log 2$ to $J_a$. Thus $J_a=O(L)$ permits only $O(L)$
such pairs, but even a row of quadratic size contributes only
logarithmically.

\begin{mainthm}[Two horizontal strips]\label{new}
Fix $B,C>0$. For all sufficiently large $a$ one has $T\ge S$ for $\lambda\vdash ab$ if
$g\ge1$ and
\begin{equation}\label{eq:central}
 J_a\le B L,\qquad \lambda_1\ge b+2a^{.98},\qquad
 \mu\ge2a^{1-10^{-6}},\qquad g\mu\le CaL .
\end{equation}
\end{mainthm}

The first-row condition can be dropped for the weak inequality,
by Corollary~\ref{unconditional-range} after the proof of
Theorem~\ref{main:excess}. With it, Corollary~\ref{cor:gain}
shows that, whenever $S>0$,
the ratio $T/S$ grows faster than any fixed power of $a$ in this range.
More precisely, $T\ge a^{.001\lceil a^{.005}\rceil}S$.
For even $a$ take $b=a+1$ and $\lambda=(2a,a^{a-1})$.
Then $J_a=\log 2$ and $\mu=a$. Here $S=1$, while $T$ counts
partitions of $a$ into parts at least two, as we show in the
concluding section. The draft \cite[Theorem~1]{Gaps} gives
a stronger gain in this example, of order at least $\exp(c\sqrt a)$.
It takes fixed gaps and deviations concentrated in a fixed
number of rows about an even width. Here its parameters are
$q=L=R=1$, $D=0$ and $v=a$, in its notation.
For a case outside Theorem~\ref{main:excess},
take $4\mid a$, $w=a/2$ and $\lambda=(ab-(a-1)w,w^{a-1})$,
still with $b=a+1$. Then $E=(a-1)(b-w)\sim a^2/2$ while
$J_a=\log(1+b-w)$. The lower bound on $\mu$
is asymptotic. The exponent $10^{-6}$ comes from separating the
scales in the proof and gives no useful numerical onset.
\subsection{Why there are two strips}
Draw an $a$ by $w$ rectangle against the upper left corner of
$\lambda$, where $w$ is a repeated part. It can extend beyond
the right ends of the shorter rows.
The boxes to its right form a partition $\alpha$ and the missing boxes
at its lower right form a rotated partition $\beta$. In $b$ rows the
same rectangle has $g$ additional missing rows. After removing the
determinant the two problems therefore have lower labels $\beta$ and
$(w^g,\beta)$ and the same upper label $\alpha$.
By Cauchy's identity, $S$ is the dimension of the permutation
invariants of weight $(b^a)$ in $\mathbf S_\lambda\C^a$, and
$T$ is the analogous dimension at weight $(a^b)$ in
$\mathbf S_\lambda\C^b$. A position, or slot, is a column of
the variable matrix. In Section~\ref{split} we represent the
upper and lower labels by two sets of rows of this matrix,
called alphabets. For $r$ upper rows $X$ and $h$ lower rows $Y$
on $n$ positions we impose $XY^\top=0$. The repeated rows of
length $w$ leave room for $r+h\le n$. These equations couple
the positions until Lemma~\ref{kos} separates the high degrees.
The determinant twist contributes the
permutation character $\sgn^w$. Twisting by the inverse
$w$th power of the determinant changes the target weight there
from $a$ to $a-w$. The two alphabets have opposite weights.
Thus upper degree $u$ forces lower degree $u+w-a$. Each factor
is a symmetric power and contributes a horizontal strip by Pieri's
rule. The difficulty is that permuting positions of equal degree
can identify contributions that were distinct before averaging.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.41cm,y=-.41cm,line width=.45pt]
\foreach \shift/\extra in {0/0,16/1}{
 \begin{scope}[shift={(\shift,0)}]
 \fill[black!42] (7,0) rectangle (12,1);
 \fill[black!42] (7,1) rectangle (8,2);
 \fill[black!19] (5,4) rectangle (7,5);
 \fill[black!19] (3,5) rectangle (7,6);
 \ifnum\extra=1
 \fill[black!19] (0,6) rectangle (7,7);
 \foreach \i in {0,...,6} \draw[densely dotted] (\i,6) rectangle ++(1,1);
 \draw (0,7)--(7,7);
 \fi
 \foreach \j/\m in {0/12,1/8,2/7,3/7,4/5,5/3}
    \foreach \i in {1,...,\m} \draw (\i,\j) rectangle ++(-1,1);
 \foreach \i in {5,6} \draw[densely dotted] (\i,4) rectangle ++(1,1);
 \foreach \i in {3,...,6} \draw[densely dotted] (\i,5) rectangle ++(1,1);
 \draw[line width=1.1pt] (0,0) rectangle (7,6+\extra);
 \node[above] at (3.5,0) {$w=7$};
 \node[right] at (12,.5) {$\alpha$};
 \draw[<->] (-.5,0)--(-.5,6+\extra)
    node[midway,left] {$\ifnum\extra=1 b\else a\fi$};
 \node[right] at (7.1,5+\extra/2)
   {$\ifnum\extra=1(w,\beta)\else\beta\fi$ (rotated)};
 \end{scope}}
 \draw[->,semithick] (10.4,3)--(13.8,3);
\end{tikzpicture}
\caption{The diagram $(12,8,7,7,5,3)$ at $a=6$ and $b=w=7$.
The frames mark the rectangles $(w^a)$ and $(w^b)$.
The dark part $\alpha=(5,1)$ stays fixed. The extra height adds a row
of length seven to the rotated dotted complement $\beta=(4,2)$.
Figure~\ref{fig:pair} shows the next step.}
\label{fig:cut}
\end{figure}

The two strips specify the degrees at a new position. To turn
this observation into a lower bound, one has to distinguish the
contributions of different old degree lists in the symmetric
power. In Section~\ref{rotation} the upper degrees can all be
small. We isolate the new position by averaging over rotations
of one distinguished coordinate. In Sections~\ref{long}
and~\ref{far} we redistribute a large degree in many ways and
bound how often the same output can occur. The excess of choices
over this last count gives Corollary~\ref{cor:gain}.
Section~\ref{top-excess} adapts these arguments to a first-row
excess of $a^\epsilon$ or more when $E=O(a\log a)$ and $g=O(\log a)$.
For smaller first-row excesses Section~\ref{narrow} uses
the simultaneous estimates in Appendix~\ref{expansion} and two finite
comparisons in Appendix~\ref{app:cofactor}.
Appendix~\ref{block} describes a preliminary variant in which
the new positions are introduced together.

Sections~\ref{sec:proofA} and~\ref{sec:outer} discuss extensions.
The proposed uniform comparison still depends on six hypotheses.
Theorems~\ref{main:excess} and~\ref{new} use none of them. In Section~\ref{narrow}
the letter $L$ denotes the size of a remaining partition and
logarithms are written explicitly.

\section{Separating the high degrees}\label{split}

We prove Theorem~\ref{new} in this and the next four sections. By Pieri we may assume $\ell(\lambda)\le a$, and we use exactly $a$ parts including zeros. We write $S_\theta V$ for the Schur module of shape $\theta$, allowing skew shapes when needed. The hypothesis on $g\mu$ gives $g=O(a^{10^{-6}}L)$, so $b\sim a$. Constants may depend on $B,C$. We round powers used as cutoffs or numbers of positions up to integers unless specified otherwise.

We first subtract a rectangle whose width occurs many times as a row of $\lambda$. The rows above and below this width give two alphabets. The repeated rows leave enough room to separate the positions of high degree in these alphabets. These positions will carry the extra boxes when we increase the number of positions from $a$ to $b$.

\topic{A repeated center}
Since $\mu\le 2b$, the deficits below $\mu$ are at most $3a$ each. Each is bounded by its opposite spread. The chord bound for $\log(1+x/a)$ on $[0,3a]$ shows that the sum of deficits is $O(aL)$. A positive fraction of the rows in the lower half are therefore in $[\mu-O(L),\mu]$. An integer $w$ there occurs at least $a/L^2$ times. If $\mu>b$, the total deficit below $b$ bounds $\lfloor a/2\rfloor(\mu-b)$ by equal areas, so $w\le b+O(L)$. Writing $0$ for the block of zero parts and $\beta_{\rm rev}$ for the parts of $\beta$ in reverse order, put
\[
 \lambda=(w^a)+(\alpha,0,-\beta_{\rm rev}),\quad
 k=w-b,\quad p=k+g=w-a,\quad \Lambda_i=(w^i,\beta).
\]
Then $P=|\alpha|=Q-ak$ for $Q=|\beta|=O(aL)$, $gw=O(aL)$, $\beta_1\le w$, $\alpha_1\ge a^{.98}$ and $w\ge a^{1-10^{-6}}$. Use zero for the first part of an empty partition. There are two ranges. For $|k|\le a^{.00001}$ we have $g=O(L)$ and must treat comparatively small upper degrees. In the other range $b-w>a^{.00001}$ and large upper degrees make a direct monomial argument possible.

\subsection{A polynomial model for the two multiplicities}
Cauchy's identity \cite[Ch.~I, \S4]{Mac} identifies $S,T$ with the invariant parts under position permutations of the weights $(b^a),(a^b)$ in the Schur modules of shape $\lambda$ in $a,b$ dimensions. Indeed specifying the degree in each column of a matrix gives the tensor product of the corresponding symmetric powers, and symmetrizing the columns gives the plethysm. Remove $\det^w$ from both slot representations. The required character is now $\chi=\sgn^w$ on each side. The pairs of upper and lower labels at the two endpoints are respectively $(\alpha,\beta)$ and $(\alpha,\Lambda_g)$. The slot weights are $(-k)^a$ and $(-p)^b$.

Use polynomial rows $X$ in the defining position space and $Y$ in its dual, with $r=\ell\alpha$ and $s=\ell\beta$ rows. At the target use $Z$ with $g$ new rows before $Y$. Impose at each position the charge, meaning lower degree minus upper degree, equal to $k$ at the source and $p$ at the target. Take highest-weight multiplicities of the two displayed row labels in the quotient by the entries of $XY^{\top}$ or $XZ^{\top}$. Equivalently, take the simultaneous kernel of the mixed derivatives
\[
 D_{xy}=\sum_i \partial_{X_{xi}}\partial_{Y_{yi}}
\]
and their target versions. Indeed multiplication and differentiation are adjoint in the Fischer metric, where a monomial of exponent vector $d$ has squared norm $\prod d_i!$. Both descriptions preserve the row characters, charges and permutation action. We call the vectors killed by these derivatives \emph{harmonic}.

For completeness, if the number of positions is $n$ and the lower rank is $h$, then $r+h\le n$. On the stratum of upper rank $i$ the incidence variety has dimension $i(n+r-i)+h(n-i)$, below the full rank value by $(r-i)(n-i-h)$. Thus the $rh$ incidence entries have the expected codimension and form a regular sequence in the polynomial ring \cite[Ch.~18]{Eisenbud}. The character of the quotient is the product of the two Cauchy series divided by the Cauchy series on pairs of rows. Its coefficient at row labels $(\xi,\zeta)$ is the rational character of highest weight $(\xi,0,-\zeta_{\rm rev})$. To see the last identity, specialize from $r+h=n$. In the Weyl numerator alternate
\[
   v^{(n-1,\ldots,0)}
   \prod_{i\le r,x}(1-v_ix)^{-1}
   \prod_{i> r,y}(1-y/v_i)^{-1}
\]
in the slot eigenvalues $v_i$, where $x,y$ range over the row variables. Within the two blocks ordinary Cauchy gives the claimed coefficients. Clearing both full denominators leaves exponents between zero and $n-1$, hence a scalar multiple of the Vandermonde. Setting the first $r$ variables to the reciprocals of the $x$'s and the remaining ones to the $y$'s leaves only the block permutations and gives scalar $\prod_{x,y}(1-xy)$. For $r+h<n$, set the extra row variables equal to zero.

\subsection{Truncation and the high degrees}
The spectral estimate below makes the first homology vanish.
This lets us add the dimensions of the degree-zero quotients
along a filtration and count the high positions freely.
Fix a cutoff on upper degree. Call a position \emph{high} when its upper degree is at least the cutoff and \emph{low} otherwise. We want to count the multiplicity as follows.
\begin{enumerate}
\item Sum over unordered lists of high degrees. Give each high position of degree $i$ the free factor $\Sym^i X\otimes\Sym^{i+c}Y$ at charge $c$, with the appropriate lower alphabet.
\item On the low positions keep the cutoff and impose the harmonic equations summed over these positions alone.
\item Take the character $\chi$ on the low positions and on each class of equal high degrees, and extract the two full row labels.
\end{enumerate}
The issue is that each mixed derivative initially sums over \emph{all} positions. The next lemma gives exact additivity. We include a spectral estimate for varying charges, needed when we later change the charge one position at a time.

\begin{lemma}[Truncated incidence calculation]\label{kos}
Let $n$ be the number of positions and $r,h$ the two row counts,
with $r+h\le n$. Choose either alphabet as the first. Suppose the two degrees at position $i$ are nonnegative integers $j,j+c_i$ with $c_i\le g_0$ and $g_0\ge0$. Let $E_0\ge1$ be the total first degree. Take a cutoff $K\ge2$ on $j$ and an integer $1\le J\le\lfloor K/2\rfloor$. Put
\[
 G_*=n-r-h+2-\left(\frac2J+\frac{4J(J+g_0)}{K^2}\right)(E_0-1).
\]
In the quotient truncating each first degree to $j<K$, use the Fischer norms rescaled by \eqref{kos-weights}. Then the
first Koszul Laplacian is bounded below by $G_*$. For equal
charges, if $G_*>0$, let $m$ be the required multiplicity and
$m(\mathbf i)$ the contribution of the unordered high degrees
$\mathbf i$ defined by the three steps above. Then
\[
 m=\sum_{\mathbf i}m(\mathbf i),
\]
including the empty list. The same identity holds with a prior
truncation at a higher cutoff, retaining that bound on the list. For $E_0=0$ it is immediate.
\end{lemma}
\begin{proof}
Use the Koszul complex of the diagonal incidence multiplications $M_i$, one per pair of rows. Truncate each position at $K$ by setting products that reach $K$ to zero. In homological degree $l$ the coefficient degree is $E_0-l$. Put $F_i=M_i^*$ and write $\epsilon_i,\iota_i$ for exterior creation and annihilation. The Laplacian of $\sum_i\iota_i M_i$ is
\[
   \sum_i M_i F_i+\sum_{i,j}\epsilon_i\iota_j [F_i,M_j].
\]
The first summand is positive semidefinite. In degree one the exterior operators in the second term are matrix units.

Rescale the squared Fischer norms at each position by positive factors whose ratios from degree $j-1$ to degree $j$ are $a_j$. These depend only on the first degree. Each local adjoint is then $a_j$ times the mixed derivative. Set $a_j=1$ through $J$, $a_K=0$ and $f_j=a_j j(j+g_0)$. For $K'=\lfloor K/2\rfloor$, set
\begin{equation}\label{kos-weights}
 f_j=J(J+g_0)\begin{cases}
 1,&J\le j\le K',\\
 \dfrac{K(K-1)-j(j-1)}{K(K-1)-K'(K'-1)},&K'\le j\le K.
 \end{cases}
\end{equation}
On a position of degree $j$, let $U,V$ be the sums of swaps of the two free row indices with their respective symmetric factors. The commutator contribution there is
\[
       a_{j+1}(1+U)(1+V)-a_j UV.
\]
At $j=0$ the adjoint vanishes and we take the term $a_jUV$ to be zero.
The position has charge $c$, one of the $c_i$. The two operators commute and have eigenvalues in $\{j,-1\}$ and $\{j+c,-1\}$ respectively, by symmetrizing one extra letter. At $j<J$ we get $1+U+V$. At $j\ge J$ mixed signs give a nonnegative term and two negative signs give $-a_j\ge-1$. The remaining eigenvalue is
\[
 f_{j+1}\frac{j+1+c}{j+1+g_0}-f_j\frac{j+c}{j+g_0}
 \ \ge\ f_{j+1}-f_j
 \ \ge\ -4jJ(J+g_0)/K^2 .
\]
Indeed, on occupied degrees $j+c\ge0$ and the fraction is increasing and lies in $[0,1]$, while $f_j$ is nonincreasing in this range. This explains why a single choice of norms suffices even for different charges.

For each fixed allocation of degrees, sum the first swap operators over the positions with $j<J$. The sum is the last Jucys--Murphy element on the chosen tensor factors, restricted to the indicated symmetric powers. Its smallest content is at least one minus the dimension of the first alphabet. The same bound applies in the other alphabet. There are at most $(E_0-1)/J$ remaining positions. Each costs at most two units in addition to the displayed loss, one for the missing scalar and one for the negative eigenvalue. Summing gives $G_*$. The commutators preserve each allocation, so this proves the spectral bound.

For the additivity take equal charges and $G_*>0$. Start at a finite top degree $l\ge K$. Filter by having at least $v$ positions of degree $l$. Each successive quotient has $v$ free positions on which the incidence multiplications act by zero, and the others truncated below $l$. Write $c_K=2/J+4J(J+g_0)/K^2$. On the remaining positions
$n$ decreases by $v$ and $E_0$ by $lv$. If $E_0-lv\ge1$, the change
in the lower bound is
\[
     (lc_K-1)v+(c_K-c_l)(E_0-lv-1)\ge0
\]
with $J$ fixed and $l\ge K\ge2J$. If $E_0-lv=0$ there is no degree-one term.
Thus the first homology vanishes on every successive quotient. The long exact sequences therefore give additivity in homological degree zero, the incidence quotient. The unscaled Fischer metric identifies this quotient with the ordinary harmonic kernel. Descend to $K$ and take the specified character by Frobenius reciprocity from the stabilizer of each list. This proves the assertion, including its compatibility with refinements of a cutoff.
\end{proof}

For $|k|\le a^{.00001}$ take the upper degree first, $g_0=|k|+g$, and use either cutoff $\lceil a^{.001}\rceil$ or $\lceil a^{.37}\rceil$. Then $E_0=P=O(a^{1.00001})$. With $J=\lfloor\sqrt K\rfloor$ the loss in the lemma is $O(a^{.99951})=o(a/L^2)$.

When $D=b-w\ge a^{.00001}$ write the upper degree as $D+j$ and cut at $j=\lceil a^{.52}\rceil$. Take the lower degree first. At the source its index is $j'=j\ge0$,
with $c_i=D$ and $K=\lceil a^{.52}\rceil$. At the target use
$j'=j+g\ge0$, with $c_i=D-g$ and $K=\lceil a^{.52}\rceil+g$. We can take $g_0=D=O(a)$ and $J=\lfloor L^4\rfloor$. Here $E_0\le Q+gw=O(aL)$ and $K\ge a^{.52}$ on both sides. In particular
$4J(J+D)E_0/K^2=O(a^{.96}L^5)$, while $2E_0/J=O(a/L^3)$.
The total loss is $o(a/L^2)$. In both ranges the repeated center gives $n-r-h\ge a/L^2$. If a row alphabet is empty, nonzero degrees in it are impossible and the separation is immediate.

\section{One new position and two strips}\label{pieri}

To add one position we first raise the charge at the old positions. At each position we can either differentiate an upper letter or supply a new lower letter. The following operator sums over these choices without breaking permutation symmetry.

Consider $m$ old positions with a fixed high list and low set $I_0$. Work on the space of highest vectors for the row action with labels $\gamma,\rho$, character $\chi$ on the low group and high stabilizer, and all mixed contractions zero on $I_0$ alone. For a new lower row $z$, an upper direction $x$ and a nonnegative integer $H$, write
\[
 F_H(f)=\sum_{\substack{I\subset I_0\\ |I|=H}}
          (\partial_I f)z_{I^c},\qquad
 \partial_I=\prod_{i\in I}\partial_{x_i},\qquad z_D=\prod_{i\in D} z_i .
\]
Here $x_i$ denotes the upper coordinate in direction $x$ at position $i$, and the complement is in all $m$ positions. This is the divided $H$th power of $D_{xz}$ on $I_0$ applied to $f\prod_i z_i$. In every summand the charge has increased by one at \emph{every} position. Write $Q_w$ for projection onto the lower row types of first part at most $w$.

\begin{lemma}[The two strips]\label{strips}
Assume $\rho_1\le w$. Suppose the maps $Q_w F_H$ for a set of orders $H\ge H_0$ and all directions are jointly injective. The input dimension is then at most the sum of the harmonic multiplicities on those same positions at the raised charge, with enlarged lower alphabet, same high upper degrees, low cutoff and character conditions, over types $\xi,\zeta$ with
\[
    \gamma/\xi,\quad (w,\rho)/\zeta
    \quad\text{horizontal of sizes}\quad
              u,\quad u+w-m,\qquad H_0\le u\le |I_0|.
\]
\end{lemma}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.46cm,y=-.46cm,line width=.45pt]
 \fill[black!30] (2,0) rectangle (5,1) (0,1) rectangle (1,2);
 \foreach \j/\m in {0/5,1/1}
   \foreach \i in {1,...,\m} \draw (\i,\j) rectangle ++(-1,1);
 \node at (2.5,3.72) {$\gamma/\xi=(5,1)/(2)$};
 \begin{scope}[xshift=64mm]
  \fill[black!30] (5,0) rectangle (7,1) (3,1) rectangle (4,2)
                       (0,2) rectangle (2,3);
  \foreach \j/\m in {0/7,1/4,2/2}
    \foreach \i in {1,...,\m} \draw (\i,\j) rectangle ++(-1,1);
  \node at (3.5,3.72) {$(w,\rho)/\zeta=(7,4,2)/(5,3)$};
 \end{scope}
\end{tikzpicture}
\caption{A pair of possible strips for $m=6$ and $w=7$,
using the labels of Figure~\ref{fig:cut}. The shaded boxes have
sizes $u=4$ and $u+w-m=5$. No column contains two shaded boxes.
The old and new positions account for the two degrees by
$(|\gamma|,|(w,\rho)|)=(6,13)=(2,8)+(4,5)$.}
\label{fig:pair}
\end{figure}

Figure~\ref{fig:pair} shows the two branching conditions.
A single injective test at one order and one direction already
implies the joint injectivity required here.

\begin{proof}
Follow each $Q_wF_H$ by $l\ge0$ arbitrary mixed contractions on
$I_0$. Let $\mathcal K_u$ be the common kernel of all such tests
with $H+l>u$. Joint injectivity gives $\mathcal K_{H_0-1}=0$.
We show below that $\mathcal K_{|I_0|}$ is the whole domain.
On $\mathcal K_u/\mathcal K_{u-1}$ the tests with $H+l=u$
are jointly injective. Their values are harmonic, since one more
contraction kills them. Differentiation only removes boxes from
lower types, so the width bound persists.

For a fixed $u$, consider first the \emph{unprojected} product of $u$ low contractions, retaining all upper indices in $\Sym^u X$. They are symmetric because the contractions commute. The combined upper highest type is $\gamma$ and the old lower highest type is $\rho$, at $z$-degree $m-u$. At any remaining row pair $\xi,\zeta$ the coupling space is a single line or zero, by upper Pieri and multiplicity-free restriction of the lower module to the old rows and the new one-dimensional factor. Thus $\gamma/\xi$ and $\zeta/\rho$ are horizontal. Together with $\zeta_1\le w$, the latter gives the asserted interlacing for $(w,\rho)/\zeta$.

Inserting $Q_w$ at intermediate stages does not create additional multiplicity vectors. On the finite degree space this projection is a linear combination of lower row actions, by compact-group averaging. Move each subsequent contraction past these actions. It remains a sum over the same low set $I_0$. A term using an old lower direction therefore kills the input by harmonicity, even though its individual position derivatives need not vanish. Only the $z$ contractions survive, each using a different low position since the initial $z$-product is squarefree. The outputs are therefore row operations on the single tensor above. At fixed $(u,\xi,\zeta)$ all choices of directions and projections thus yield coefficients of a single map to the multiplicity space. If a coefficient is nonzero the map on this layer lands in the harmonic subspace by row invariance. Its rank is bounded by the dimension of that subspace. Different $u$ have different $|\xi|$. Summing proves the assertion.
\end{proof}

When $m=a$, the two strips can be restored at one step by adjoining a position of degrees $(u,u+p)$. When $g=1$, if that position is high and recognizable from the degree list, Pieri and the separation of \S\ref{split} account for this sum directly. If some old positions have been set aside, the strips give a new letter in a skew module, as used below.

\subsection{Testing the width by transfers}
Regard the lower positions alone as an ordinary space $V$ of dimension $m$. Inside $S_{(w,\rho)}(\C e_0\oplus V)$ the subspace of $e_0$-degree $w$ is precisely $S_\rho V$. Denote this inclusion by $\iota$. Let $E_{ij}$ denote the action of the matrix unit transferring one letter from $j$ to $i$. The map
\[
    v\otimes z_D\longmapsto\prod_{i\in D}E_{i0}\,\iota(v)
\]
is the restriction of a $\GL(V)$-equivariant map from $S_\rho V\otimes\Sym^{|D|}V$, since the units commute and transform as $V$. By branching the image has width at most $w$. By ordinary Cauchy on the lower variables the same width restriction is measured by $Q_w$. Thus a nonzero test suffices. We will often use the two-letter $\mathfrak{sl}_2$ strings. At degrees $R,d$ of donor and recipient, respectively, the squared norm of a one-unit transfer on a unit vector lies between $R-d$ and $R(d+1)$. In particular the transfer is injective whenever $R>d$.

Several terms can contribute to the same weight in this test. The next projection detects one prescribed set of positions that receive no letter.

\begin{lemma}[Projected transfer]\label{projected-transfer}
In a polynomial representation with a unitary-invariant inner product, let $\Pi_J$ project orthogonally onto $\bigcap_{j\in J}\ker E_{0j}$, with $0\notin J$. Let $i\notin J\cup\{0\}$. On this kernel at degrees $R$ on $0$, $d$ on $i$ and total degree $s_J$ on $J$, the map $\Pi_J E_{i0}$ is injective if $R>s_J+d$. A final projection kills every product of transfers from zero having any recipient in $J$. For products with recipients outside $J$ one may insert the projection after each transfer.
\end{lemma}
\begin{proof}
The orthogonal complement of the kernel is $\sum_{j\in J}\operatorname{im}E_{j0}$. All transfers from zero commute, which proves the assertions about products.

Write $A x=(E_{0j}x)_{j\in J}$. On the output weight of $E_{i0}$, with degree $R-1$ at zero and $J$-degree $s_J$, we claim that $A^*A$ has positive spectrum at least $R-s_J+1$. If $s_J=0$, $A=0$ there. Otherwise take $u=Ax$. Commuting the matrix units gives
\[
 \langle u,AA^*u\rangle
 =R\|u\|^2-\sum_{j,k\in J}\langle u_j,E_{kj}u_k\rangle
    +\sum_{j,k\in J}\|E_{0j}E_{0k}x\|^2 .
\]
The matrix $(E_{kj})_{j,k\in J}$ acts on one free $J$-index and a polynomial representation of degree $s_J-1$ in the $J$-letters. Realizing the latter in tensor powers, this is a sum of $s_J-1$ swaps of the free index with a tensor factor. Its norm is at most $s_J-1$, proving the claim.

Now $Av=0$ gives $E_{0j}E_{i0}v=-E_{ij}v$. The two-letter upper bound, summed over $j$, yields
\[
 \|(1-\Pi_J)E_{i0}v\|^2
 \le \frac{\sum_{j\in J}\|E_{ij}v\|^2}{R-s_J+1}
 \le \frac{(d+1)s_J}{R-s_J+1}\|v\|^2 .
\]
The lower bound for $\|E_{i0}v\|^2$ exceeds this by at least
$(R+1)(R-d-s_J)\|v\|^2/(R-s_J+1)$, as required.
\end{proof}

\section{The rotation test for small upper degrees}\label{rotation}

Suppose $|k|\le a^{.00001}$ and all $m=a$ upper degrees are below $D_0=\lceil a^{.37}\rceil$. Both degrees at each position are then bounded by $K_0=a^{.38}$. We take $H=\lceil a^{.39}\rceil$ and $A=\alpha_1\ge a^{.98}$. Our aim is to create a new position whose degree is larger than all existing degrees, even when $\beta_1=w$. The difficulty is that discarding the lower types of width greater than $w$ can cause cancellation.

\begin{proposition}[Rotation test]\label{rotation-test}
For the first upper letter $x$, the map $Q_w F_H$ is injective on the source summand just described. More generally, take harmonic highest vectors of row types
$(\alpha,\beta)$ on $m$ positions, all low. Put $L=\log m$.
The same conclusion holds for $|\beta|=O(mL)$, $\beta_1\le w$ and $\ell\beta\le m-m/L^2$, where $K_0\ge1$ bounds both degrees at each position and $A=\alpha_1$ is the total degree of the first upper letter, provided that for some fixed $\eta>0$
\begin{gather*}
 |w-m|+L^2=o(H),\qquad HK_0\le m^{1-\eta},\\
 \frac{K_0 H}{A}\max(1,H^2 K_0/m)\le m^{-\eta}.
\end{gather*}
\end{proposition}

We prove the proposition in four steps. We first bound the number of occurrences of a chosen lower letter. A determinant projection then reduces the width test to a one-variable integral. Near the concentration point, a triangular factorization separates its leading term from the terms in which some new letters change positions. Harmonicity makes the latter small.

\subsection{A distinguished coordinate}

Pad the old lower alphabet to $s_0=m-\lfloor m/(2L^2)\rfloor$ letters, for the lower row action alone. All lower projections are natural on the original alphabet, by the symmetric group idempotents on the tensor factors. Let $N=|\beta|\le CmL$ and $h=\ell\beta$, so $s_0-h\ge m/(3L^2)$. By a state we mean a positive operator of trace one, with probabilities computed by taking traces against orthogonal projections. In a unitary-invariant state on a tensor power of type $\beta$ with arbitrary multiplicity state, let $B_0$ count the occurrences of a distinguished lower coordinate $y$. Put $Z(v)=\E v^{B_0}$. If $E_j$ requires $j$ specified tensor factors to be $y$, then
\begin{align}
 \E[\mathbf1_{E_j}r_0^{B_0}]&\le Z(r_0)j!(C_1 L^5/m)^j,& L^{-3}\le r_0\le1,\label{mark1}\\
 \E[\mathbf1_{E_j}1.9^{B_0}]&\le e^{O(L)}j!(C_1/m)^j,\label{mark2}\\
 Z(v)&\le\frac{\exp(O(L^2))}{\binom{w+s_0-1}{w}} v^w(1-1/v)^{-s_0},& v>1 .\label{mark3}
\end{align}
Here $Z(r_0)\ge\exp(-O(L\log L))$ by Jensen since $\E B_0=N/s_0$.

By Schur's lemma the state is a mixture of normalized identities on copies of the representation. Hence it suffices to Haar-average the orbit of one unit highest vector $\psi$ in a fixed copy. Its letters lie in the first $h$ coordinates. Write $p_i=|\langle y,Ue_i\rangle|^2$ for Haar $U$. These are uniform on the simplex. Factor $(I+(v-1)yy^*)^{1/2}U=QR$ by Gram--Schmidt. With $q_i=1+(v-1)\sum_{j\le i}p_j$, the first $i$ columns have Gram determinant $q_i$. Upper triangular action on $\psi$ is scalar. Thus the tilted squared norm and the new coordinate probabilities are
\[
 \mathcal W=\prod_i(q_i/q_{i-1})^{\beta_i}
       =\prod_{c\text{ column of }\beta}q_{|c|},\qquad
 p'_i=|\langle y,Q e_i\rangle|^2=\frac{v p_i}{q_iq_{i-1}}.
\]
The second formula follows by subtracting successive squared projections $v\sum_{j\le i}p_j/q_i$. Conditional on $p$, the phases remain uniform and independent by right diagonal invariance. We have $Z(v)=\E_p\mathcal W$. On the $j$ marked letters the contraction with $y^{\otimes j}$ vanishes outside the symmetric power. The unitary $Q$ cancels on all unmarked factors. In the normalized monomial basis of the marked symmetric power, phase averaging removes the cross terms. The remaining squared coefficients sum to at most one, giving
\[
       \E[\mathbf1_{E_j}v^{B_0}]
       \le \max_{|d|=j}\frac{j!}{\prod d_i!}\E_p[\mathcal W\cdot(p')^d],
\]
where the maximum involves only monomials supported on the first $h$ coordinates, since all the marked letters of $\psi$ lie there. When $h=0$ and $j>0$ no marks occur. Here $\mathcal W\cdot(p')^d$ denotes the product of $\mathcal W$ and the monomial $(p')^d$.

For $v=r_0\le1$, $p'_i\le p_i/r_0$. Under density proportional to $\mathcal W$ on the simplex, integrate away the unused $s_0-h$ coordinates. The resulting density is proportional to $\mathcal W(1-\sum_{i\le h}p_i)^{s_0-h-1}$, with the two factors multiplied. In each occupied coordinate its logarithmic derivative is at most $-(s_0-h-1)$. Each conditional law is dominated by an exponential of this rate, by a decreasing density ratio extended by zero. Apply this to the moments successively, bounding the $d_i$th conditional moment of $p_i$ by
$d_i!(s_0-h-1)^{-d_i}$, uniformly in the other coordinates.
The factorials cancel those in the multinomial coefficient. This proves \eqref{mark1}.

For $v=1.9$ use $p'_i\le v p_i$ and $\mathcal W\le\exp(\sum_i b_i p_i)$ with $b_i=(v-1)\beta_i$. Expanding and using $\E p^e=\prod_i e_i!/(s_0)^{\overline{|e|}}$, where the bar denotes a rising factorial, gives
\[
 \E_p[\mathcal W\cdot(p')^d]\le
  (v/s_0)^j\prod_i d_i! (1-b_i/s_0)^{-1-d_i}.
\]
Since $\max b_i/s_0\le .95$ eventually and $\sum b_i/s_0=O(L)$ this gives \eqref{mark2}. For $v>1$ pad the column product by ones to $w$ factors. By arithmetic--geometric means it is at most $(1+(v-1)\sum_i\beta_i p_i/w)^w$. Its expectation is increasing, symmetric and convex in the coefficients $\beta_i/w\in[0,1]$. Increase their sum to $d_0=\max(1,\lceil N/w\rceil)=O(L)$ and maximize at a vertex of that slice of the cube, with $d_0$ ones. The resulting beta integral is
\[
  \sum_{j=0}^w v^j
  \frac{\binom{j+d_0-1}{d_0-1}\binom{w-j+s_0-d_0-1}{s_0-d_0-1}}
       {\binom{w+s_0-1}{w}}.
\]
Bound the first binomial by $\exp(O(L^2))$ and sum the second against $v^{j-w}$ to obtain \eqref{mark3}.

\subsection{Projection and the radial tails}

For a nonzero input $f$, pair its lower row copy with the complementary type $(w-\beta_{s_0},\ldots,w-\beta_1)$ on auxiliary columns to form a unit vector $f^\circ$ of character $\det^w$. Here the pairing is the determinant line in the tensor product of two complementary Schur modules. Its marginal on the original copy is normalized identity by Schur's lemma. The row translates remain harmonic and satisfy the same position bounds. Set $F=F_H(f^\circ)$ and let $N_i$ be the squared norm of $F_i(f^\circ)$ for $0\le i\le H$. Distinct missing sets of $z$'s are orthogonal, so
\begin{equation}
 iN_i\ge (A-(i-1)K_0)N_{i-1},\qquad
 N_{H-j}\le N_H\left(\frac H{A-(H-1)K_0}\right)^j .
 \label{rat}
\end{equation}
Indeed, after $i-1$ derivatives the available initial $x$-degree outside those positions is at least $A-(i-1)K_0$. In particular $N_H>0$. Any nonzero upper derivative of $f^\circ$ still has invariant lower marginal after normalization. Projecting onto fixed total lower degrees at the individual positions also commutes with the lower row action. Each nonzero component, once normalized, therefore satisfies \eqref{mark1}--\eqref{mark3} with the same $Z$, whatever its state on the multiplicity space.

Put $n=m-H$. Since $|w-m|=o(H)$, we have $w>n$. Supply a unit pure $z$-power of degree $w-n$ on one more auxiliary column. The product vector transforms by $\det^w$ under $U(s_0)\times U(1)$. A nonzero projection onto $\det^w$ in $U(s_0+1)$ implies $Q_w F_H(f)\ne0$ by Littlewood--Richardson containment in the rectangle and equivariance in the old rows. Indeed, if $Q_wF_H$ killed $f$, it would kill the entire old row copy in the pairing. In the Haar average of its matrix coefficient divided by $\det^w$, left and right block rotations leave only a rotation through $\phi$ between $z$ and $y$. The variable $\sin^2\phi$ has density $s_0 u^{s_0-1}$ on $[0,1]$ by the distribution of the last column.

Put $t=\tan^2\phi$. At an old position fix total $d$ in $y,z$. Compress the normalized monomial rotation to the states with $z$-degree $1,0$ in that order. Factoring off $\cos^d\phi$ gives
\[
   M_d(t)=\begin{pmatrix}1-(d-1)t&\sqrt{dt}\\-\sqrt{dt}&1\end{pmatrix}
\]
by the binomial formula. At $d=0$ the only state has entry one. The complement contributes $\cos^{w-B_0}\phi$ and the extra column contributes $\cos^{w-n}\phi$. The old positions account for $\cos^{B_0+n}\phi$, so the total cosine power is $2w$. Up to the positive factor $\binom{s_0+w}{w}^{-1}$ the projection square equals
\begin{equation}\label{int}
   \int_0^\infty\langle F,M(t)F\rangle\,d\PP(t),\qquad
   d\PP(t)=s_0\binom{s_0+w}{w}\frac{t^{s_0-1}\,dt}{(1+t)^{s_0+w+1}},
\end{equation}
with $M$ the tensor product of these local matrices. The input and output both have $H$ holes, meaning positions without $z$, and the same total $B_0$ since their total $z$-degree is fixed.

For $\mathcal I=[1-L^{-2},1-1/(4L^2)]$ we claim that the absolute contribution from its complement is $N_H\exp(-\Omega(H))$ or smaller. The measure is the ratio law of independent unit-scale gamma variables of shapes $s_0,w+1$, so the probability outside $\mathcal I$ is $\exp(-\Omega(m/L^4))$ by their exponential moments, since $s_0/(w+1)=1-1/(2L^2)+o(L^{-2})$.

For $t\le2.1$, the norm at fixed $B_0$ is at most $\exp(O(HL))1.9^{B_0}$. Indeed the filled diagonal entries satisfy $|1-jt|\le1.9^j$ for integer $j\ge0$. At most $2H$ positions change status, giving only polynomial factors per changed position, and there are at most $m^H$ hole lists. Apply \eqref{mark2} with no marks. For $2.1\le t\le T_0$ with $T_0$ large and fixed, use $t^{B_0}$ instead. Including the density, \eqref{mark3} then bounds the integral per unit length by $N_H$ times
\[
   \exp(O(HL+L^2))
      \left(\frac t{1+t}\right)^w
      \left(\frac{t^2}{t^2-1}\right)^{s_0}.
\]
This is exponentially small since $w/s_0\to1$ and $t^3<(1+t)^2(t-1)$ there.

For $t\ge T_0$ scale each local absolute matrix on both sides by $t^{-y_i/2}$, where $y_i$ is the local $y$-count. The scaled matrix is symmetric, with entries
\[
   \begin{pmatrix}
    |1-(d-1)t|t^{1-d}&\sqrt d\,t^{1-d}\\
     \sqrt d\,t^{1-d}&t^{-d}
   \end{pmatrix}.
\]
Use product weights with hole to filled ratio $u_*=6/5$ for $d=1$ and $t^{-1/2}$ for $d\ge2$. The largest weighted row sum controls the compressed norm. For a filled position at $y_i=0,1$ the sums are $1+u_*$ and $1-1/t+\sqrt2/t^{3/2}$ respectively. For a hole at those counts they are $1$ and $1/u_*+1/t$.

For $y_i\ge2$ the row sums are at most $(1+u_*)^{1-y_i}\exp(-.9 y_i/t)$ with an additional factor $u_*^{-1}$ for a hole. This follows at two and then by geometric decrease from the matrix for large $T_0$. For $y_i=1$ the filled sum is at most $e^{-.9/t}$ and the hole sum is at most $u_*^{-1}e^{-.9/t+O(1/t)}$. Multiplying gives
\[
 \|M(t)_{B_0,n}\|\le
 t^{B_0}(1+u_*)^{m-B_0}u_*^{-H}\exp(-.9 B_0/t+O(H/t)).
\]
Apply \eqref{mark3} at $v=t e^{-.9/t}/(1+u_*)$. The bound per unit length divided by $N_H$ becomes at most
\[
 \frac{\exp(O(L^2+H/t))}{t(1+t)}
 u_*^{-H}(1+u_*)^{m-w}
 e^{-.9w/t}\left(\frac t{1+t}\right)^{s_0+w}(1-1/v)^{-s_0}.
\]
The logarithm of the last three factors is at most
$(-1.9w+1.2s_0)/t+O(m/t^2)\le-.5m/t$.
Since $|w-m|=o(H)$ this proves the tail claim.

\subsection{Cancellation in the central interval}

Write $r_0=1-t$ for $t\in\mathcal I$, and $g_d=1-(d-1)t$ for $d\ge1$. We have $|g_d|^{-1}\le4L^2$ and
\[
 M_d =
 \begin{pmatrix}1&0\\-\sqrt{dt}/g_d&1\end{pmatrix}
 \begin{pmatrix}g_d&0\\0&(1+t)/g_d\end{pmatrix}
 \begin{pmatrix}1&\sqrt{dt}/g_d\\0&1\end{pmatrix}.
\]
Use identity on the lone state at $d=0$.

Write $\mathcal D$ for the tensor product of the diagonal factors. The right triangular factors fill holes. If $F^{(j)}$ denotes the component after filling $j$ holes, then $F^{(0)}=F$ and
\begin{equation}\label{switch}
 \langle F,M(t)F\rangle
       =\sum_{j=0}^H(-1)^j\langle F^{(j)},\mathcal D F^{(j)}\rangle .
\end{equation}
The sign comes from the transpose in the left factor. With $j$ fixed, distinct initial $B_0$ still give distinct final values $B_0-j$. In particular, for empty $\beta$ only $j=0$ contributes and the integral in \eqref{int} equals $N_H$.

Here are the estimates needed for the diagonal. Write $C(y)=\sum_{i:y_i\ge2}y_i$ and $h_J(y)=\#\{i\in J:y_i>0\}$ for a hole set $J$ of size at most $H$. The weight on squared norms is chosen according to the \emph{initial} occupation $B_0$ and evaluated at the current occupation $B'$. We use
\[
  L^{10 h_J(y)}
   \begin{cases}
      r_0^{B'} L^{20C(y)},& B_0\le L^{3/2},\\
      e^{.45 B'},&B_0>L^{3/2}.
   \end{cases}
\]
These weights bound $|\mathcal D|$ entrywise. At a hole of positive occupation the factor is at most $8L^2$, and at a filled position one uses $|1-y_i t|$, equal to $1,r_0$ at zero and one. Every $y$-annihilation increases a fixed weight by a factor of at most $4L^2$.

Condition only on the total degrees $k_i$ of the old lower alphabet at each position, keeping the row-invariant state. At position $i$ the symmetric power embeds isometrically in the $k_i$-fold tensor power, so a falling factorial counts ordered choices of tensor factors. This conditioning is used only to estimate the norm after the cancellations below. For nonnegative $d_i$ of sum $l\in[1,2H]$ the expectation of the initial weight times $\prod_i(y_i)_{\underline{d_i}}$, with falling factorials, is bounded by
\begin{equation}\label{mom}
       Z(r_0)\,m^{o(l)}\,l!\,s_0^{-l}\prod_i k_i^{d_i}.
\end{equation}
Here $m^{o(l)}=\exp(o(1)l\log m)$ uniformly. At $l=0$ the expectation on $B_0>L^{3/2}$ or $C(y)>0$ is $o(Z(r_0))$.

Indeed the first $l$ ordered marks have at most $\prod k_i^{d_i}$ placements. At small $B_0$, mark every other distinguished atom at repeated positions or in $J$. For $b'$ additional marks the number of choices is at most
$\exp(O((l+b')\log L))m^{(1-\epsilon)b'}$ for some fixed $\epsilon>0$. At an already marked position or in $J$ one has at most $(l+H)K_0=O(m^{1-\eta})$ choices per extra mark. A new repeated position carrying $d\ge2$ such marks costs $\sum_i k_i^d\le CmL K_0^{d-1}$. This is at most $(CmL K_0)^{d/2}$, saving a fixed power of $m$ per extra mark compared with $m^d$. Encoding their grouping costs at most $\exp(O((l+b')\log L))$ since $l+b'\le L^{3/2}$. The powers of $L$ in the weight cost the same. Apply \eqref{mark1} to every placement and sum geometrically in $b'$, using the power saving per extra mark. At $l=0$ a repetition requires at least two extra marks.

At large $B_0$, apply \eqref{mark2} with the saving
$\exp(-(\log 1.9-.45)L^{3/2})$, which absorbs $e^{O(L)}/Z(r_0)$. Allow $L^{10l}$ for already marked positions. For all other holes expand a product of $1+L^{10}\mathbf1_{\{y_i>0\}}$ and place one further mark for each chosen position. Their extra cost is bounded by
\[
  \sum_{b'\ge0}\binom{l+b'}{b'}(C_2L^{10}H K_0/m)^{b'}
           =\exp(o(l+1)).
\]
This proves \eqref{mom} and its zero-order supplement. For $j=0$ in \eqref{switch}, apply the supplement to each $\partial_J f^\circ$. With small $B_0$ and no repetition, the diagonal is at least $r_0^{B_0}$. The total $r_0^{B_0}$-weighted squared norm is exactly $N_H Z(r_0)$. Thus the $j=0$ term is at least $(1-o(1))N_H Z(r_0)$ uniformly.

\subsection{Why the other terms are smaller}

At a fixed set $J$ of $H-j$ remaining holes put $D_i=\partial_{x_i}\partial_{y_i}$ and let $B_i$ count $y_i$. Filling a hole of occupation $d$ multiplies by $\sqrt{dt}/g_d$. Differentiating in $y_i$ supplies $\sqrt d$ in the normalized basis. The coefficient after filling $j$ holes is $t^{j/2}$ times
\[
 e_j\big((1-tB_i)^{-1}D_i:i\notin J\big)\partial_J f^\circ .
\]
Here $e_j$ is the elementary symmetric polynomial. The inverse acts after the derivatives. Write $E_i=((1-tB_i)^{-1}-1)D_i$. Pick $h'$ distinct positions $R$ for $E_i$, leaving $e_{j-h'}$ in the $D_i$ outside $J\cup R$. Commute the $E_i$ to the left before the following substitution.

Use Newton's formula, with $r_b$ occurrences of the $b$th power sum, $\sum b r_b=j-h'$ and $v=r_1$. The first power sum may be replaced on this input by $-\sum_{i\in J\cup R}D_i$ because $\sum_iD_i$ kills $\partial_J f^\circ$ and commutes with all $D_i$. This cancellation must precede the decomposition by position degrees, since an individual component need not be harmonic. All higher powers are summed outside $J\cup R$.

Temporarily order the $E_i$ choices, retaining divisor $h'!$. For an assignment of positions to all the factors let $a_i$ count annihilations of $y_i$ and $d_i=a_i+\mathbf1_{i\in R}$. Since $E_i$ needs at least one $y_i$ remaining, the squared coefficient in a normalized monomial basis is bounded by
\[
   (5L^2)^{2h'}K_0^j\prod_i(y_i)_{\underline{d_i}},\qquad
       \sum_i d_i=l=j+h'.
\]
Here $K_0^j$ bounds the upper annihilations. The change of the norm weight costs at most $(4L^2)^j$. For a fixed assignment the nonzero monomial outputs are distinct. We may now use \eqref{mom} at each input list $k$ of lower position degrees.

Call the $h'$ positions of $R$ and the positions of the powers $b\ge2$ free choices, counted with repetition. Let $n_i$ be their counts and $f_0=h'+\sum_{b\ge2}r_b$. At output list $k'=k-(a_i)_i$ use weighted Cauchy--Schwarz on the assignments, with weights
\[
        W_*=\prod_i(k'_i+1)^{\overline{n_i}},
\]
using rising factorials. There is at most one input list per assignment at each output list.

The sum of the weights over assignments is at most $H^v(N-j+m)^{\overline{f_0}}$. This follows by choosing free positions sequentially, then the $v$ restricted positions in $J\cup R$. Only $j\le N$ contributes since each filled hole consumes a $y$-letter. Conversely $W_*\ge e^{-2j}\prod_i k_i^{n_i}$, since
\[
 (k'_i+1)^{\overline{n_i}}\ge e^{-n_i}(k'_i+n_i)^{n_i}
                       \ge e^{-n_i-a_i} k_i^{n_i}\quad(n_i>0).
\]
At fixed input the sum of $\prod_i k_i^{d_i}/W_*$ is at most
\[
        e^{2j}(HK_0)^v N^{h'}\prod_{b\ge2}(N K_0^{b-2})^{r_b}
         =e^{2j} H^v K_0^{l-2f_0} N^{f_0}.
\]
Indeed one power of $k_i$ has been canceled for each free choice. Summing the squared input norms over the lists recovers $\|\partial_J f^\circ\|^2$.
Combining the two weight sums in Cauchy--Schwarz with $s_0^{-l}$
from \eqref{mom} contributes the factor
\[
 \left[H^v(N-j+m)^{\overline{f_0}}\,
       e^{2j}H^v K_0^{l-2f_0} N^{f_0}/s_0^l\right]^{1/2}.
\]
Since $l-2f_0=v+\sum_{b\ge2}(b-2)r_b$, we obtain, after including the
Newton denominators, the weighted norm bound
\[
 \sqrt{Z(r_0)}\,\|\partial_J f^\circ\|\,
 K_0^{j/2}m^{o(j)}
 \frac{\sqrt{l!}}{h'!\prod_b b^{r_b}r_b!}
 (H\sqrt{K_0/m})^v
 \prod_{b\ge2}(K_0/m)^{(b/2-1)r_b}.
\]
Here we used $N=O(mL)$ and $s_0\sim m$, absorbing fixed powers of $L$ per mark in $m^{o(j)}$.

To sum this bound use $\sqrt{l!}\le (2j)^{h'+\sum_b b r_b/2}$ and factor out $\max(1,H\sqrt{K_0/m})^j$. The exponential series for $h',v,r_2$ together cost $e^{O(j)}$. For $b\ge3$ the logarithm of their cost is at most $2j\sum_{b\ge3}(2jK_0/m)^{b/2-1}=O(j)$ since $HK_0=o(m)$. Square the sum, sum over $J$ and use \eqref{rat}. The absolute $j$th term of \eqref{switch} is therefore bounded by
\[
       N_H Z(r_0)m^{o(j)}
         \left(\frac{K_0H}{A}\max(1,H^2K_0/m)\right)^j .
\]
The base is at most $m^{-\eta}$ by hypothesis. For our original parameters the exponent is at most
$.38+.39+\max(0,.78+.38-1)-.98=-.05$.
Thus the terms with $j\ge1$ sum in absolute value to $o(N_H Z(r_0))$. The central interval contributes at least $N_H\exp(-O(L\log L))$, exceeding the absolute tail. This proves positivity in \eqref{int} and completes the proof of Proposition~\ref{rotation-test}. \hfill$\square$

\topic{How the first position is used}
By Proposition~\ref{rotation-test} and Lemma~\ref{strips} with $m=a$ the source summand with all upper degrees below $D_0$ is bounded by a sum with one new distinguished position at upper degree $d\ge H$ and lower degree $d+p$. The other $a$ positions stay below $D_0$ with charge $k+1$. Adding the position accounts for all remaining row-label choices by Pieri in both alphabets. The full lower label becomes $\Lambda_1$.

At $g=1$ this uses precisely a subset of the available target, with one degree at least $D_0$ and that degree at least $H$. Reserve this part. At $g>1$ we use this distinguished position to continue the argument, and need no reservation.

\section{Distributing a large degree among several positions}\label{long}

For sparse lists we choose vacant degrees and branch in several
positions at once. For dense lists we repeat a single step and
distinguish positions of equal degree by a projection.

Continue with $|k|\le a^{.00001}$, so $g=O(L)$. Use
\[
 K=\lceil a^{.001}\rceil,\quad q=\lceil a^{.005}\rceil,\quad
 D_0=\lceil a^{.37}\rceil,\quad H=\lceil a^{.39}\rceil .
\]
We call a position from which we transfer many letters the \emph{donor}. After separation at $D_0$ we have two kinds of inputs.
\begin{itemize}
 \item When some upper degree is at least $D_0$, take one maximum $d$ as donor. Set $i=0$, $\epsilon=1$.
 \item For the output of \S\ref{rotation} at $g>1$ take the new degree $d\ge H$ as donor. Set $i=1$, $\epsilon=0$.
\end{itemize}
In either case there are $a$ ordinary positions at charge $c=k+i$. The donor is one of them if $\epsilon=1$ and an additional distinguished position of charge $p$ otherwise. The labels are $\alpha,\Lambda_i$. We still have $r_*=g-i\ge1$ positions to add. Refine the ordinary low degrees from $D_0$ to $K$ by Lemma~\ref{kos}. This refinement is compatible with the previous free positions. The rank loss in this refinement is harmless. Each previously freed ordinary position accounts for at least $D_0-|k|-1$ lower letters, and the added lower row costs at most one rank. Use $M$ for the number of other ordinary high positions, excluding the donor. Then $M=O(a^{.999}L)$ by summing lower degrees. Write $F_*$ for the number of these $M$ at degree at least $3a^{.34}$.

We distinguish the following ranges according to how many large positions might coincide in degree after the transfers.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Range & Condition\\
\midrule
Sparse & $d<a^{.60}$ and $F_*<4a^{.34}$\\
Large & $d\ge a^{.60}$\\
Dense & $d<a^{.60}$ and $F_*\ge4a^{.34}$\\
\bottomrule
\end{tabular}
\end{center}
Write $T_{\rm av}$ for the target sum after excluding the reservation of \S\ref{rotation} at $g=1$, and for $T$ if $g>1$. For each of the at most six contributions $C_\nu$ determined by the input type and the table, we will show $T_{\rm av}\ge a^{.002q} C_\nu$. Then their sum is at most $6a^{-.002q}T_{\rm av}\le T_{\rm av}$. Thus the different arguments can use overlapping parts of the target.

\subsection{Removal and simultaneous branching}\label{chain}
Separate the donor from any tie and remove $q$ low positions, recording their ordered upper degrees $g_j<K$. Filter by the total upper degree on these $q$ positions, taking the highest term. Each mixed contraction on them decreases the filtration degree, so the remaining $m=a-M-\epsilon-q$ low positions form a \emph{core} that is harmonic on its own in the leading term. Dropping the symmetries on the removed positions gives an upper bound. Keep $\chi$ on the core of $m$ positions and the ordinary high ties.

Decompose on the core at labels $\gamma,\rho$. The factors multiplying its harmonic multiplicity are the prescribed weight dimensions, with the indicated ordinary character, in the two skew modules $S_{\alpha/\gamma},S_{\Lambda_i/\rho}$ on the other positions. Here we take the simultaneous character $\chi$ for permutations of each ordinary high class on the tensor product of the two weight spaces. This follows by associativity and skew branching. On the core apply Lemma~\ref{strips} successively $r_*$ times, keeping the same cutoff on actual upper degree and increasing the charge by one at each step. Write $(\xi_0,\zeta_0)=(\gamma,\rho)$ and $(\xi_j,\zeta_j)$ for the successive labels. At step $j$ we use the strips
\[
       \xi_{j-1}/\xi_j,\quad (w,\zeta_{j-1})/\zeta_j,
       \qquad\text{of sizes }u_j,\quad u_j+w-m.
\]
The successive $\zeta_j$ have width at most $w$ and increase in height by at most one per step. The chain requires joint injectivity at every intermediate pair of core labels. The sparse argument and the proof in \S\ref{far} verify it uniformly.

For fixed final core labels and the ordered $u_j$, the entire sum, including the choices of $\gamma,\rho$, fits into one pair of skew modules
\[
     S_{\alpha/\xi_{r_*}}\otimes S_{\Lambda_g/\zeta_{r_*}} .
\]
Use $r_*$ additional letters, called markers. Use the skew Schur coproduct to branch in these letters at the inner edges in reverse order. Each new single-letter skew factor is one-dimensional precisely for a horizontal strip of its prescribed size. The boundaries in the upper skew are $\xi_{r_*}\subseteq \cdots\subseteq\xi_0$. In the lower skew they are
\[
   \zeta_{r_*}\subseteq(w,\zeta_{r_*-1})\subseteq
   (w^2,\zeta_{r_*-2})\subseteq\cdots\subseteq(w^{r_*},\zeta_0).
\]
Thus the final lower complement is the original skew translated vertically by $r_*$. Each boundary can be recovered by ignoring exactly the indicated number of full rows, even with further full rows present. Distinct paths are distinct summands under restriction to the old free letters, including when some marker degrees agree. We keep the markers distinguished at this stage. Their weights are $(u_j,u_j+w-m)$.

\topic{Counting principle}
Call a source summand of dimension $d_\sigma$ a request $\sigma$, after summing over the intermediate labels above. We prescribe final degrees so that each target summand so obtained has dimension at least $d_\sigma$. If each request has at least $R$ distinct prescriptions and a target summand receives at most $U$ requests, then
\[
 R\sum_\sigma d_\sigma
 \le\sum_{\text{targets }\tau}\ \sum_{\sigma\text{ requesting }\tau}d_\sigma
 \le U\sum_\tau\dim \tau .
\]
At a fixed output list one can keep the final core labels, since these index a direct sum in the target.

\topic{Balanced prescriptions}
For later use, take $n=q+o(q)$ weights with integral total $N'$ and mean $A'=N'/n$. In $[A'/2,2A']$ suppose $o(A'/q^2)$ values are forbidden, with $A'/q^2\to\infty$. We can choose at least $(c_0 A'/q^2)^{n-2}$ strictly increasing lists of allowed integers in this interval with the given sum. For $j=1,\ldots,n-2$ use disjoint intervals of half-width $.001 A'/n^2$ centered at
\[
               A'+\frac{(j-(n-1)/2)A'}{5n}.
\]
Their centers sum to $(n-2)A'$. The sum of all deviations from the centers is $O(A'/n)$. For the last pair choose one integer in $[.6A',.7A']$ by a fixed rule so that both it and the complementary entry are allowed. At most twice the number of forbidden values are ruled out. The larger exceeds $1.2A'$. Removing the extremes recovers all choices.

\subsection{Sparse and large lists}

Use \S\ref{chain} with $H_0=0$ and only the order-zero test on the core at every step. Since $w-m=M+\epsilon+q+p\gg K+|k|+g$, the auxiliary test of \S\ref{pieri} works with no projection $\Pi_J$, by applying $E_{j0}$ once at each core position.

Choose an interval $[l,l+r_*]$ vacant among the $M$ ordinary high degrees, with $l$ between $a^{.345}$ and $2a^{.345}$ in the sparse range, or between $a^{.52}$ and $2a^{.52}$ in the large range. The numbers of degrees that can obstruct this are $O(a^{.34})$ and $O(a^{.48}L)$ respectively, the latter by lower area. Thus at most $r_*+1$ choices of the left endpoint per obstruction are lost, fewer than the interval of choices available. Write $B'$ for the count above $l$, $S'=M-B'$. Then $r_*B'=o(l)$ and $r_*l=o(d)$. Transfer $r_*$ upper units from each position above $l$ to the first removed position. Its degree stays $o(l)$. Those $B'$ positions have achieved charge $p$.

\begin{enumerate}
\item If $S'\le d/(3r_*)$, supply $r_*$ lower units from the donor to each of those $S'$ positions.
\item Otherwise, if classes of size at most $d/(4r_*)$ cover at least $4l$ of the $S'$, choose whole such classes of total size in $[4l,4l+d/(4r_*)]$. Supply $r_*$ lower units to each of these positions from the donor. Each marker supplies one lower unit to every other position of the $S'$.
\item Otherwise take the largest degree $t<l$ of multiplicity above $d/(4r_*)$. Use $5l$ positions there and all positions of degree strictly between $t$ and $l$. Their count $R$ lies in $[5l,9l]$. Give one upper and $r_*+1$ lower units to each of these from the donor. Each marker supplies one lower unit to each unselected position of the $S'$.
\end{enumerate}
In the third case $d/(4r_*)>5l$ eventually, and fewer than $4l$ positions lie strictly between $t$ and $l$, so the selection is possible. Use $R=0$ in the first two cases. All transfers are injections by two-letter strings. The donor keeps at least $d/2$ in both alphabets. A marker when used retains at least $4l$ since its initial lower degree exceeds $S'$ by $u_j+B'+\epsilon+q+p>0$. The moved interval in the last case ends at or below $l$, while the group above $l$ stays strictly above $l$. No two originally different classes merge. Each transfer product commutes with permutations within the surviving classes. In particular the splitting of a class needs no averaging across unrelated old positions.

The $n=q+1+r_*$ special positions are the donor, the removed slots and the markers. Their upper and lower sums are
\[
     N'=d+\sum_j u_j+\sum_j g_j+r_*B'-R,\qquad N'+np
\]
by the charge identity. Indeed each of the $a$ ordinary positions requires $r_*$ extra units of charge. Each marker starts with excess $w-m-p=M+\epsilon+q$ over its prescribed charge and the core has already gained $mr_*$ units. The mean $A'=N'/n$ is $\gtrsim a^{.365}$ or $\gtrsim a^{.595}$ in the two cases. Apply the balanced prescription of \S\ref{chain}, forbidding ordinary degrees, and prescribe corresponding lower weights larger by $p$. The $q$ removed positions have degrees $o(A')$ in both alphabets. For partial sums of the $j$ smallest entries with $j\le q$ this proves majorization by the initial special lists. For the rest, the largest $j\le r_*+1$ starting entries sum to at least $(1-o(1))jN'/(r_*+1)$ by averaging the largest $r_*+1$, while the prescribed sum is at most $j(2A'+|p|)$. Hence weight permutations and transfers toward equality inject into each prescription in both alphabets. The ordinary character is preserved. All special positions now have distinct high degrees separate from ordinary ones, so no additional symmetry is imposed.

The counts are at least $a^{.353q}$ or $a^{.58q}$, since $B'=o(A'/q^2)$. At fixed output list all special degrees exceed $a^{.36}$ or $a^{.58}$ respectively. Only $B'+n$ positions could qualify, so the special positions can be distinguished in at most $a^{.345q}$ or $a^{.49q}$ ways. Record $d$, the ordered $u_j$, $l$, the case and $t$ if needed, and the ordered $g_j$ at cost $a^{O(1+r_*)}K^q$. Recover the ordinary degrees by reversing the shifts. The exponent margins per removed position are at least $.353-.345-.001-o(1)$ and $.58-.49-.001-o(1)$, respectively. Both exceed $.002$.

At $g=1$ we must also check the reservation. If any final degree is at least $H$, then $N'\gtrsim H$, since the ordinary degrees are at most $d+1$ and $N'\ge d-o(d)$. Thus \emph{all} special degrees exceed $D_0$ eventually. This avoids the reserved lists.

\subsection{Dense lists}\label{den}

Here we cannot count on a vacant interval. We allow ties and use Lemma~\ref{projected-transfer} to distinguish positions that receive a letter from the new position. Return to the initial data before \S\ref{chain} and keep the same donor through all $r_*$ steps. When $j$ new positions are present, including the donor if it was introduced in \S\ref{rotation}, all ordinary positions have charge $c'=k+j$ and the other positions have charge $p$. The labels are $\alpha,\Lambda_j$. Previously introduced positions other than the donor are distinguished by their degrees. The new position will have charge $p$ as well. Thus $ac'+jp=ak+jw$ records the total charge.

Remove $q$ low positions just as in \S\ref{chain}, but use the entire multiplicity space at full labels, without branching on the remaining core. Take the incidence quotient on that core alone. Use $M,d,F_*,g_l$ for current list data. At stage $j$ there are at least $4a^{.34}$ ordinary positions other than the donor of degree at least $3a^{.34}-j$. The auxiliary degrees other than the donor are unique and mutually at distance at least three. At the beginning of a step the donor degree lies in $[D_0-4j a^{.055},a^{.60})$ and in particular is at least $D_0/2$. The exceptional larger expenditure at gap one occurs only in a final step. Adjoin a position $0$ of upper degree zero and lower degree $w$, changing the lower label to $\Lambda_{j+1}$. This preserves the dimension exactly. Indeed the only horizontal strip of length $w$ removable there leaves $\Lambda_j$. Enlarging the lower row space preserves all earlier multiplicities since the core incidence quotient is a polynomial functor of it. Throughout the free-position representation at this full label no lower degree can exceed $w$.

Choose $t\in[a^{.34},2a^{.34}]$ at distance at least three from all earlier auxiliary degrees, with at most $t-q-\epsilon$ current ordinary high positions of degree $t$. Otherwise the total upper mass would be $\Omega(a^{1.02})$, exceeding $P=O(a^{1.00001})$. Use increasing degrees $e_l$ in $[a^{.05},2a^{.05}]$ for the removed positions, except that at $g=1,d\ge H$ use $[a^{.375},2a^{.375}]$ for $e_q$. Set
\[
                d'=d-q-\epsilon-\sum_{l=1}^q(e_l-g_l).
\]
The donor remains $\gtrsim D_0$. Indeed the total cost without a large $e_q$ is $O(g a^{.055})=o(D_0)$, and a large $e_q$ costs $o(H)$.

Take a set $U$ of $t-q-\epsilon$ ordinary high positions other than the donor, including the entire degree $t$ class. Fill its remaining places from current degrees at least $2.8a^{.34}$, avoiding degrees $d'+1,e_q+1$. At every stage there are at least $4a^{.34}$ positions in this pool before the exclusions. The original $F_*$ counted in the dense case can lose only one unit per step. There are at least $a^{.04q}$ prescriptions for the $e_l$. Indeed require that neither $d'+1$ nor $e_q+1$ be a degree occurring at more than a tenth of the positions in this pool. There are at most ten such degrees. At least $.8$ of the pool remains. Use disjoint ordered intervals of length $\gtrsim a^{.05}/q$ for the small entries, choosing $e_q$ first and varying $e_1$ last to enforce the exclusions. Only boundedly many values are forbidden. Fix a choice of $U$ for each prescription.

Give $e_l-g_l$ upper and $e_l-g_l+1$ lower units from the donor to each removed position, and $q+\epsilon$ upper units from the donor to zero. Give one upper unit from every position of $U$ to zero, starting with the entire degree $t$ class. Each step is injective, including a possible final transfer from degree $t$ to degree $t-1$. The donor has charge $c'+1$ if ordinary and $p$ otherwise. Zero now has the unique degree $t$. No old degree $t+1$ moved down, and all earlier auxiliary degrees remain unique by their spacing. The positions in $U$ and the removed slots have achieved charge $c'+1$.

Put $J=U\cup\{\text{donor and removed positions}\}$, so $|J|=t+1-\epsilon$. From zero give one lower unit to each unchanged ordinary high position. On the lower free-position representation use $\Pi_J$ from \S\ref{pieri}. Before these transfers the degree at zero is maximal, so the initial vector lies in the kernel defining this projection. While transferring, the degree there remains at least $w-M\sim a$, the total degree on $J$ is $O(a^{.34+.60})=o(a)$ and each recipient degree is $o(a)$. Hence Lemma~\ref{projected-transfer} makes the intended product followed by $\Pi_J$ injective.

Average to $\chi$ over permutations of equal ordinary high degrees, fixing the donor at intermediate steps. At the final step include the donor even if it was special. Earlier auxiliary positions and zero are unique. A translate of $J$ different from the test set misses a test index, so this index received a unit from zero. The projected term vanishes. Permutations preserving $J$ fix the removed positions and donor separately within $J$, by the distinct degrees and the exclusions in the choice of $U$. All other surviving ties inside or outside $J$ respect original equal classes, with equivariant transfers. In particular a prescribed $e_l$ may coincide with the degree of a previously removed position, now an ordinary position outside $J$. Swapping them moves $J$ and is killed. The new small prescriptions remain distinguishable inside $J$. Thus the signed average retains a positive scalar multiple of the projected input. 

The same test separates distinct orbits of $J$ at fixed output and fixed $t$, since all such sets have the same size. This is a direct-sum assertion for the \emph{unprojected} averaged images. Indeed, given a vanishing sum of averaged images, testing with a representative $J$ kills all other orbits and recovers the corresponding vector injectively. We now work with the averages themselves.

\topic{Completing the low transfers}
The remaining lower degree at zero is $w-M+|U|=m+t+p$. There are $m=a-M-\epsilon-q$ positions still to receive a unit each.

Transfer one to each core position by $E^Z_{i0}$. The operations preserve the incidence ideal on the core, since they differentiate only at zero and multiply at the core position. They commute on the quotient. The entire product preserves both characters. We need injectivity at each step on the whole preceding sum.

Apply Lemma~\ref{kos} with upper degree first, $J_0=\lfloor\sqrt K\rfloor$ in place of $J$, and $g_0=|k|+g$. Each core charge is $c'$ or $c'+1$. Use the same norm ratios \eqref{kos-weights} throughout. The number of positions minus the two row ranks is at least $a/L^2-M-q-g-1$, while the loss is
\[
 O\left(P/J_0+J_0(J_0+|k|+g)P/K^2\right)=O(a^{.99951})=o(a/L^2).
\]
Thus the first Laplacian has lower bound $G=a/(4L^2)$. The positive spectrum in degree zero has the same lower bound, since the adjoint differential maps an eigenvector with positive eigenvalue to a nonzero eigenvector in degree one.

Take a unit weighted harmonic representative $v$ before supplying position $i$, at degree $R_0$ on zero. Let $\E_v j_i$ denote the expectation of the upper degree at $i$ under squared normalized coefficients. For the norm on the quotient we have
\begin{equation}\label{low-transfer}
 \|[E^Z_{i0}v]\|^2\ge R_0-\E_v j_i-|c'|-1-\frac{R_0}{G}\E_v j_i .
\end{equation}
Indeed the two-letter commutator gives the first three terms for the ambient squared norm. Commuting a mixed adjoint through the transfer leaves only $a_{j_i}\partial_{X_{xi}}\partial_{Z_{y0}}v$. Summing the squared norms over row pairs costs at most $R_0\E_v j_i$ since one factor $a_{j_i}$ cancels on changing the metric and the other is at most one. The gap gives the stated bound for the squared norm lost on projection.

In our application $R_0\ge p+t+1$, so $R_0/(K+|k|+g)\to\infty$. Since $j_i<K=o(G)$, each map on the quotient is injective. Thus the direct sum distinguished by the high-position tests survives completion on the core. This avoids any need to commute $\Pi_J$ past the harmonic projection.

\topic{Iteration and counting}
At each output list retain the value of $t$ with largest total requested dimension. This loses at most a polynomial factor, since the number of possible $t$ is $O(a^{.34})$. Within each orbit of $J$ retain the largest request. For this choice the preceding argument bounds the sum over the orbits by the target dimension. The small prescribed $e_l$ are read off inside $J$ since $U$ began at degree $t$ or above. Supply the donor data, the possible large $e_q$, previous auxiliary degrees and ordered $g_l$ at cost $a^{O(1+g)}K^q$. On the remaining members of $J$ undo the single decrease. This recovers the entire old list. Thus the $a^{.04q}$ prescriptions yield a gain of at least $a^{.02q}$.

For the next step take the direct sum of the entire allowed spaces at the reached lists, with previous auxiliary degrees and donor distinguished. Each reached list satisfies the same induction bounds on large positions, donor size, total high count and distinct auxiliary degrees regardless of preimage. Indeed at most $q$ new ordinary high positions arise per step and even after $g$ steps the total is $O(a^{.999}L)$. Thus one can apply the next comparison on all of this sum. At the final step every symmetry is imposed. If $g=1$ and $d\ge H$, the two degrees $d',e_q$ exceed $D_0$. If $g=1$ and $d<H$, every final degree is below $H$. In both cases the reservation remains untouched. This completes the small-displacement case.

\section{When the repeated row is far below the mean}\label{far}

It remains to treat the case in which the repeated row is much shorter than the mean. Fix $\delta=10^{-5}$, $D=b-w\ge a^\delta$ and $w\ge a^{1-\delta/10}$. At a position of upper degree $D+j$ the source and target lower powers are $j$ and $j+g$ respectively. Separate at residual $j\ge K_1=\lceil a^{.52}\rceil$. There are $M=O(a^{.48}L)$ high positions. Here the abundant upper degree enables differentiation on nearly all the others, with no analytic rotation estimate.

\topic{Choosing an upper direction}
Call the rows of $\alpha$ of size at least $a^{1+\delta/4}$ the large rows. They number $O_B(1)$ for this fixed $\delta$. Indeed each gives a logarithmic contribution to $J_a$. The other rows have total $O_B(a^{1+\delta/4}L)$ by the chord bound on their spreads and $\mu-w=O_B(L)$. Since $|\alpha|=aD+Q$ the large block is nonempty.

Remove all $M$ high positions and $q_1=\lceil a^{.01}\rceil$ low positions of ordered residuals $g_l<K_1$. Use \S\ref{chain} with this $q_1$, $i=0$, $m=a-M-q_1$ and $r_*=g$. On the same core use the strip lemma repeatedly, keeping the actual upper cutoff $D+K_1$. At each step the upper label $\gamma$ is contained in $\alpha$, and the lower label $\rho$ has width at most $w$ and size at most $Q+gw=O(aL)$. Every core upper degree is at least $D-g\ge .99D$ eventually since $g=O(a^{10^{-6}}L)$. Use $m_l=m$ for the number of these low positions. The following argument establishes the required injectivity at every step, for \emph{all} these intermediate labels.

Every monomial of a nonzero highest vector $f$ has at most $O(a^{1-3\delta/4}L)$ low positions with less than $D/3$ letters in the large block, by its tail bound. Rotating just the large block leaves the bound unchanged.

Let $l_0=\lceil a^{\delta/4}\rceil$. At any fixed local degree $d_0\ge D/3$ in the large block of rank $r_0$, Haar averaging the first axis $x$ of that block makes the marginal at this position proportional to identity on $\Sym^{d_0}\C^{r_0}$. The probability under squared Fischer coefficients of an $x$ exponent below $l_0$ is therefore
\[
     \frac{\sum_{i<l_0}\dim\Sym^{d_0-i}\C^{r_0-1}}
                 {\dim\Sym^{d_0}\C^{r_0}}=O(l_0/D),
\]
zero in rank one. Conditioning on position totals commutes with these rotations. Thus for some frame a nonzero monomial has only $O(a^{1-3\delta/4}L)$ low exponents below $l_0$.

In this frame choose among nonzero monomials one minimizing $\sum_{\rm low}(l_0-d_i)_+$ and then $\sum_{\rm low}d_i^2$, where $d_i$ is the exponent of $x$ at position $i$. The first minimum is at most $O(l_0 a^{1-3\delta/4}L)$, so at most $a^{1-\delta/2}$ low exponents are at most $l_0/2$. Fix all other upper exponents. The charges fix the current lower degrees $j_i$ (including all charge increments so far) for the selected term. Choose $1\le t\le l_0/2$ so that
\[
       \sum_{\substack{i\text{ low}\\d_i=t\text{ or }t+1}}j_i
                  =O(a L/l_0)=o(w).
\]
This follows by summing over $t$. Take $I=\{i\text{ low}:d_i>t\}$ and $H'=|I|$.

\topic{Removing the ambiguity}
In $F_{H'}(f)$ extract the indicated upper monomial with exponents $d-\mathbf1_I$. Any competitor differentiating on $I'$ must have begun with exponents $d-\mathbf1_I+\mathbf1_{I'}$. Every change moves a unit from a value at least $t+1$ to one at most $t$. Such moves do not increase the convex deficit and strictly decrease the square sum unless they only interchange $t+1$ with $t$. The two minima force precisely this last alternative.

The coefficient of the chosen upper term is still lower highest of type $\rho$. Test the sum by the auxiliary position in \S\ref{pieri}, followed by $\Pi_J$ for $J=\{i\text{ low}:d_i=t+1\}$. Every competing term omits some $i\in J$ from its derivatives and is killed. On the intended term the initial degree at zero is maximal, so the vector starts in the kernel defining $\Pi_J$. The intended coefficient remains nonzero by Lemma~\ref{projected-transfer}, since the number of transfers is
$m-H'\le a^{1-\delta/2}=o(w)$, the total initial lower degree on $J$ is $O(aL/l_0)=o(w)$ since $\delta/4>\delta/10$, and every recipient starts below $g+K_1=o(w)$. The projected injections therefore apply. This proves joint injectivity over the allowed orders and directions. Although the frame can depend on the input, the full space of directional tests is fixed.

\topic{Balancing the new positions}
By Lemma~\ref{strips}, the upper strip sizes satisfy
\[
      m-a^{1-\delta/2}\le u_i\le m,\qquad
         U_i=u_i-D=w-g-(a-u_i)\sim w .
\]
Apply the joint skew branching of \S\ref{chain}. In the free positions subtract $D$ from each upper weight when comparing lists. This preserves differences. The markers start with displayed upper weights $U_i$ and lower weights $U_i+M+q_1+g$. At the $M$ old high and $q_1$ removed positions both displayed weights agree. We want the lower weights to finish $g$ higher than the displayed upper ones.

Among the ordinary high residuals choose a vacant interval $[l,l+g]$ with $a^{.78}\le l\le2a^{.78}$. Only $O(a^{.22}L)$ positions can reach this interval and $g=O(a^{10^{-6}}L)$. Give $g$ upper units from each of the $B'$ ordinary positions above $l$ to the first removed position. Each marker gives one lower unit to every ordinary high position below $l$. These maps are injective. Indeed $g_1+gB'=o(l)$ and the markers retain lower weights at least $U_i\sim w$. The two ordinary groups stay disjoint.

The $n=q_1+g$ remaining positions have upper sum $N'\sim gw$ and lower sum $N'+ng$ in the displayed convention. Here $g=o(q_1)$, $q_1(K_1+gB')=o(w)$ and the mean $A'=N'/n$ is at least $a^{.989}$ eventually. Use the prescription of \S\ref{chain}, with $q_1$ in place of $q$, avoiding all ordinary final degrees. In each alphabet the $q_1$ small initial entries are $o(A')$, and the largest $j\le g$ entries have sum $\gtrsim jw$. These prove both majorizations. Restore $D$ for the upper weights. Independent two-letter injections give the required final charges and retain all ordinary symmetries.

There are at least $a^{.95q_1}$ choices. At fixed output the special positions can be identified in at most $a^{.02(q_1+g)}$ ways since the relevant lower degrees exceed $a^{.988}$ and the total is $O(aL)$. Supply the ordered $g_l$ at cost $K_1^{q_1}$, and $l$ and all $u_i$ at cost $a^{O(g+1)}=a^{o(q_1)}$. Reverse the shifts to recover all other degrees. The exponent margin per removed position is at least $.95-.52-.02-o(1)>.4$, proving the comparison and completing Theorem~\ref{new}. \hfill$\square$

\begin{corollary}\label{cor:gain}
Under the hypotheses of Theorem~\ref{new}, for all sufficiently
large $a$ one has
\[
             T\ge a^{.001q} S,\qquad q=\lceil a^{.005}\rceil .
\]
\end{corollary}
\begin{proof}
Section~\ref{far} gives a gain of at least $a^{.4q_1}$ in its
range. In Section~\ref{long} the sum of the at most six contributions
$C_\nu$ is at most $6a^{-.002q}T$. It remains to bound the all-low
contribution of Section~\ref{rotation} when $g=1$. For $g\ge2$
the output of the rotation is already among the six contributions.

This contribution is at most the dimension $R_{\rm low}$ of the reserved
target summands. At cutoff $D_0=\lceil a^{.37}\rceil$ each has one free position of upper
degree $d\ge H=\lceil a^{.39}\rceil$ and $a$ low positions, all of charge $p$. Remove
$q$ fixed low positions as in Section~\ref{chain}. Filtering by
their total upper degree and retaining their ordered degrees
$v_1,\ldots,v_q<D_0$ bounds $R_{\rm low}$ from above by the sum of the
resulting dimensions. The remaining low positions are harmonic
on their own and retain their character. Indeed contractions on
removed positions lower the filtration degree, so the remaining
contractions kill the leading part separately at each ordered tuple.
For fixed $d$ and $(v_1,\ldots,v_q)$ take all row decompositions
together as one request.

Choose strictly increasing integers $e_1,\ldots,e_q$ in
$[H/(4q),H/(2q)]$. Dividing this interval into $q$ disjoint half-open
subintervals gives at least $(H/(5q^2))^q$ choices.
For each $j$ transfer $e_j-v_j$ units in each alphabet from the
free position to the $j$th removed position. The final donor degree
is $d'=d-\sum_j(e_j-v_j)\ge H/2$. Thus every transfer is injective
by the two-letter strings, since the common charge cancels in the
degree difference. The operations preserve the row labels and do
not touch the remaining low positions.

All $q+1$ new high degrees are distinct and exceed $D_0$.
Lemma~\ref{kos} therefore counts the full output space at this
list without further symmetry conditions on the high positions.
The largest degree gives $d'$ and the others give the $e_j$ in
order. Given the $v_j$ we recover $d$, so each list receives at
most $D_0^q$ requests. The counting principle gives
\[
 T\ge \left(\frac{H}{5q^2D_0}\right)^q R_{\rm low}\ge a^{.009q}R_{\rm low}
\]
for large $a$, since $.39-.010-.37=.010$.
Consequently $S\le(6a^{-.002q}+a^{-.009q})T$ when $g=1$ in this range.
Thus for $S>0$ the three lower bounds for $T/S$ are
$a^{.4q_1}$ in Section~\ref{far}, $a^{.002q}/6$ for the
remaining gaps $g\ge2$ and $a^{.002q}/7$ for the remaining
case $g=1$. Since $q_1=\lceil a^{.01}\rceil\ge q$, each suffices. For $S=0$
there is nothing to prove.
\end{proof}

\section{A fixed positive power of first-row excess}\label{top-excess}

When the largest excess over the mean is at least a fixed power of $a$,
we can use a single position to supply a sequence of transfers. In the
last transfer the location of that position must still be recognizable
after averaging. We first look for an unused degree to mark it.
If every degree of the chosen interval occurs, the abundance of positions
in the interval instead pays for a second projection.

\begin{proposition}\label{prop:power} Fix $C,\epsilon>0$. Write $L=\log a$, $b=a+g$, $1\le g\le CL$, and $\lambda\vdash ab$. If
\[
 E=\sum_i(\lambda_i-b)_+\le CaL,\qquad \lambda_1-b\ge a^\epsilon ,
\]
then for all sufficiently large $a$ one has $[s_\lambda]h_b[h_a]\ge [s_\lambda]h_a[h_b]$. The constants may depend on $C,\epsilon$.
\end{proposition}

The source has zero coefficient if $\ell\lambda>a$ by Pieri. Pad by zeros otherwise.

\subsection{Model, norms and parameters}\label{sec:power-model}

Since $\sum|\lambda_i-b|=2E$, one may choose an integer $w=b+k$ occurring at least $a/L^2$ times with $|k|=O_C(L)$. Indeed at least half the rows are in a fixed multiple of $L$ about $b$. Write $p=w-a=k+g$ and
\[
 \lambda=(w^a)+(\alpha,0,-\beta_{\rm rev}),\qquad
 \Lambda_j=(w^j,\beta),\qquad \chi=\operatorname{sgn}^w .
\]
Here $|\alpha|+|\beta|+gw=O_C(aL)$, $\alpha_1\ge a^\epsilon/2$, $\beta_1\le w$, and $\ell\alpha+\ell\beta\le a-a/L^2$. The rational Cauchy realization and truncated Koszul calculation are given in Section~\ref{split}. The two row labels are $(\alpha,\Lambda_j)$ at stage $j$. At the endpoints take the $\chi$ multiplicity for permutations of the positions at lower degree minus upper degree $k$ or $p$, respectively. Upper letters are denoted $X$, lower letters $Y$ or $Z$. At stage $j$ there are $a$ ordinary positions of charge $c=k+j$ and $j$ distinguished additional positions of charge $p$. Impose $\chi$ on the ordinary positions. At the final stage impose it on \emph{all} positions. We only need the intermediate spaces specified below, and make no assertion identifying them with the endpoints.

Choose $0<\tau<\min(.005,\epsilon/30)$ and round positive powers up. Use
\[
 K=a^{.01\tau},\quad q_*=a^{.03\tau},\quad q=a^{.05\tau},
 \quad H=a^{.1\tau},\quad A=a^\tau,\quad D=a^{3\tau},
 \quad H_0=a^{4\tau}.
\]
Split at upper degree $D$ and refine to $K$. Each prescribed unordered list of ordinary high degrees (at or above cutoff) carries free position factors, with character $\chi$ on each equal class. Keep the incidence quotient on the remaining low positions, setting products reaching the cutoff to zero. Equivalently take the orthogonal representative killed by all mixed adjoints on this low set. Always use the two full row labels. This is an exact sum of nonnegative multiplicities, by Section~\ref{split} with $J=\lfloor L^4\rfloor$, the two possible offsets $O_C(L)$ from the smaller-degree cut, and $E_0=O_C(aL)$. There are $O_C(aL/K)=o(a/L^2)$ high positions. Removing $O(q+g)$ other positions from the quotient or using $j\le g$ further lower rows leaves enough slack for all the stated gaps. Refinement inside a fixed set of free positions and on a truncated low space is included in that lemma.

Here and below an excision of $q'$ low positions means the following upper bound. Forget their symmetries and filter harmonic representatives by total upper degree on those positions. At the largest degree the other positions alone must be harmonic, since every removed-position contraction lowers the degree being filtered. Resolve the individual excised degrees $u_l<K$ there. This gives the sum of dimensions of the full multiplicity spaces with just those positions freed, keeping the remaining low character. Splitting a donor from its high tie without retaining that part of the character is another upper bound. We never count individual choices within a class of identical degrees.

\subsubsection*{Norm estimates used in successive transfers}

Work in the Fischer metric on free positions. On the low quotient
use the weighted norm of Lemma~\ref{kos}, with
$J_0=\lfloor\sqrt K\rfloor$, $g_0=|k|+g$ and successive ratios
$b_l$ of squared weights as in \eqref{kos-weights}.
They are independent of the lower degree. If low charges are an arbitrary mixture of $c,c+1$, the first Koszul Laplacian has gap $G=a/(4L^2)$. Indeed the loss in Lemma~\ref{kos} is
$O_C(aL/\sqrt K)=o(a/L^2)$ for this choice of $J_0$.
The rank slack is at least $a/L^2-O_C(aL/K+q+g)$. The proof applies to each total degree at most the one specified here and to spectator factors. It gives the same gap for the positive spectrum of the degree-zero operator by intertwining. The case of no upper or lower variables needs no gap estimate.

Write $E_{ij}$ for transfer of a single unit from $j$ to $i$ within the chosen alphabet. Two free positions of degrees $R,d$ give squared gain at least $R-d$ from the first to the second by the two-letter commutator. For a free position 0 of lower degree $R$ transferring to a low position $i$ of upper degree $l_i<K$, the operation on the quotient is well defined and transfers commute. At a unit harmonic representative $v$ the estimate \eqref{low-transfer} gives squared gain at least
\begin{equation}\label{eq:power-low-gain}
 R-\mathbb E_v l_i-|c|-1 - R\,\mathbb E_v l_i/G .
\end{equation}
Indeed the ambient commutator gives the first three terms and mixed adjoints on the output commute through the transfer up to $b_{l_i}\partial_{X_{xi}}\partial_{Z_{y0}}$. Summing squared norms of this error loses at most $R\mathbb E_v l_i$ since one factor $b_{l_i}$ cancels against the metric change and the other is at most one. Projecting incurs the indicated loss by the gap. In the applications $R\gg K+|k|+g$ with a diverging ratio. This is an injection on the whole preceding space. The product giving one unit to every low position respects the low character, irrespective of whether partial products do.

We use one more operation of Section~\ref{pieri}. Starting at lower degree $w$ on 0 in type $(w,\rho)$, one can detect a set $J$ of other free positions receiving no unit from 0 by projecting to $\bigcap_{i\in J}\ker E_{0i}$ in the lower alphabet. This kills any product using a transfer from 0 to one of $J$. It remains injective on the intended transfers to other free positions provided the current degree of 0 exceeds the total lower degree on $J$ plus that of the next recipient. This follows from the projected transfer estimate in Section~\ref{pieri}. The degree-$w$ input lies in the initial kernel. Distinct sets $J$ of the same size within a fixed output orbit can thus be separated before completing the low transfers. The latter must act on the unprojected vectors. Nothing requires the detecting projection to commute with low harmonic projection.

\subsection{Obtaining a donor}

Partition the source into two families.

\topic{Case N} There is an ordinary upper degree $d\ge D$. Use a maximum ordinary degree as donor. Start at $i=0$ and put $\nu=1$.
\topic{Case A} All upper degrees are $<D$. Apply Lemma~\ref{strips} and Proposition~\ref{rotation-test} with $m=a$, $K_0=a^{3.1\tau}$ and test order $H_0$ in place of the order there, using the unweighted harmonic representative. We obtain a distinguished additional position of upper degree $d\ge H_0$ and lower degree $d+p$. Ordinary positions remain below $D$ at charge $k+1$. This is the donor. Start at $i=1$ and put $\nu=0$.

We record the changes of scale in the rotation argument. In Section~\ref{rotation} the initial letter degree $A$ is $\alpha_1\ge a^{18\tau}$. Local degrees stay below $K_0$. The same padding and gamma concentration apply. The norm ratios use $H_0 K_0=o(\alpha_1)$, and $H_0L=o(a/L^4)$, $|w-a|+L^2=o(H_0)$ suffice for the radial tails. In the marked moment estimate, the extra marks on repeated positions cost at most $(O(aL))^{1/2}K_0^{1/2}$ choices per marked atom in a new repeated cluster, while the available positions on holes or previously named locations cost $O(H_0K_0)$. Both are $o(a)$ by a power. For small total occupation $B_0\le L^{3/2}$ the factorial loss on additional marks is polylogarithmic per mark, as in Section~\ref{rotation}. Larger occupation uses its $1.9$ tilt. In Newton's summation $H_0 K_0=o(a)$ and
\[
 \frac{K_0H_0}{\alpha_1}\max(1,H_0^2K_0/a)\le a^{-10\tau}
\]
eventually. The conclusion is joint injection by the width test and its further derivatives. Section~\ref{pieri} restores both strips at the distinguished position. No sign or bottom-row hypothesis enters here.

For $g=1$ this finishes A. Reserve the target summands with precisely one upper degree at least $D$, that one at least $H_0$. All later constructions at $g=1$ will avoid them. For $g>1$ no reservation is needed.

\subsection{Conventions for the free-position operations}\label{sec:power-free}

During the next three steps we use $i$ in place of the stage index $j$, $M$ for the number of ordinary high positions including any ordinary donor, and $g_l$ for the ordered excised upper degrees. A current record comprises the ordinary high list, charges and additional position degrees. Always take the full associated multiplicity at the enlarged spaces of Section~\ref{sec:power-model}. A free new position 0 at upper degree zero and lower degree $w$ preserves multiplicity on changing $\Lambda_i$ to $\Lambda_{i+1}$ since removing a horizontal strip of size $w$ leaves only $\Lambda_i$. Enlarging the row alphabet leaves old multiplicities unchanged by functoriality of the quotient. All high-position projection and low completion steps use the estimates of Section~\ref{sec:power-model}.

\subsection{Nonterminal donor step}\label{sec:power-nonterminal}

Use this step at $i=0,\ldots,g-2$ in N and at $i=1,\ldots,g-2$ in A. Put
\[
        q_i=\lceil a^{.03\tau}\rceil+3i,\qquad t_i=q_i+\nu.
\]
The additional positions other than the possible A donor are precisely the distinct earlier $t_j$'s. They satisfy $K<t_j<a^{.04\tau}$ eventually. They remain unchanged, including their lower degree. Excise $q_i$ ordinary low positions with ordered upper degrees $g_l<K$ as in Section~\ref{sec:power-model}. The new position 0 is introduced at degree 0 on the upper side, $w$ on the lower. This is the multiplicity-preserving operation of Section~\ref{sec:power-free}, valid in the incidence quotient for the remaining core. At the enlarged lower label $\Lambda_{i+1}$ the horizontal removal of all $w$ columns uniquely leaves $\Lambda_i$.

Choose $q_i$ distinct increasing upper degrees $e_l$, in $[a^{.5\tau},2a^{.5\tau}]$ if $d<a^{.60}$ and $[a^{.53},2a^{.53}]$ otherwise. Make the following two-letter moves.
\begin{equation}\label{eq:power-donor-moves}
 \begin{array}{l|c|c}
    \text{transfer}& X & Y\text{ enlarged}\\ \hline
    \text{donor to excised }l&e_l-g_l&e_l-g_l+1\\
    \text{donor to 0}&q_i+\nu&0\\
    \text{0 to each ordinary high other than donor}&0&1\\
    \text{0 to each remaining low}&0&1
 \end{array}
\end{equation}
The resulting donor degree is $d'=d-q_i-\nu-\sum(e_l-g_l)$. It receives the required charge $c+1$ in N and retains $p$ in A, since its lower loss is $\sum(e_l-g_l)+q_i$. The new position ends at upper $t_i$, lower $w-(a-q_i-\nu)=p+t_i$. Every other ordinary position has charge $c+1$. The new and all earlier additional positions have charge $p\ne c+1$. They require no symmetry with the ordinary positions even if these upper degrees coincide.

The first two transfers are injective by the two-letter strings, as $d'\sim d$ and every $e_l,t_i=o(d)$. Consider first $d\ge a^{.60}$. Choose the $e_l$ and $d'$ to avoid every unchanged ordinary high degree. There are $O_C(a^{.47}L)$ possible obstructions by the lower area bound. Take disjoint intervals of length $\gg a^{.53}/q_i$ and vary the first entry last to exclude the forbidden values of $d'$ as well. This gives a deterministic prescription and needs no replication. The transfers from 0 to the unchanged ordinary high positions are injective if each recipient degree is less than the remaining 0 degree before its step. This last condition requires attention when a recipient itself is macroscopic. The next paragraph specifies the treatment of those positions.

\subsubsection*{Giant recipients}

When $d\ge a^{.60}$, make the following adjustment to \eqref{eq:power-donor-moves} before choosing the $e_l$. Find $L_0\in[a^{.51},2a^{.51}]$ with neither $L_0$ nor $L_0+1$ occupied by an ordinary high degree other than the donor. This exists since $O(a^{.49}L)$ ordinary positions have degrees above the lower endpoint. For the $B_0=O(a^{.49}L)$ such positions above $L_0$, send \emph{one upper unit from each to the first excised position} instead of receiving one lower unit from 0. Reduce the donor's two transfers to this first excised position by $B_0$ each. From 0 send $B_0$ lower units to this same position before the low transfers. In particular $d'$ in this case is increased by $B_0$, and the degree exclusions in the preceding paragraph use this corrected $d'$ and all the surviving ordinary high degrees \emph{after} their shifts. No charge or final $t_i$ changes. Make the upper transfers from the large recipients first, so the receiving degree is bounded by $K+B_0=o(L_0)$ during them. The corrected donor transfers remain positive, since $e_1\gg B_0$. The extra lower transfers are made at remaining 0 degree $w-o(a)$ to a position of degree $o(a)$. All remaining high recipients have degree at most $L_0+|c|=o(a)$. Every move now has the injective direction. The vacancy preserves the stabilizers of the unchanged and shifted classes. Use this corrected rule throughout the giant case.

\subsubsection*{Smaller recipients}

When $d<a^{.60}$ use \eqref{eq:power-donor-moves} unchanged, with any deterministic $e_l$ in the smaller interval. All high transfers from 0 are injective since the remaining 0 degree before the low transfers is $w-o(a)$. There can be ties of the altered ordinary positions with the other ordinary high classes. Before processing the low positions separate them by the projected-transfer proof of Section~\ref{sec:power-model}. Explicitly, let $J$ consist of the $q_i$ excised letters and also the donor if ordinary. They have distinct new upper degrees. They have received no lower transfer from 0. On their lower degrees the total is $O(q_i a^{.60})=o(a)$. The initial lower vector is at maximal 0 degree. Projecting to $\bigcap_{j\in J}\ker E^Y_{0j}$ kills any term supplied from 0 at one of these positions. On the intended terms the total lower degree on $J$ plus the degree of the next recipient is $o(a)$. This is less than the remaining degree $w-o(a)$ at 0, so the projected transfers are injective by Lemma~\ref{projected-transfer}. Thus after averaging to $\chi$ on each final ordinary high class the projected result still detects the old space. A permutation moving $J$ would leave some test position supplied from 0. The surviving permutations fix each modified position in $J$ by its degree and permute unchanged positions only within their old classes. The additional positions are separate by charge. We complete the low transfers on the unprojected averages.

\subsubsection*{Low completion and cost}

For either donor size the remaining core has $m=a-M-q_i$ positions. The last line of \eqref{eq:power-donor-moves} starts at lower degree $m+p+t_i$ on 0 and ends at $p+t_i\gg K+|c|$. To check injectivity in the incidence quotient, take the upper
alphabet first in Lemma~\ref{kos}. Its degree on the core is
$E_0\le|\alpha|=O_C(aL)$. The charges are $c$ or $c+1$, so we
use $g_0=|k|+g$ and $J_0=\lfloor\sqrt K\rfloor$ as in Section~\ref{sec:power-model}.
For $E_0\ge1$ the loss in the lower bound for the Laplacian is
\[
 \left(\frac{2}{J_0}+\frac{4J_0(J_0+g_0)}{K^2}\right)(E_0-1)
 =O_C(aL/\sqrt K)=o(a/L^2).
\]
The two row ranks sum to at most $\ell\alpha+\ell\beta+i+1$.
Thus the slack is at least $a/L^2-M-q_i-g$, leaving the gap
$G=a/(4L^2)$. At degree $R$ on position 0, \eqref{eq:power-low-gain} gives a squared
gain of at least $R-K-|c|-KR/G$ per unit input norm. When $E_0=0$
no projection loss occurs. In both cases $R\ge p+t_i\gg K+|c|$
and $K/G=o(1)$, so the gain is positive.
Every low upper degree remains below $K$ in the quotient. The product over all low positions preserves the low character. This argument and the high-position tests are uniform in all row labels at the prescribed full degrees.

Each transition again has a core below $K$, all other ordinary and additional slots at least $K$, and the stated degree restrictions on the additional slots. Here is the persistence of the donor bounds. At a giant step the decrease of $d$ is $O(a^{.53+.03\tau})$, and at a smaller step it is $O(a^{.53\tau})$. In N take the new maximum at each step, which is at least the new donor degree. Over at most $CL$ steps the cumulative relative decrease is $o(1)$ since while $d\ge D/2$ the two relative losses are $O(a^{-.06})$ and $O(a^{-2\tau})$. This justifies the bound $D/2$ by induction starting at $D$. In A the same reasoning keeps the designated donor at least $H_0/2$, above all original ordinary degrees $<D$. If any giant step occurred then that donor remains at least $(1-o(1))a^{.60}$ thereafter, above all new degrees $\le2a^{.53}$. Otherwise the newly produced ordinary degrees are at most $2a^{.5\tau}$. Thus in A it remains the unique largest degree.

Let each stage contain all records obtained by the stated rules and their \emph{full} associated multiplicities, using a record at most once. At a fixed output the cost to distinguish the old altered positions among at most $a+i+1$ letters, to supply the old ordered $g_l$, the old donor and the possible threshold, and all old additional powers is at most $a^{O(q_i+g+1)}$. The other ordinary letters are recovered by reversing the possible shifts above $L_0$. The loss is allowed even if their images are not independent. Taking one maximal request at each output proves that the input sum is at most $a^{O(q_i+g+1)}$ times the next stage sum. The accumulated loss through all nonterminal stages is
\begin{equation}\label{eq:power-transition-cost}
                     a^{O_C(a^{.03\tau}L+L^2)}=a^{o(q)},
            \qquad q=\lceil a^{.05\tau}\rceil .
\end{equation}

\subsection{Terminal step with a vacant threshold}\label{sec:power-vacant}

Now $i=g-1,\ c=p-1$. Use $q=\lceil a^{.05\tau}\rceil$ excisions, ordinary high count $M$ including the donor in N, and $m=a-M-q$. Exclude the donor from the count
\[
              F=\#\{\text{other ordinary high degrees }\ge3A\}.
\]
Suppose either $d\ge a^{.60}$ or $d<a^{.60},\ F<3A$. In the former case choose $L_0\in[a^{.52},2a^{.52}]$, in the latter $L_0\in[a^{1.5\tau},2a^{1.5\tau}]$, with neither $L_0$ nor $L_0+1$ an ordinary high degree outside the donor. This is possible because the number above the lower endpoint is $O(a^{.48}L)$ in the former case and $<3A$ in the latter. Write $B_0$ for the number above $L_0$ outside the donor. Then $B_0=o(L_0)$ and $L_0=o(d)$.

Introduce letter 0 at lower degree $w$ as in Section~\ref{sec:power-nonterminal}. Here we can perform the entire transfer in the incidence quotient, avoiding an additional width filtration.

\par\noindent 1. The donor sends $q+\nu$ upper units to 0 and one lower unit to each of the $q$ excised positions.
\par\noindent 2. Each of the $B_0$ large other ordinary letters sends one upper unit to the first excised position. From 0 send $B_0$ lower units to that same position.
\par\noindent 3. Each remaining ordinary high letter outside the donor receives one lower unit from 0. Complete the $m$ remaining low positions from 0.

The first transfers are injective by $q+K+|p|=o(d)$. In step 2 the first excised position is still below $K+B_0=o(L_0)$ in upper degree. The lower transfers prior to the core step occur at remaining 0 degree $w-o(a)$ with recipients of lower degree $o(a)$. The vacancy ensures that the shifted classes remain separate from the unshifted ones, and transfers within either class commute with its permutations. The final 0 degree is $p+q+\nu\gg K+|c|$. The same gap argument as in Section~\ref{sec:power-nonterminal} gives an injection on completing the core. All noncore positions are free for these operations, even those temporarily below the high cutoff.

Every charge outside the core is now $p$. On the donor, new letter, $q$ excised letters and previous small additional positions there are
\[
 n=q+g+\nu
\]
positions in all. Their upper total is
\[
 N=d+\sum_{l=1}^q g_l+B_0+\sum_{\rm previous\ small}t_j\sim d.
\]
Every initial upper degree on this set except the donor is at most $K+B_0+q+1=o(E_*)$, where $E_*=N/n$. In the larger and smaller ranges $E_*\gtrsim a^{.595}$ and $E_*\gtrsim a^{2.95\tau}$, respectively. Choose all $n$ prescribed degrees in $[.8E_*,1.2E_*]$, distinct, of the right total and avoiding every remaining ordinary degree, with lower degrees larger by $p$ in the signed sense. As in Section~\ref{long}, or directly, $n-1$ disjoint intervals of length at least $E_*/(30n^2)$ inside $[E_*-E_*/(10n), E_*-E_*/(20n)]$, followed by one balancing entry, give at least $a^{.58q}$ and $a^{2.8\tau q}$ prescriptions, respectively. The possible forbidden values are bounded by $B_0$ per letter because all these degrees exceed $L_0+1$. This is $o(E_*/n^2)$ even with the reflections for the last choice. Both old special lists majorize the new ones by comparing smallest partial sums. Independent two-letter moves after the low transfer therefore inject into each prescription. They preserve the low quotient and its character. The ordinary positions outside this set already carry the required characters. All final special degrees are high and distinct from every other final degree. Hence no final character projection is lost.

At fixed output the $n$ indicated positions lie above $a^{.58}$ and $a^{2\tau}$, respectively. The number of candidates is at most $O(a^{.48}L)+n$ and $3A+n$, respectively. Thus the cost of distinguishing these positions is at most $a^{.49q}$ and $a^{1.1\tau q}$. Supply the old donor, threshold and old additional powers at cost $a^{O(g+1)}$, and ordered $g_l$'s at cost $K^q$. Reverse the ordinary shifts above $L_0$. These data recover the request, since the final prescription is ordered by convention. At fixed output take a request of largest dimension. Each of the two terminal ranges is therefore bounded by the full final multiplicity divided by at least $a^{\tau q}$, for large $a$.

When $g=1$ this avoids the reservation. If any final degree reaches $H_0$, then $d\gtrsim H_0$ since surviving ordinary degrees are at most $d$ and the mean of the special degrees is $N/n\sim d/n$. In particular every special degree exceeds $D$ in that case.

\subsection{A vacant degree in the dense case}

Now $i=g-1$, $c=p-1$, $d<a^{.60}$ and $F\ge3A$. If some $t\in[A,2A]$ is vacant, choose it by a fixed rule. We do not need to treat small but nonempty classes here. Use $q$ excisions of ordered degrees $g_l$. Raise them as before to distinct increasing $e_l$ in $[a^{.5\tau},2a^{.5\tau}]$, except that at $g=1,d\ge H_0$ use a large $e_q$ in $[a^{3.5\tau},2a^{3.5\tau}]$. Send $q+\nu$ upper units from the donor to 0. The new donor degree $d'=d-q-\nu-\sum(e_l-g_l)$ is asymptotic to $d$.

Choose $t-q-\nu$ of the $F$ positions, avoiding original degrees $d'+1$ and any large $e_q+1$, and send one upper unit from each to 0. The chosen set $U$ can be fixed for each prescription. There are at least $a^{.4\tau q}$ prescriptions admitting such $U$, by excluding the at most ten degree classes of size above $F/10$ from the forbidden-degree choices, choosing any large $e_q$ first and varying $e_1$ last. Intervals of length $\gg a^{.5\tau}/q$ suffice. Site 0 now has unique upper degree $t$. Give one lower unit from 0 to all remaining ordinary high positions outside $U$ and the donor.

The detection set $J$ consists of $U$, all excisions, the donor and every previous small additional position. Its size is $t+g-1$ and its total lower degree $O((t+g)a^{.60})=o(a)$. All free positions in $J$ have the correct charge and did not receive a lower unit from 0. Within $J$ the additional small, excised small, donor and possible large excised degrees are distinguished by their ranges or exclusions, and ties among other positions respect the old character. At fixed output and fixed $t$ the projection of Section~\ref{sec:power-model} on representatives of different $J$-orbits separates their unprojected character averages, since all such sets have the same cardinality. Then \eqref{eq:power-low-gain} completes the low injections on their joint span ending at $p+t$. First keep a $t$ of largest requested sum at each output, at polynomial cost. Within each orbit the small $e_l$ are recovered by their range in $J$. Record the former additional powers, possible large $e_q$, donor data and $g_l$ at cost $a^{O(g+1)}K^q$. All remaining $J$ degrees are reversed by adding one. Taking a maximal request per orbit leaves gain at least $a^{.3\tau q}$. For $g=1$ and $d\ge H_0$, both $e_q$ and $d'$ exceed $D$. If $g=1$ and $d<H_0$, all final degrees are below $H_0$.

\subsection{Every degree of the interval is occupied}

Only $i=g-1,\ d<a^{.60}$ and all integers of $[A,2A]$ occupied by ordinary high positions remain. We estimate rank by the trace of a contraction on a direct sum of copies of the input. This avoids a lower bound on the smallest singular value after averaging the new position.

\subsubsection{Making distinguished positions ordinary}\label{sec:power-ordinary}

Excise \emph{one} ordinary low position at upper degree $u<K$. Keep the full space at this record. There are $m=a-M-1$ remaining low positions. Set aside the donor and all previous additional positions. Except the donor there are $i-1+\nu$ previous small additional positions with upper degrees $t_l$. For these and the excision choose distinct degrees $e_l,e_0$ in $[3A,4A]$, except that for $g=1$, $d\ge H_0$ use $e_0\in[2D,3D]$. Define
\[
 R=e_0-u+\sum_l(e_l-t_l),\qquad d'=d-R-\nu-1 .
\]
Require $v n_v\le a^{1-\tau/2}$ at every one of the chosen degrees and $d'$, with $n_v$ the old count of ordinary high degree $v$. There are only $O(a^{\tau/2}L)=o(A)$ excluded degrees by total area. Varying $e_0$ last also enforces the condition at $d'$, which is asymptotic to $d$ and greater than all chosen degrees. Fix one such prescription per original record.

The donor starts at $(d,d+p-\nu)$. Give the previous small positions equal numbers $e_l-t_l$ from both powers, and the excised position $e_0-u$ upper and $e_0-u+1$ lower. Give a fresh marker $\nu+1$ upper units. All are transfers from the donor, now at $(d',d'+p)$. All modified positions except the marker have charge $p$. All these maps are injective by two-letter strings and may be replaced by their polar isometries. Indeed the adjoints commute with both row groups, the untouched permutation groups and every low operation. The old lower state after this change is fixed before any random choices. In particular the deterministic lower isometry is not assumed to preserve individual occupation measurements on modified positions.

Fix $\lfloor A/3\rfloor$ eligible ordinary degrees $v\in[A,2A]$ with $n_{v-1}\le a^{1-3\tau/2}$. There are enough since each excluded degree charges $\gtrsim a^{1-\tau/2}$ to a distinct class. Choose a uniform $(H-\nu-1)$-subset. From one designated position at each chosen degree send one upper unit to the marker using the polar isometry of the product. This is possible since $H=o(A)$. The resulting marker has upper degree $H$.

Adjoin the new lower row $z$. Give it $r=H+p$ units at the marker, zero units on all the modified positions (called holes), and one at each remaining old position. There are $H+i$ holes, so the total is $r+(a+i)-(H+i)=w$. Every charge is $p$. Each hole belongs to its own distinct final high degree class, one hole per such class. The final sizes $m_v$ of these classes at degree $v$ satisfy
\begin{equation}\label{eq:power-hole-classes}
                 m_v v=O(a^{1-\tau/2}),\qquad m_v\le1+a^{1-3\tau/2}.
\end{equation}
For deterministic holes use the lightness condition and $v\ge3A$. At random holes $m_v\le 1+n_v$ and $A-1\le v<2A$. When $g=1$ the two deterministic holes exceed $D$ if $d\ge H_0$ and otherwise every upper degree is below $H_0$. The reservation is avoided.

Average on each final high class to the character $\chi$ with normalization the inverse square root of the number of distinct $z$ patterns, summing one signed translate per pattern. This defines an isometry $J_U$ before projection. Indeed a pattern identifies the marker and all holes. The remaining stabilizer already acts by the required character. Keep separate the records of $u$, donor data, small additional roles, their old and new degrees, and the deterministic prescriptions. These cost $a^{O(g+1)}$ and are fixed before choosing $U$. Within a record, at a given output and $z$ pattern, reversing each random hole recovers the entire old degree list and the random subset. Consequently this is an isometry $J$ on the direct sum across lists and their repetitions indexed by $U$ at fixed record.

Let $Q$ be the weighted harmonic projection on the low positions and $P_\Lambda$ the lower row projection onto type $\Lambda=\Lambda_{i+1}$. They commute with each other and the high characters. The image of $P_\Lambda QJ$ lies in the target multiplicity since $z$ has its maximum degree $w$ and the old lower vector has type $\Lambda_i$ and is highest. We prove that for every unit input $v$,
\begin{equation}\label{eq:power-marker-gain}
                \mathbb E_U \|P_\Lambda Q J_U v\|^2
                          \ge \exp(-O_C(KL+L^4)).
\end{equation}
As $P_\Lambda QJ$ has operator norm at most one, its rank is at least the trace of its squared modulus. The $\binom{\lfloor A/3\rfloor}{H-\nu-1}\ge a^{.8\tau H}$ repetitions in \eqref{eq:power-marker-gain} then give gain at least $a^{\tau H/3}$ even after paying the record cost. The proof estimates a diagonal part with marker fixed first, then the error from exchanging the marker.

\subsubsection{Width projection with a fixed exceptional letter}\label{sec:power-width}

Take old lower highest weight $\rho$, $\rho_1\le w,\ |\rho|\le C aL,\ \ell(\rho)\le a-a/L^2+i$, and use the lower alphabet of dimension $s=\lfloor a-a/(2L^2)\rfloor$ in addition to $z$. Padding causes no change to row projections on the old variables by restriction of Schur functors, equivalently by central idempotents on the lower tensor factors. For any vector of this old type with $z$-degree $w$, pair its old lower copy isometrically with its complementary rectangle type in the added auxiliary factor as in Section~\ref{rotation}. Denote the paired vector by $F$. The squared norm of the projection to type $(w,\rho)$ on the original vector is
\begin{equation}\label{eq:power-width-integral}
  c(\rho)\int_0^\infty \langle F,M(t)F\rangle\,
        s\binom{w+s}{w}\frac{t^{s-1}\,dt}{(1+t)^{s+w+1}},\qquad
  c(\rho)=\prod_{i=1}^s\frac{w+i-\rho_i}{w+i}.
\end{equation}
The corresponding bilinear identity holds too. Here $M(t)$ is the rotation through angle with $t=\tan^2\phi$ on a distinguished $y,z$ plane after removing the local cosine factors. The complement uses only old letters. At fixed total distinguished old occupation $B$, the total cosine removed including the complement is $\cos^{2w}\phi$, exactly as in Section~\ref{rotation}. The measure displayed is a probability law.
To verify \eqref{eq:power-width-integral}, write $B_s=\binom{w+s}{w}$. By duality the determinant
projector vanishes on every original type except $(w,\rho)$. On that
type the invariant pairing is the normalized identity tensor. The old
pairing is the normalized identity on the subspace of $z$-degree $w$.
Their squared overlap is therefore, by the Weyl dimension formula,
\[
  \frac{\dim S_\rho(\C^s)}{\dim S_{(w,\rho)}(\C^{s+1})}
   =\prod_{j=1}^s\frac{j}{w+j-\rho_j}
   =\frac{1}{B_s c(\rho)}.
\]
The Haar average in \eqref{int} gives $1/B_s$ times the normalized
integral in \eqref{eq:power-width-integral}, with $s$ in place of $s_0$. Dividing by the squared
overlap gives \eqref{eq:power-width-integral}. Uniformly
\[
               \exp(-O(L^2))\le c(\rho)\le 1,
\]
since only $O(L)$ entries can exceed $w/2$ and the rest have sum $O(aL)$.

At one position with $d=y_i+z_i$, the block of $M(t)$ between $z_i=1,0$ at both ends is, up to sign choices on off-diagonal entries,
\[
    \begin{pmatrix}1-(d-1)t&\sqrt{dt}\\-\sqrt{dt}&1\end{pmatrix}.
\]
For $d=0$ use entry one at $z_i=0$. At general $z,z'\le d$ its magnitude for $0\le t\le 2.1$ is bounded by $(1+d)^{C(z+z')}$, using normalized monomials in the binomial expansion. For $t\ge2.1$ scale a row and a column by $t^{-(d-z)/2}$, $t^{-(d-z')/2}$, respectively. The same polynomial bound applies to the scaled entry because the number of letters changed by a monomial term is at most $(d-z)+(d-z')$. We shall also use that the scaled entries at $z,z'\in\{0,1\}$ are bounded by an absolute constant, and at $z=1=z'$ they are at most one for $t\ge2.1$. At each ordinary unchanged position with $y_i\ge2$ the latter is $\le t^{-(y_i-1)/2}$ for all sufficiently large $t$.

Use $Z(v)=\mathbb E v^B$ for the normalized old state. For $l$ specific old atoms all distinguished ($E_l$), the three estimates of Section~\ref{rotation} give
\begin{equation}\label{eq:power-tilted-moments}
\begin{aligned}
 \mathbb E[\mathbf1_{E_l}r_0^B]&\le Z(r_0)l!(C_1L^5/a)^l,\qquad L^{-3}\le r_0\le1,\\
 \mathbb E[\mathbf1_{E_l}1.9^B]&\le e^{O_C(L)}l!(C_1/a)^l,\\
 Z(v)&\le e^{O_C(L^2)}\binom{w+s-1}{w}^{-1}v^w(1-1/v)^{-s},\qquad v>1 .
\end{aligned}
\end{equation}
The only rank input in that proof is $s-\ell\rho\ge a/(3L^2)$, still true here. Jensen gives $Z(r_0)\ge\exp(-O_C(L\log L))$. Atoms are tensor factors before symmetrization within positions. Thus a condition on $l$ chosen occurrences within one position may be bounded by summing over atom choices.

\subsubsection{Low harmonic projection disturbs few positions}

For a unit input carrying one $z$ at every low position, the component of $Q$ of this input with more than $q$ low positions of zero $z$-occupation has norm
\begin{equation}\label{eq:power-projection-tail}
                   O\big(\exp(-c\sqrt{q/K}/L)\big).
\end{equation}
Indeed use the column $D$ of weighted mixed adjoints from the low coefficient space to the first Koszul space, with charges $p$, at any of the required degrees. The first Laplacian lower bound in Section~\ref{sec:power-model} gives a gap $G=a/(4L^2)$ for $D^*D$ off its kernel, by intertwining. The self-adjoint two-block matrix with off-diagonals $D,D^*$ therefore has no nonzero spectrum of absolute value below $\sqrt G$. Its kernel projection on the coefficient block is $Q$.

Write $\ell$ for the number of low positions with no $z$ in either coefficient space, counting only polynomial letters. The only part of $D$ which changes $\ell$ is the annihilation of a single $z$ at a position containing exactly one. This increases $\ell$ by one and the block has norm at most $\sqrt{(\ell+1)aK}$. Indeed on output at most $\ell+1$ positions could have supplied that $z$, so Cauchy--Schwarz costs this number in squared norm. For each input position summing over upper derivatives costs at most $K$, since one adjoint weight cancels against the change in Fischer norm. Sum over positions. Other tensor factors may be spectators throughout.

Conjugate both blocks by the diagonal weight $\exp(\epsilon\sqrt{\ell+1}/(L\sqrt K))$ with small fixed $\epsilon>0$. Each changed block is multiplied in the perturbation by $O(\epsilon/(L\sqrt{(\ell+1)K}))$, so the whole perturbation has norm at most $\sqrt G/4$ by taking $\epsilon$ small. On the circle of radius $\sqrt G/2$ the new resolvent has norm at most $4/\sqrt G$.
The contour integral gives a conjugated kernel projection of norm at most two. Applying it to the original vector proves \eqref{eq:power-projection-tail}. Since the total low $z$-degree is preserved at $m$, the retained low words differ from one at every position in at most $2q$ places, with total $z$-degree $O(q)$ on those places.

\subsubsection{The diagonal with a fixed marker}\label{sec:power-diagonal}

Average first just over the choices of hole locations with marker fixed. We claim that at every $U$ the projected squared norm of this normalized average is at least $\exp(-O_C(KL+L^4))$.

Decompose the lower slot representation on the $M+1+i$ old free high positions into types $\rho\subseteq\Lambda_i$, with arbitrary multiplicities. Embed the old lower space isometrically into the lower type $\Lambda$ at marker degree $w$. On each $\rho$ and the marker the enlarged slot type generated there is $(w,\rho)$, since the raisings into the marker kill the old highest line at maximal degree. Orthogonal copies stay orthogonal. We can ignore low harmonicity for this high action. By Cauchy and unitarity, on the high type the following two computations give the same squared norm.

\par\noindent$\bullet$ On the isometrically embedded copy apply one lower transfer from the marker to each high non-hole and take the indicated normalized sum of translates, dividing by $\sqrt{(w)_{\underline{M+1-H}}}$.
\par\noindent$\bullet$ On the old $\rho$ and a normalized auxiliary pure $z^w$ marker, form the normalized $z$ patterns using $M+1-H$ old positions. Use the normalized integral in \eqref{eq:power-width-integral} on their sum.

Indeed the normalized integral for the initial pure marker is one.
Thus the projection of the extension of a unit vector to $(w,\rho)$
has squared norm $c(\rho)$. On each copy, multiplicity-free branching
identifies the projected extension with the isometric embedding
multiplied by $\sqrt{c(\rho)}$ up to phase.
Row projection commutes with slot transfers and permutations. Before
projection the transfers simply remove pure $z$ letters with the
indicated falling factorial coefficient. Hence if $I$ denotes the
integral for the normalized sum of patterns, the squared norm on the
isometrically embedded copy is $c(\rho) I/c(\rho)=I$. This argument
precedes any low transfer. Selecting old high types commutes with
the old row operations and the untouched low conditions.

We estimate this last integral on a unit summand. Except on the central interval
\[
 \mathcal I=[1-L^{-2},1-1/(4L^2)]
\]
the angular probability is $\exp(-\Omega(a/L^4))$ or smaller by gamma concentration. Up to $t=2.1$, the absolute integrand in expectation costs at most $e^{O(HL)}\mathbb E1.9^B$, since $|1-y_jt|\le1.9^{y_j}$ at unchanged filled positions, and the pattern count and changed entries cost at most $a^{O(H)}$. For $2.1\le t\le T_0$ with $T_0$ fixed, scale as in Section~\ref{sec:power-width} and use $e^{O(HL)}Z(t)$. Together with the density and \eqref{eq:power-tilted-moments} this is exponentially small because $t^3<(1+t)^2(t-1)$ and $s/w\to1$. For $t\ge T_0$ use the unscaled high entries directly. All ordinary high positions have $z$ degree at most one and the unchanged pure marker contributes one. The integrand before density is at most $(2at)^{O(M+i+1)}$. As $(M+i+1)L=o(a)$, the density bound $\exp(O(a))t^{-w-2}$ suffices for large fixed $T_0$. These estimates are uniform in the high type.

On $\mathcal I$ let $r_0=1-t$. The unchanged pattern contributes $Z(r_0)$ up to relative $o(1)$. We give the estimates for this and changed patterns together. Suppose holes move in $l$ degree classes $\mathcal V$. At each old hole being filled the incoming distinguished occupation is at least one. Pairing the two ends of the local matrices, the absolute product on a moved pair is bounded by the geometric mean of weights $y_j$ at the moved hole of each end, one such weight per class. In fact the change from zero to one gives $\sqrt{y_jt}$, and the reverse is the same formula read backwards. On an unchanged position with one $z$ use $|1-y_jt|$. Up to $B\le L^{3/2}$ bound the remaining factors on each end by
\[
    r_0^B L^{10 C(y)+10h(y)},\qquad
 C(y)=\sum_{j:y_j\ge2} y_j ,
\]
where $h(y)$ counts positive occupations in the union of the two hole sets. Above this threshold use $e^{.45B}$ since $|1-y_jt|\le e^{.45 y_j}$ on the interval. Cauchy bounds each matrix coefficient by the geometric mean of these two weighted squared-norm moments, with the required hole marks.

For small $B$, the $l$ initial marks have at most $\prod_{v\in\mathcal V}C_2v$ choices. Mark also all distinguished atoms at exceptional positions counted by $C,h$, other than the initial marks. Each of $b'$ extra marks contributes on average at most $a^{1-\xi}$ choices, up to $\exp(O((l+b')\log L))$ overall, for some fixed $\xi>0$. Indeed the union of the hole positions has total lower size $O((H+i)A+a^{.60}+gA)=O(a^{.61})$ for the parameters here (including the one possible exceptional $e_0$). At a new repeated position of occupancy $u\ge2$, the total choices summed over its location are bounded by $O(aL)(2a^{.60})^{u-1}$, at most $a^{.81u}$ eventually. The number of ways of grouping and ordering the marked atoms costs only a power of $L$ per atom. Now \eqref{eq:power-tilted-moments} costs $Z(r_0)a^{-l-b'+o(l+b')}$ on this range, since $l+b'\le L^{3/2}$. This yields a convergent geometric sum in $b'$. At $l=0$ the exceptional part has $b'\ge1$, hence is $o(Z(r_0))$, also when weighted just by $r_0^B$. Above the threshold use the $1.9$ tilt in \eqref{eq:power-tilted-moments} with just the initial marks. The factor $e^{-(\log(1.9)-.45)L^{3/2}}$ absorbs $e^{O(L)}$ and $Z(r_0)^{-1}$. Thus for $l>0$ the bound relative to $Z(r_0)$ is
\[
            a^{o(l)}(C_3 H/a)^l\prod_{v\in\mathcal V}v ,
\]
where $l!\le (H+i)^l$ suffices. The changed classes can be chosen in $(H+i)^l$ ways, each hole in at most $m_v$ ways. By \eqref{eq:power-hole-classes} the total per row is a geometric sum of ratio $a^{o(1)}H^2a^{-\tau/2}=o(1)$. This proves the claim on the central interval. By \eqref{eq:power-tilted-moments} and the negligible tails, the normalized high operation has squared gain $\ge e^{-O_C(L\log L)}$.

For the full type $\Lambda$ the high operations preserve low weighted harmonicity. Give one lower letter to every low position using \eqref{eq:power-low-gain}, starting after the high operations and ending at degree $r=H+p$ on the marker. With $l$ unprocessed positions, one has expected upper degree at most $O_C(aL/l)$ on some such position by total area. Process that position next. The order may depend on the vector because the transfers commute on the quotient. The relative losses at each step compared with $R$ in squared norm are $o(1)$ individually. The sum of the mixed projection losses is at most $O_C(aL^2/G)=O_C(L^4)$. The other losses total $O_C((K+L)L)$ by the harmonic sum of the reciprocal degrees $R$. Put $h_*=M+1-H$. The $h_*$ high transfers and the $m$ low transfers
use $h_*+m=a-H=w-r$ letters. Their squared normalization factors satisfy
\[
   (w)_{\underline{h_*}}\,(w-h_*)_{\underline m}=(w)_{\underline{w-r}}.
\]
For a unit input, let $v_*$ be the result on the isometrically
embedded full copy, summing the high translates with the prescribed
normalization but leaving the transfers undivided. The squared norm
of the projected average of normalized $z$ patterns is
\[
          c(\Lambda_i)\,\frac{\|v_*\|^2}{(w)_{\underline{w-r}}}.
\]
Here the initial pure-marker projection enters once at the full
label. Taking the quotient representative at each low step agrees
with projecting at the end, since each transfer preserves the
incidence ideal. The preceding estimates give the diagonal lower bound.

\subsubsection{The exchange of two marker positions}

Use \eqref{eq:power-width-integral} with $\rho=\Lambda_i$ after $Q$. In the actual projection norm we may truncate low words by \eqref{eq:power-projection-tail}, with total error in the squared norm at most $O(a e^{-c_1\sqrt{q/K}/L})$ by Cauchy across at most $a+i+1$ marker positions, retaining the normalized fixed-marker sum in each. The same bound applies to the sum of diagonals. This is negligible against the diagonal lower bound since $\sqrt{q/K}=a^{.02\tau+o(1)}$. The truncation commutes with old lower row action and total $z$ degree.

When the marker changes from $j$ to $j'$, the old high position $j'$ has upper degree $H$ and one $z$. The incoming $y$ occupation there must be exactly $r-1$ by preservation of local $y+z$ degree, since the output there is pure $z^r$. At $j$ the symmetric statement holds backwards. The other high classes retain exactly one hole per prescribed class.

Use absolute matrix row sums on these permitted words. The absolute entries are symmetric, so $2|v_\alpha v_{\alpha'}|\le |v_\alpha|^2+|v_{\alpha'}|^2$ bounds the absolute quadratic form by the expectation of that row sum. There are $\exp(O(qL))$ possible low patterns, and the exceptional low matrix entries cost at most $\exp(O(qL))$ by Section~\ref{sec:power-width}. The total $B$ is a weight of the lower row torus, and the old high
$y$ counts are on spectator factors for $Q$. Thus $Q$ commutes with
both measurements, as does the diagonal truncation by the number of
low positions missing $z$. Both operations are contractions on each
joint weight space. For any nonnegative function of these measurements,
the unnormalized expectation can only decrease under the two operations. Within a fixed high pattern, relabel back to the old state of Section~\ref{sec:power-ordinary} after the deterministic lower isometries and before the random choice. The later upper isometries do not alter these measurements. Normalization then averages the bounds on incoming patterns. This justifies sampling the subset independently of that old state even when the estimates use its high occupations.

At $0\le t\le2.1$ the marker pair contributes $r t^{r-1}$ by direct binomial expansion. Each other changed hole in a class $v$ costs $O(v)$ before summing its $m_v$ possible positions. Unchanged filled entries cost at most $1.9^{y_j}$. Counting the changed classes too, by \eqref{eq:power-hole-classes} the row sum at $l\le H+i$ changes costs
\[
 e^{O(H+qL+L)}\,1.9^B (C_4 H a^{1-\tau/2})^l
\]
subject to the condition of $r-1$ specified old atoms at the receiving marker. Sum over at most $a+i+1$ receiving markers, already allowed in this exponential factor. Estimate \eqref{eq:power-tilted-moments} bounds the expectation of the tilt times this condition by $e^{O_C(L)}(C_5 H/a)^{r-1}$. The largest bound occurs at $l=H+i$. Since $r=H+O_C(L)$,
$i=O_C(L)$ and $\log H=(.1\tau+o(1))L$, the logarithm of the
sum over $l$, divided by $HL$, is at most
\[
     (1-.5\tau+.1\tau)+(.1\tau-1)+o(1)=-.3\tau+o(1).
\]

For $2.1\le t\le a/(H L^2)$ use the scaled entries, restoring the factor $t^B$. A crude row sum costs $e^{O(HL)}t^B$. By \eqref{eq:power-tilted-moments} the expected bound times the angular density is at most
\[
 \frac{\exp(O(HL+L^2))}{t(1+t)}
       \left(\frac t{1+t}\right)^{s+w} (1-1/t)^{-s}.
\]
The logarithm of the last two factors is at most $-ca/t$ with fixed $c>0$, by $t^3<(1+t)^2(t-1)$ on compact intervals here and by the expansion at infinity. This controls the integral with room to spare.

Finally take $t\ge a/(HL^2)$. Relabel to the old state as above and let $Z_0$ count old high positions of zero $y$, excluding the marker and including all holes. Put $\Delta=w-B\ge0$. For a final hole class of degree $v$ write $Z_v$ for its zero count. In the scaled matrix its row sum costs at most $C_6(1+Z_v)$ and at most $a^{-\tau}$ if $Z_v=0$. Indeed, to move a hole the incoming hole must have $y\ge1$ and contributes $\sqrt y\,t^{1-y}\le1$. A newly emptied position contributes $\sqrt{1+y}\,t^{-y}$, at most $C_7/t$ unless $y=0$. An unmoved hole contributes $t^{-y}$. The other factors are at most one. Now use $m_v/t=o(a^{-\tau})$ from \eqref{eq:power-hole-classes}.

After factoring out $t^B e^{c_0\Delta}$ with $c_0=\log(3/2)$ the row bound becomes
\begin{equation}\label{eq:power-exchange-rows}
 e^{O(qL+L)} e^{-c_0\Delta}
      \prod_v C_6(1+Z_v)\prod_{v:Z_v=0}a^{-\tau} ,
\end{equation}
where the products run over hole classes only. The scaled exchanged-marker pair costs just $r$. If $Z_0>HL^2$ and $\Delta\ge Z_0/4$, the crude product cost $e^{O(HL)}$ is paid by the displayed exponential. If $\Delta<Z_0/4$ in this case, the total surplus $\sum_j(y_j-1)_+$ is at least $Z_0-\Delta-O_C(L)$ since the total number of positions is $a+i+1$ and $B=w-\Delta$. At the marker pair and the exceptional low positions in either pattern we lose $O(H+qK)=O(H)$ of this surplus. All remaining scaled entries with $y_j\ge2$ are at most $t^{-(y_j-1)/2}$, also for changes of a hole. Thus even counting all patterns at cost $e^{O(HL)}$ gives an exponentially small bound $e^{-\Omega(HL^2)}$ after extracting the same factor.

For $Z_0\le HL^2$ the first product in \eqref{eq:power-exchange-rows} is at most $e^{O(H\log L)}$ by arithmetic-geometric means. The bounds in both ranges now depend on the low word only through $B$. We may thus sample the subset with the old high occupations fixed, as above. A chosen random donor degree can produce a class with a zero only if either it or its preceding degree had a zero on the old high positions. At most $2HL^2$ of the $\lfloor A/3\rfloor$ eligible degrees qualify. The probability at least half of the $H-\nu-1$ selected degrees qualify is at most
\[
                 2^H(C_8 HL^2/A)^{(H-\nu-1)/2}
                       \le \exp(-\Omega_\tau(HL)).
\]
Otherwise \eqref{eq:power-exchange-rows} saves $a^{-\tau(H-\nu-1)/2}$ from the random classes alone. This proves the required exponential saving on average. The deterministic classes need no such saving. For the factored moment use $e^{c_0w}Z(t e^{-c_0})$ in \eqref{eq:power-tilted-moments}. Its product with the density is at most
\[
 \frac{\exp(O(L^2))}{t(1+t)}
       \left(\frac t{1+t}\right)^{s+w}(1-1.5/t)^{-s}
       \le \frac{\exp(O(L^2))}{t(1+t)}
\]
throughout the last range since $s,w\sim a$. This finishes the exchange bound.

The diagonal bound of Section~\ref{sec:power-diagonal} dominates the sum of all errors. This proves \eqref{eq:power-marker-gain}, with the average taken over the random subsets for each fixed unit input independent of the choice of subset. The trace argument there gives the desired terminal gain.

\subsection{Putting the transfers together}

Each terminal family pays a factor at least $a^{.2\tau q}$, exceeding the cumulative loss \eqref{eq:power-transition-cost} by a diverging factor. There are only two initial families and three terminal cases per family, up to splitting off the two donor sizes of Section~\ref{sec:power-vacant}. A finite sum of their costs is therefore bounded by the target even if they all use the same target lists. At gap one the non-amplified starting family A used only its reservation, avoided by every other operation. This proves the proposition.

\section{The small maximum row}\label{narrow}
When the largest excess is small, a single slot may supply too few
letters to distinguish the added positions. We choose a cut among the
columns and keep the corresponding ordinary and exterior variables.
The positive contribution will come from rotations near a permutation
of the distinguished directions. In bounding the other contributions it
matters that both vectors are tested in the same frame.
Appendix~\ref{expansion} gives the longer estimates used in this argument.

\begin{theorem}\label{th:narrow}
Fix $C\ge1$. For some $\beta>0$, eventually $T\ge S$ when $1\le g\le C\log a$, $\ell(\lambda)\le a$, $E\le Ca\log a$ and $\lambda_1-b\le a^\beta$. Neither parity is excluded.
\end{theorem}

Here $L$ will denote the size of a partition $\kappa$.
The aim is to find a vector with nonzero projection after all the
highest weight conditions are imposed. We need three estimates on
the same frame. Equation~\eqref{nmain} gives the principal term,
\eqref{nenergy} bounds the loss from the early indices, and
\eqref{nlarge} controls the high orders in the inversion.

\subsection{Finding the cut}
Let $C_0\ge2$ be the absolute constant in the one-direction
integration bound in Section~\ref{sec:price}. First fix
\[
 V\ge10^5(C+1)(1+\log C_0),\qquad
 0<\vartheta\le10^{-8},\qquad
 \epsilon=10^{-8}\vartheta/V,\qquad \omega=10^{-5}\vartheta.
\]
Take $\delta>0$ sufficiently small for the one-axis estimate below and at most $10^{-12}\min(\epsilon,\vartheta)$. Choose $N>100C/\epsilon$ exponents with $\tau_1\le\delta/2$, $\tau_{j+1}<\tau_j^2/2$. Fix $0<\beta<\tau_N^2/100$. These exponents may be very small. They precede passage to the limit.

Write $w=b+s=\lambda_1$, $d=w-a$, $M=\lfloor a^{2\beta}\rfloor$, $A=b-M$, $t=w-A$. For $u_i=(A-\lambda_{a+1-i})_+$ the total is at most $E$. One of the disjoint intervals of indices
$(\lfloor a^{\tau^2}\rfloor,\lfloor a^\tau\rfloor]$
has $u$-mass at most $\epsilon a\log a/100$. Take
\[
 m=\min(\lfloor a^\tau\rfloor,\#\{i:\lambda_i\le A\}),
 \qquad \gamma=u_{[1,m]},\qquad \kappa=u_{>m},\qquad L=|\kappa|.
\]
In particular $m+g\le a^\delta$. A nonempty tail requires the full $m=\lfloor a^\tau\rfloor$. Its width is $\le a^{1-.9\tau}$ by averaging and its length is $\le Ca\log a/M\le a^{1-\beta}$ since each such deficit from $b$ exceeds $M$. The light interval controls a dimension ratio later, independently of the tail mass.

Rotate complements in width $w$. The first $t$ column heights are $\theta_j=a-k_j$ and $\theta_j+g$, with $k_j=\#\{i:\lambda_i>w-j\}$. The remaining rows are $(\gamma,\kappa)$ and $(\Omega,\kappa)$, $\Omega=(A^g,\gamma)$. Since $t\le a^{3\beta}$, within $[a^{1-1.9\vartheta},a^{1-1.8\vartheta}]$ there is an interval of length at least $a^{.8}$ free of the $k_j$ in its interior. Cut there into $p$ early and $q=t-p$ late letters in that order.

Use $K_*=a^{1-1.7\vartheta}$ as upper bound for early vacancies and $k_L=a^{1-2\vartheta}$ as lower bound for late ones. At $w_0=w-p$,
\[
 U=\sum_i(\lambda_i-w_0)_+=\sum_{j\le p} k_j\le a^{1-1.5\vartheta},
 \qquad
 \sum_i(w_0-\lambda_i)_+=U+a(w_0-b).
\]
If $w_0<b$, the second sum would force $U\ge a$, since $w_0$ is
integral. Thus $w_0\ge b$, $h=w_0-a\ge g$ and $q=w_0-A\ge M$.

\topic{Small crossings}
When $h=g\le2$ we have $\lambda_a\ge b-U$. Apply
Lemma~\ref{cofactor}. When $h=2$ and $g=1$ the same lemma applies
if $\lambda_a\ge3$. Otherwise $w_0=a+2$ and the binary comparison
in Section~\ref{sec:lastbinary} applies. Indeed, in its notation,
$N=U$, $|\tau|=U+\lambda_a-2\le U$ and
$K+\sigma_1+\tau_1\le 2(N+|\tau|)\le 4U=o(a)$.
Henceforth $h\ge\max(3,g)$.

\subsection{The algebra of the comparison}
Use the ordinary Cauchy formula to identify $S$ with the dimension of the permutation invariants of weight $(b^a)$ in the slot representation $S_\lambda\C^a$, and similarly for $T$. Duality followed by the determinant twist of degree $w$ gives the complementary types, with $a,b$ blocks of degrees $s,d$ respectively, both projected to the character $\sgn^w$ of the block permutations.

The tensor alphabet, in order, is
\[
      Y_E,\ Y_L,\ (Z,X),\ S_{\rm sp}, \qquad
      \text{ranks }p,\ q,\ (g,m),\ k=\kappa_1.
\]
The $Y$ letters and the sparse letters $S_{\rm sp}$ are exterior. The others are ordinary. The source omits $Z$. Use graded permutations, with exterior signs \emph{between positions as well}. The required highest weights are
$(\theta,\gamma,\nu)$ and $(\theta+g^t,\Omega,\nu)$, where $\nu=\kappa'$ and $g^t$ in the sum denotes $t$ copies of $g$.

For this use of the ordinary multiplicities, the commutant of graded permutations on a tensor power is generated by total matrix units. Indeed graded symmetrizations of one-place endomorphisms span the commutant, and products of their sums give these symmetrizations up to terms with fewer distinct positions. Thus the total units act irreducibly on each Specht multiplicity space. Ordering lowering, diagonal and raising operators by graded brackets gives one highest line there, since any highest vector generates and can generate only its own line at its weight. Skew restriction with sign on each exterior segment gives the largest weight by taking the first $t$ columns, then the first $m$ or $m+g$ rows of the remainder, then the transpose of the tail. Indeed the first segment takes at most $t$ entries per row, the ordinary segment at most its rank per column. The displayed maximal choices are feasible and recover the shape. The projection inside and between positions acts on the Specht factor, so its rank there is the same as in an ordinary tensor alphabet large enough to realize the shape. This also explains the central projections used on subalphabets below.

Start with an arbitrary unit highest vector for the source and its isometric old copy $G$ of $U(m)$ type $\gamma$. Insert one of each fresh $Z$ letter in every old block. At the $g$ new positions put the words
$z_c^h y_1\cdots y_p/\sqrt{h!}$, one per color. Interleave them in all $(b)_g$ ways with the graded permutation and prescribed outer character, normalizing by $(b)_g^{-1/2}$, with falling factorial notation. Apply once each of the $qg$ odd operators $E_{jc}$ from a fresh letter $c$ to a late letter $j$, in fixed order. Denote the result by $V'$. The product transforms by $\det^g$ on the late alphabet. Fresh permutations act by $\sgn^{w+p+q}=\sgn^A$, counting the new-position character, marker swaps and operation swaps. Each fresh degree is $a+h-q=A$. The resulting vector has the fresh monomial character of $\det^A$.

Use $W$ for its ordinary highest projection of type $\Omega$. The component substitutions from the sparse block to the old ordinary block annihilate $V'$ before projection. All substitutions from the residual block $(Z,X),S_{\rm sp}$ into the late one vanish as well, by the old equations and anticommutativity with the full product. These last kernels are stable under the residual algebra. Put
\[
 \mathcal D=(E_{xy}:x\in(Z,X),\ y\in S_{\rm sp}),\qquad
 F_{B,i}=\sum_{j\in B}E_{ji}E_{ij}\quad(i\in Y_E),
\]
with $B=Y_L$ or $B=(Z,X)\cup S_{\rm sp}$. Both energies are positive and commute with the residual algebra.

For the second commutation use the graded Casimir
$\sum(-1)^{|j|}E_{ij}E_{ji}$. At $N'$ active positions its value is the signed dimension times $N'$ plus twice the content $c(\rho)=\sum_{(i,j)\in\rho}(j-i)$ on Specht type $\rho$, by separating equal positions from transpositions. For one extra odd letter $i$ its pair of cross terms with $j$ equals
$(-1)^{|j|}E_{ii}+E_{jj}-2E_{ji}E_{ij}$.
This gives the claimed commutation including the square root.

Let $D_\rho(n)=\dim S_\rho\C^n$, $r=m+g$,
$J=\lceil 10^6(C+1)^2\log^2 a\rceil$. For $F=I$ or either energy at one early index define
\[
 \mathcal A_F(z)=\frac{D_\gamma(m)}{D_\Omega(r)}
 \sum_{j=0}^J\frac{(-z)^j}{j!a^j}
        \|\mathcal D^{[j]}F^{1/2}W\|^2 ,
\]
where brackets denote the Hilbert sum of ordered products. The three scales, in the order identity, late and residual energy, are
\[
 B_0=\left(\prod_{j=1}^q(k_{p+j}+j-1)\right)^{g/2},\qquad
 B_Y=B_0\sqrt{K_*/k_L},\qquad B_Q=B_0\sqrt{K_*}.
\]
\begin{lemma}[Simultaneous estimates]\label{lem:common-frame}
For the preceding choice of frame and the indicated energies,
take $B_*$ to be the corresponding normalization. The following
bounds hold for the \emph{same} polynomial, with $\mu_l=2lL/a$ and $\mathcal J_{\rm ex}$ the positive integral over the full cell
in Section~\ref{sec:exactInt}.

\begin{align}
 \mathcal A_I(z)&=\mathcal J_{\rm ex}B_0^2 e^{-z\mu_g}
               (1+O(a^{-\beta/12})) && (|z-1|\le J^{-2}),\label{nmain}\\
 |\mathcal A_F(z)|&\le a^{.04\vartheta}\mathcal J_{\rm ex}
               B_*^2|e^{-z\mu_g}| && (|z-1|\le J^{-2}),\label{nenergy}\\
 |\mathcal A_F(z)|&\le a^{.04\vartheta}\mathcal J_{\rm ex}
               B_*^2 e^{32\mu_g} && (|z|\le32).\label{nlarge}
\end{align}
\end{lemma}
Section~\ref{nar:suffices} explains why these three bounds suffice.
The estimates occupy the next four subsections. For the conditioning,
normalization, list bound and final contraction see, respectively,
Appendices~\ref{exp:condition}, \ref{exp:norm}, \ref{exp:list}
and~\ref{exp:contract}.

\topic{The common integral}
Move $F^{1/2}$ through the list and evaluate by the energy definition. For the residual energy, sparse-to-early terms vanish even after the list. Ordinary-to-early terms can be moved first since the only extra brackets are those vanishing terms. The augmented list $\mathcal L$ intertwines the ordinary group if its activation indices carry dual legs and the extra ordinary index a defining leg. Thus we may compute its ordinary projection on $V'$. Only fresh ordinary indices survive there. The late energy replaces one late operation by an early one and the residual energy inserts one early operation. All these simplifications precede the occupancy cuts.

For a basis $e_i$ of the old copy in the ordinary model, pair the corresponding insertions with $\bar e_i$ and divide the sum by $\sqrt{D_\gamma(m)}$. Projection of the single highest tensor to old invariants gives this paired list divided by another $\sqrt{D_\gamma(m)}$, by Schur orthogonality. Projection to full invariants of that single tensor has squared norm $\|\mathcal L W\|^2/D_\Omega(r)$. Consequently integrating the matrix coefficient of the paired list over $U(r)$ gives exactly the dimension-normalized norm above. This is why there is only one old trace and only one frame.

\subsection{Why the estimates imply a positive projection}\label{nar:suffices}
Relative errors on individual unsigned moments can swamp the alternating
sum. We invert the successive partial traces instead, using one Laplace
variable for each omitted step.

On the residual block the accessible Specht types $\sigma$ contain $\Omega$ with $\sigma_{g+i}\le(\gamma,\kappa)_i$ by restriction to the old letters before ordinary projection. Therefore their middle $m$ rows equal $\gamma$, and they have $D\ge0$ extra boxes in the first $g$ rows and $D$ missing boxes in the tail. No row gains more than $k$ by vertical Pieri on the columns of $\kappa$. At step $i$ of the list the ordinary type $\alpha$ adds $i$ boxes to $\Omega$, while the sparse type is $\zeta'$ with $i$ boxes deleted from $\kappa$. By skew restriction $\sigma_{>r}\subseteq\zeta$. The one-step squared operator has scalar
\[
 c(\sigma)-c(\alpha)-c(\zeta)+r|\zeta|
      = c(\sigma)-c((\alpha,\zeta))
\]
by the mixed Casimir formula. The concatenation is decreasing because $\gamma_m\ge k$. Thus $i\le D$, and each remaining move has gain $a(1+O(\xi))$, with
$\xi=(|A-a|+r+k+\ell(\kappa)+2)/a\le a^{-\beta/2}$.
In fact the one-step scalar divided by $a$ is between $(D-i)(1\pm\xi)$. This applies also to the energy-weighted initial vectors. If $k=0$, only $D=0$ occurs.

For such an input $w'$ let $p_D$ be its squared components, $M_j=a^{-j}\|\mathcal D^{[j]}w'\|^2$, $A(z)=\sum_{j\le J}(-z)^j M_j/j!$. The desired estimate is
\begin{equation}\label{ninvert}
 |p_0-A(1)|\le O(a^{-\beta/10})\sup_{|z-1|\le J^{-2}}|A(z)|
                           +O(4^J M_J/J!).
\end{equation}
Here and below $A(z)$ is a generating polynomial, distinct from the integer $A$. Within one $\sigma$, on an isometric copy $V_0$ of the initial ordinary and sparse types, let $F_i$ now denote the normalized product map on $V_0$ and $i$ legs of $\C^r\otimes(\C^k)^*$, one factor $a^{-1/2}$ per leg. It is alternating in those legs. Its normalized trace moment is $m_i=\tr(F_i^*F_i)/\dim V_0$. The input moment is a nonnegative combination of unit-copy moments, by invariance on the representation factor and resolving the multiplicity vectors against an orthonormal basis. The unsigned bounds are $(D)_{\underline i}(1\pm\xi)^i$.

Let $\lambda_*=(c(\sigma)-c((\Omega,\kappa)))/a$ and
\[
 H_i=(c(\alpha)-c(\Omega)+c(\zeta)-c(\kappa)+ri)/a
 \qquad\text{on each prefix type }(\alpha,\zeta).
\]
These are commuting differences of Casimirs on successive prefixes.
Applying the one-step calculation to $F_i$ gives the unnormalized
partial trace over the next leg,
\[
 \tr_{i+1}(F_{i+1}^*F_{i+1})=F_i^*F_i(\lambda_*-H_i).
\]
At length $D$ the terminal type is fixed and $H_D=\lambda_*$.
Every ordering on this terminal isotype satisfies the intermediate
containments by Pieri's rule. In particular, a negative sparse last part
could not return to a polynomial terminal weight. Thus on this isotype
$\lambda_*-H_i=H_D-H_i\ge(1-\xi)(D-i)$.

Inverting successive partial traces yields
\[
 m_j=\frac{\tr\big(F_D^*F_D\prod_{i=j}^{D-1}(\lambda_*-H_i)^{-1}\big)}
                    {\dim V_0}.
\]
An inverse off its relevant support is taken zero on the null space. Expand
$H_i=i+\sum_{u\le i}T_u+\sum_{u<v\le i}S_{uv}$.
Here $T_u$ is the one-leg Casimir difference minus identity, of norm
at most $\xi$ by taking that leg first. The operator $S_{uv}$ is the
difference of the ordinary and sparse swaps divided by $a$, of norm at
most $2/a$. The sign comes from the dual sparse leg. Introduce Laplace
variables $t_i\ge0$ for the inverses, and put $x_u=0$ for $u\le j$
and $x_u=\sum_{i=j}^{u-1}t_i$ otherwise. The pair $u<v$ survives
in $H_D-H_i$ exactly when $i<v$, so its coefficient in
$\sum_{i=j}^{D-1}t_i(H_D-H_i)$ is $x_v=\max(x_u,x_v)$.
After removing $e^{-\sum x_u}$ the integrand operator is
\[
 Q(x)=\exp\left(-\sum_u x_u T_u-\sum_{u<v}\max(x_u,x_v)S_{uv}\right).
\]
The ordered cone is $0\le x_{j+1}\le\cdots\le x_D$, with Jacobian
one. The trace with $F_D^*F_D$ is invariant under relabelling these
legs, since $F_D$ is alternating and $Q$ is permutation covariant.
Hence we can integrate against independent mean-one exponentials on
the last $D-j$ variables and divide by $(D-j)!$.

For $D\le J$ the transform
$T_{hD}=\sum_{j=h}^D(-1)^{j-h}\binom jh m_j/j!$
has diagonal in $[1/2,2]$. After dividing by $\binom Dh m_D/D!$ it is the normalized trace of the mixed difference over $p'=D-h$ variables, exponential expectation minus evaluation at zero, with the other variables zero. Every surviving word must involve all $p'$ variables and hence have order at least $p'/2$, regardless of commutation of individual terms. The expected norm at order $q'$ before the $2^{p'}$ evaluations is bounded by
$\binom{p'+q'-1}{q'}(\xi+2D/a)^{q'}$ by the gamma moment. Including the prefactor gives $|T_{hD}|\le a^{-\beta p'/8}$ for $p'>0$ eventually.

Now $(-1)^h A^{(h)}(1)/h!$ gives a triangular system for $p_D$ up to $J$, with convex combinations of these columns. The part from $D>J$ costs at most $2\cdot3^J M_J/J!$ by the unsigned bounds and
$\binom Dj\le\binom DJ\binom Jj$.
The inverse first row starts with one, and its entry in column $h>0$ is at most $2(4a^{-\beta/8})^h$ by summing increasing paths. Cauchy's derivative estimate contributes $J^{2h}$. This proves \eqref{ninvert}. The last coefficient of $\mathcal A_F$ costs $32^{-J}$ times \eqref{nlarge}, so even with the $4^J$ loss it is negligible against $a^{-1}\mathcal J_{\rm ex}B_*^2 e^{-\mu_g}$ as $\mu_g\le2C^2\log^2 a$.

Project $W$ to $D=0$ and call the result $W_0$. Its squared norm scaled by $D_\gamma/D_\Omega$ is $(1+o(1))\mathcal J_{\rm ex}B_0^2e^{-\mu_g}$. It is highest on the late block and residual alphabet. Summing the early energies relative to its norm gives respectively
\[
 2p a^{.06\vartheta} K_*/k_L=o(a^{.8}),\qquad
 2p a^{.06\vartheta} K_*=o(a).
\]
On an occurring combined $Y$-type $\xi'$ the first sum of operators has eigenvalue half the ordinary Casimir difference from $\Theta=(\theta_j+g)_{j\le t}$. It is at least $a^{.8}$ unless the prefix sum at $p$ equals that of $\Theta$, by summation by parts against successive gaps plus one. Equality of those prefix sums forces the maximal first-block degree, where the two block highest weights together are $\xi'$ itself. Projection to combined highest therefore loses only a relative $o(1)$ in squared norm.

The full crossing energy from residual to $Y$ commutes with both block algebras. Before that projection only the early sum contributed. After projection its scalar on a full type $\sigma$ is $c(\Lambda)-c(\sigma)$ where $\Lambda$ is the target complement. We have $\sigma'_j\ge\Theta_j$ up to $t$. The previous highest condition after removing only the early alphabet gives $\sigma'_j\le\Lambda'_j$ for $j>p$ by skew restriction, and the combined projection preserves full types. Every extra box is thus below an early column of height $a-o(a)$, and every missing one beyond column $t$ at row $\le r+\ell(\kappa)=o(a)$. The energy gap is at least $a/2$. This last projection also preserves all but a relative $o(1)$ of squared norm. The resulting map is linear and nonzero on every unit highest input, proving the theorem once the estimates are established.

\subsection{The angular estimate, with the original frame retained}\label{sec:exactInt}
Write the ordinary unitary in fresh and old blocks, with diagonal blocks $F_{\rm fr},D$. Put $\eta=a^{-1/2+30\delta}$. Every position has degree $\le a^{2\beta}$. At most $a^{3\delta}$ positions per side have a fresh exponent different from one, by the counts of markers, late pairs, one extra operation and $J$ activations. Off the union of cells where each entry of $F_{\rm fr}$ has modulus $\le\eta$ or squared modulus $\ge1-\eta^2$, compress in the offending two-plane to occupation one on both sides. At local two-plane degree $d'$ and squared sine $u$, the coefficient is
\[
 \phi_{d'}=(1-u)^{d'/2-1}(1-d'u).
\]
Its modulus is at most $e^{-c\min(u,1-u)}$ for an absolute $c>0$. At $d'\ge3$ and $d'u>1$ the interior maximum is at $u=3/d'-2/(d')^2$ and stays uniformly below one. Thus $a\eta^2=a^{60\delta}$ pays both the choice of exceptional sets and the crude $e^{a^{5\delta}}$ norms of the short lists. Discards here and below on this exponential scale are made in the original trace, before normalizing.

There are $l$ matched directions and $v=g-l$ unmatched in each orientation. Align the former by phases and permutations on the entire list and model. The old block has $v$ small singular values $\le t_0=\sqrt{gv}\eta$ and all large singular values $1-O(a^{3\delta}\eta^2)$, by complementary Gram matrices. In particular $v\le m$. When $m=0$ all cells are full and the old tests disappear. On the small right singular plane take as tested basis the orthonormalization by positive Gram square root of the projections of the pullbacks of the unmatched output axes. Use the adjoint for the opposite side. The old component $x$ of each such pullback has $\|Dx\|\le\sqrt g\eta$ by unitarity. Its distance to the small plane is therefore $O(\sqrt g\eta)$. The resulting matrix into the unmatched axes is identity up to $O(a^{6\delta}\eta^2)$, with exactly zero leakage to the large old complement. The exchange unitary $U_0$ fixing matched axes and using the polar isometry on the large complement is within $a^{7\delta}\eta$ of the given unitary.

The ordinary model restricted to the top fresh copy is $\det(U)^A$ times the conjugate of the Schur action of $D$ at the complement $(A-\gamma_m,\ldots,A-\gamma_1)$. In singular bases the powers are $\sigma_i^{A-\mu_i}$ for old weights $\mu$. Drop small-axis defect $D_0=\sum_{i\le v}(A-\mu_i)>a^{200\delta}$ at cost $t_0^{D_0}$. On each tested direction restrict the \emph{original} input to at most $\lceil a^{100\delta}\rceil$ positions of occupation different from one. Indeed an exceptional position opposite a normal unmatched fresh position costs at most $a^{10\delta}\eta$ by comparison to $U_0$.

Summing orthogonal input sets of size $s'$ costs at most $\binom b{s'}^{1/2}$, absorbed since $(eb/s')^{1/2}a^{10\delta}\eta\le a^{-9\delta}$ in the discarded range, even after allowing $a^{3\delta}$ exceptions on the other side. All original list operations now preserve old exponents. Further split by $R$, the size of the union of positions with any tested exponent greater than one, obtaining $G_R$ for $R\le a^{110\delta}$. These projections commute with the complementary old group, though they need not commute with every old substitution.

\topic{Exact integration}
With $d'=m+v$ write the aligned chart as
\[
 U=\operatorname{diag}(e^K,W')\begin{pmatrix}
 \sqrt{I-BB^*}&B\\-B^*&\sqrt{I-B^*B}
 \end{pmatrix},
\quad f=2\sum_{i<j\le l}|K_{ij}|^2,\qquad L_0=B^*B .
\]
Here $K$ is skew-Hermitian with zero diagonal, $\|K\|_F=O(l\eta)$, $\|B\|_F\le\sqrt l\,\eta$, and the diagonal phases have already been removed. Set
$c_n=\pi^{-\binom n2}\prod_{i=0}^{n-1}i!$.
The density on the upper entries of $K$, the $l$ by $d'$ matrix ball $B$ and Haar $W'$ is $(1+O(l^2\|K\|_F))c_r/c_{d'}$. This follows by exposing the columns of the upper right rectangle of the unitary, with polar factors Haar, and using the exponential chart at the identity modulo diagonal phases. The exact rectangular density at size $p'\times q'$ in dimension $n\ge p'+q'$ is
\[
 \frac{c_nc_{n-p'-q'}}{c_{n-p'}c_{n-q'}}
       \det(I-T^*T)^{n-p'-q'}.
\]

For $H=I-B^*B$,
\begin{equation}\label{eq:narrow-beta}
  \int_{H>0}\det(H)^\alpha \frac{\tr S_\chi(H)}{D_\chi(d')}\,dB
  =\prod_{i=1}^{d'}\frac{\pi^l}{\prod_{j=1}^l(\alpha+\chi_i+d'-i+j)}
  \quad(\alpha>-1).
\end{equation}
Indeed right invariance replaces the trace by the highest coefficient, a product of powers of leading minors. Write successive columns $b_i=(I-\sum_{h<i} b_h b_h^*)^{1/2}y_i$. The determinant lemma gives a factor $1-\|y_i\|^2$ at each stage, with Jacobian the preceding minor, leaving scalar beta integrals. This same change of variables using residual unit spheres gives the rectangular density above.

On each position use the scalar normalizer $e^{f+\tr L_0/2}$, with $\tr[-\log(I-L_0)]$ in place of $\tr L_0$ on full cells. Multiply the input and output by $e^{3\widehat H_\pm/4}$, with $H_\pm$ minus the logarithm of the large squared singular values on the two large planes, extended by zero, and hat denoting infinitesimal action. Undoing these multipliers at the original old singular weights supplies $\sigma_i^{3\mu_i}$ on large axes. Thus the actual large-axis exponent is $A+2\mu_i$. This argument uses commutation with the old complementary group, before any triangular expansions. For full cells $\mathcal J_{\rm ex}$ is the integral over the $g!$ alignments of
\[
   e^{-bf}\det(I-L_0)^{(A+b)/2}
            \frac{\tr S_\gamma(I-L_0)}{D_\gamma(m)} .
\]

Writing $\Pi(\chi)=\prod_i(1+\chi_i/a)$ gives
\[
 \mathcal J_{\rm ex}=(1+o(1))g!\frac{c_r}{c_m}
     \left(\frac{\pi}{2b}\right)^{\binom g2}
     \left(\frac{\pi}{a}\right)^{gm}\Pi(\gamma)^{-g}.
\]
The balls of radii $\eta/10$ in both coordinates suffice by the Gaussian tail, since $a\eta^2$ absorbs $O(gm+g^2)$. Retain the exact integral in relative estimates.

For partial cells take the arithmetic mean of the two positive old test bounds on the actual singular inputs before changing any small-plane basis. The small-axis powers are bounded by $t_0^{D_0}$ on a complementary type $\chi$ with $D_0=vA-|\gamma|+|\chi|$. Each test commutes with the complementary unitary group, so its trace is the multiplicity trace times the large-plane character. The needed estimate on that trace must hold pointwise in the frame. At fixed $W'$ the large squared singular values agree up to $O(\|L_0\|^2)$ with those of $I-B_R^* B_R$, restricting $B$ to the orthogonal complement $R$ of the unmatched axes and their $W'$-pullbacks. Here $R$ denotes a space, distinct from the shell number. At $B=0$ the complementary spectral block has norm $O(v^2\eta^2)$ and the large block is identity on $R$. Expanding the square root gives the stated error by the graph representation across this fixed spectral gap. The log cost in each positive character monomial is $O(mA\|L_0\|^2)=o(1)$.

The $2v$ other columns cost $(2\pi/b)^{2vl}$. The rectangular density on the $v$ by $v$ corner of $W'$ gives at most $c_{m+v}c_{m-v}(4\pi\eta^2)^{v^2}/c_m^2$. The $B_R$ integral contributes at most $(1+o(1))(\pi/a)^{l(m-v)}\Pi(\chi)^{-l}$. If the summed old price including small powers but before this last $\Pi$ factor is bounded by
\[
 X_v\prod_{i=1}^v(m-i)!\,a^{-(m-i)},
\]
then the total ratio to $\mathcal J_{\rm ex}$ at this $v$ is bounded, before the physical saving, by
\begin{equation}\label{nar-angular}
 e^{O(gv)}a^{60\delta v^2+o(gv)}
          X_v\Pi(\gamma)^g\Pi(\gamma_{>v})^{-l}.
\end{equation}
Indeed $\chi_i\ge\gamma_{v+i}$, and after taking out the full density the old factorials combine with $c_{m-v}/c_m$ to give $(\pi/a)^{vm-v(v+1)/2}$. The powers cancel since
$\binom g2+gm=\binom l2+l(m+v)+v^2+vm-v(v+1)/2$.
Matching counts relative to $g!$ cost at most $g^{O(v)}$. This derivation bounds each multiplicity block uniformly before integrating, so a moving frame causes no change of measure.

\subsection{Two bounds for occupation numbers}\label{sec:price}
For a fixed old frame use the form
\[
 L_{\rm ex}=\sum_{R\le a^{110\delta}}a^{-\omega R}G^*P_{\le R}G
\]
on the initial copy, with the coarse failure restriction still in force and $P_{\le R}$ testing the union of high positions across the $v$ axes. Its quadratic form majorizes $a^{-\omega R}\|G_R x\|^2$ on $x$. Two estimates are needed. The conditioning for a long list is proved in Appendix~\ref{expansion}.

\topic{A joint bound}
Put $k_0=\#\{i:\gamma_i\ge .75a\}$, $Z_0=\sum_{i>k_0}\log^+(a/(A-\gamma_i))$. For the ordinary trace on the multiplicity space of type $\chi$, normalized by the factor $D_\chi(m-v)/D_\gamma(m)$, the unweighted test through $R$ costs, aside from the old factorial product,
\[
 C_0^{k_0v}8^R m^{4D_0}\exp(v Z_0+o(1)).
\]
Here is why the exponent is $R$, even when $v$ grows. Enlarge from the chosen complementary highest subspace to the $U(k_0)$ space with prescribed highest tail on the last $m-k_0$ coordinates. It has dimension at most $D_{\gamma_{[1,k_0]}}(k_0)m^{2D_0}$, by putting the off-diagonal lowerings first and using at most $D_0$ of them. Any two-plane within this space has degree at least $2(.75a-D_0)\ge1.49a$. The complementary dimension comparison costs at most two further factors $m^{D_0}$ by adding or removing single boxes. The uncanceled Weyl product across the high and low parts gives the factorial ratio and $e^{vZ_0+o(1)}$.

Test one direction at a time with the previously observed exceptional set free of charge. For two directions at squared sine $u\le1/2$ the product of range projections allowing $r'$ new high positions has norm at most $\min(1,4^{r'}e^{-au/100})$. At small $u$ put $B'=P_0+P_1+P_+/2$ at the other positions, by occupation $0,1,\ge2$. With $T'=B'U_i B'$ on a degree $d'$ position the elementary two-plane estimate is
\[
 T'^*T'\le(1+O(d'^2u^2))P_0
  +(1-(d'-1)_+u/8)P_1+(7/16)P_+.
\]
Indeed the rotated amplitude into occupation two from one is $\sqrt{2(d'-1)u}(1+O(d'u))$ and from zero $O(d'u)$. Charge the high component using $\|v+w\|^2\ge\|v\|^2/2-\|w\|^2$ twice, first separating the original high part. The old exceptional set and vacancies cost $o(a)$ degree. The excess two-plane degree on normal positions therefore gives the exponential. Undoing the two penalties costs $4^{r'}$. Beyond $u=a^{-1+10\vartheta}$ the total cost of enumerating the small exceptional sets is absorbed by the occupation-one compression. In the later application with a larger prescribed exceptional list of size $a^{1-.85\tau}$, take the split at $a^{-\tau/2}$ instead.

Integrating the product bound on a fixed spherical cap in remaining dimension $n$ costs at most $C_0^n4^{r'}(n-1)!a^{-(n-1)}$ by the squared sine distribution. To see why it controls the incoming trace fraction, average the range projections on that cap. The norm is bounded by the maximum row integral of product norms via the Gram operator. On incoming vectors projection onto the tested range agrees with the test, and the incoming state is invariant under that unitary group.

Resolve the exact set of new highs after each test. These projections preserve the remaining unitary invariance and two-plane support. Their sum over locations is already counted. Only the cardinalities remain to be summed, costing at most $8^R2^v$ since the total number of \emph{new} positions is at most $R$. This gives the asserted coarse bound with an absolute constant. The $R$-sum is geometric and $m^{5D_0}t_0^{D_0}$ pays for defects and terminal choices. Hence
$X_v\le3C_0^{k_0v}e^{vZ_0}$.
With $k_0\le 2C\log a$, $Z_0\le5C\log a$ and $\Pi(\gamma)^g\Pi(\gamma_{>v})^{-l}\le3^{gv}a^{Cv}$, the cost in \eqref{nar-angular} is $\le a^{.004gv}$ when $g>V$.

\topic{A sharper bound for boundedly many exchanges}
When $g\le V$ we need
\begin{equation}\label{nar-pressure}
 X_v\le 3e^{-2vL/a}a^{\epsilon v}\Pi(\gamma_{>v})^{-v}.
\end{equation}
Both the decay in $L$ and the inverse factor $\Pi$ will matter.
To obtain the former, consider the current ordinary rank $n$, with
$|\gamma_1-a|\le a^{300\delta}$, $\gamma_n\ge k$. Take
$t'=\lfloor(1-a^{-\delta})k\rfloor$. Let $\mathcal T$ apply
$E_{y_jx_i}$ for $1\le i\le n$, $1\le j\le t'$, in decreasing $i$
and increasing $j$ within a row. Anticommutation gives the ordinary
character $\det^{-t'}$, so $\mathcal T$ shifts the type by $-((t')^n)$.
On the old copy $\mathcal T^*\mathcal T$ has scalar
\[
 C(\gamma,n)=\prod_{i\le n,\ j\le t'}(\gamma_i+\nu_j+n-i-j+1).
\]
To see this, start with a joint highest vector. Just before each
step its adjoint kills the current vector. Indeed commuting that
adjoint past earlier operators in the same row gives sparse raisers
$E_{y_{j'}y_j}$ with $j'<j$, which kill after complete rows since
these transform by determinants on the first $t'$ sparse letters.
The brackets with earlier complete rows give ordinary raisers
$E_{x_i x_{i'}}$ with $i'>i$, which commute through the other earlier
operations and kill the original vector. The single-step
anticommutator is the sum of the current degrees in $x_i,y_j$.
Reversing the product gives the displayed scalar on the highest
vector and hence, by covariance, on the whole copy.

Test the first axis $x=x_1$ with $P_{\le R}(x)$, allowing at most $R$
positions of occupation greater than one. We can drop the separate
restriction on failures for this upper bound. On a branch $\chi'$ of
rank $n-1$, write $\mu=\gamma_1-D'$ for the $x$-degree.
We use $0\le D',R\le a^{300\delta}$. The success probability
$p=\|P_{\le R}(x)Gz\|^2$ is constant on unit vectors $z$ of this
branch by complementary unitary invariance. Write $p'$ for the
probability on its shift by $-((t')^{n-1})$ in the isometry
$\mathcal T G/\sqrt{C(\gamma,n)}$. For fixed $\alpha>0$ we claim
\[
       p\le a^{2\delta D'+\alpha R} e^{-2L/a+o(1)}p'.
\]
All rows except the last commute with the test. Their squared norm
factor on the tested branch is $C(\chi',n-1)$ by the same adjoint
calculation. For the remaining row conjugate the $j$th step by the
weights
\[
 W_j=a^{\alpha\#\{i:h_i>1\}/4}
   \exp\left(\frac{10}a\sum_{i:h_i=0}\sum_{l=j}^{t'}N_{li}\right),
\]
where $h_i$ counts the tested letter and $N_{li}$ the sparse occupancy.
On a successful input
\[
 \#\{i:h_i=0\}=a-\mu+\sum_i(h_i-1)_+
 \le(a-\mu)_++a^{2\beta}R .
\]
Each vacant position has at most $a^{2\beta}$ sparse letters altogether.
Thus the initial squared cost is at most $(1+o(1))a^{\alpha R/2}$,
and $W_{t'+1}\ge I$. In $W_{j+1}E_{y_jx}W_j^{-1}$ factor out
$e^{-10Z_j/a}$ on the right, with $Z_j=\sum_{h_i=0}N_{ji}$.
The remaining local multiplier at one is
$e^{10\sum_{j<l\le t'}N_{li}/a}$, at two it is $a^{-\alpha/4}$, and at
higher occupations it is one. Distinct positions cancel in the
anticommutator. With $\ell_j=\nu_j+n-1$ the squared bound is
\[
 \max_{Z\ge0} e^{-20Z/a}
 \left(\mu-j+1-\ell_j+2Z+2R+2a^{-\alpha/2}\ell_j
                  +O((L+nt')/a)\right).
\]
Indeed the local diagonal is $h(1-Y)b(h)^2+(h+1)Yb(h+1)^2$
for $Y=N_{ji}$ and the indicated multiplier $b$. The maximum is
at zero since the expression in parentheses there is $a+o(a)$.

Let $\mathcal B$ bound the squared norm of $\mathcal T$ on
$P_{\le R}(x)Gz$ relative to the squared norm $p$ of that input.
To estimate $\mathcal B/C(\gamma,n)$ divide each last-row bound by
$\gamma_1-j+1+\ell_j$ and sum logarithms. The omitted sparse area is
at most $a^{-\delta}L+\nu_1=o(a)$, so $\sum_{j\le t'}\ell_j=L+o(a)$.
The opposite signs of $\ell_j$ in numerator and denominator give
at most $-2L/a+o(1)$. The term $O(Rt'/a)$ fits within the remaining
$(\alpha R/2)\log a$. Each of the $D'$ extra boxes in $\chi'$ over
$\gamma_{>1}$ increases the earlier-row product ratio by at most
$(k+1)/(k-t'+1)\le 2a^\delta$. Finally $\mathcal T$ cannot create
a new high position on $x$, so
\[
 C(\gamma,n)p
 =\langle\mathcal T P_{\le R}(x)Gz,\,P_{\le R}(x)\mathcal T Gz\rangle
 \le\sqrt{\mathcal B p\, C(\gamma,n)p'} .
\]
Squaring and cancelling proves the claim, with $p=0$ immediate.

For the remaining ordinary estimate first restrict to rank $n\le a^{\tau^2}$, with highest part within $3a^{1-.9\tau}$ of $a$. On writing $\gamma$ again for that ordinary type and taking $e=\epsilon/10$, the needed bound is
\[
 p\frac{D_{\chi'}(n-1)}{D_\gamma(n)}
 \le a^{e(1+D'+R)}(n-1)!\,a^{-(n-1)}\Pi(\gamma_{>1})^{-1}.
\]
At $n=1$ this follows from $p\le1$. Otherwise maximize
$p\,a^{-eD'/2}$ for $D'\le a^{300\delta}$, keeping $p,D',\chi'$
for the maximizer. On the whole $x$-degree window $[\mu,\gamma_1]$
we have $\|P_{\le R}(x)G\|^2\le p$, since each branch there has
defect at most $D'$. Choose an orthonormal basis $(z_i)$ of this
branch in weight vectors for an orthogonal axis $y$. Put
\[
 H'=D_{\chi'}(n-1)^{-1/2}\sum_i P_{\le R}(x)Gz_i\otimes\bar z_i,
 \qquad f(U)=\langle UH',H'\rangle .
\]
Invariance under $U(1)\times U(n-1)$ on both sides lets us take
$U$ to be a real rotation in $x,y$ with squared sine
$u=1-|U_{11}|^2$. For an integer $q'$ fixed below,
\[
 p^2D_{\chi'}(n-1)/D_\gamma(n)\le
 \int \binom{n+q'-1}{q'}|U_{11}|^{2q'} f(U)\,dU .
\]
Indeed the kernel is positive definite with integral one. In the
tensor product with its coefficient representation retain the
invariant projection of the kernel vector and the unit invariant
pairing from $G$. The latter has overlap
$p\sqrt{D_{\chi'}(n-1)/D_\gamma(n)}$ with $H'$.

On the cap $u\le\rho^2=a^{-1+10000\delta}$ fix a model $y$-weight
$\nu'$. Only equal $y$-weights pair, since the $x$-degree is fixed
and the rotation preserves their sum. With $c=\sqrt{1-u}$ the model
coefficient has modulus at most
$(1+o(1))a^{12000\delta D'} e^{-(\mu-\nu')u/2}$.
Indeed after removing determinants the powers $v,w$ in a binary
summand satisfy $v-w=\mu-\nu'$ and $\min(v,w)\le D'$. The diagonal
coefficient is $\sum_j\binom vj\binom wj(-u)^jc^{v+w-2j}$.

For the physical rotation pivot on occupation one at each position.
At local two-plane degree $d'\ge1$ the pivot is $c^{d'-2}(1-d'u)$.
Block elimination gives a middle diagonal block and a Schur
complement, with triangular factors acting on the outside vectors.
The latter fill vacancies or reduce a high occupation to one.
These two changes annihilate each other at the same position, so we can
fill vacancies first. The vacancy factor is $I+t_{d'}A_iP_{0,i}$,
where $A_i=x_i\partial_{y_i}$, $P_{0,i}$ projects onto zero
$x$-occupation and $t_{d'}=\pm\sqrt u\,c/(1-d'u)$. The high-to-one
map has norm $O(d'\sqrt u)$ by expansion at the identity. At degree
zero only the identity remains.

Put $t''=\pm\sqrt u$ with the same sign. Since $(A_iP_{0,i})^2=0$,
factoring out $I+t''A_iP_{0,i}$ leaves
$I+(t_{d'}-t'')A_iP_{0,i}$, which preserves the high set.
Here $|t_{d'}-t''|=O(d'\rho^3)$ and $\|A_i\|\le d'\le a^{2\beta}$.
The product of these extra factors therefore has norm at most
$\exp(O(a^{1+4\beta}\rho^3))=1+o(1)$. Abbreviate
$P=P_{\le R}(x)$. Equivariance of $G$ gives
\[
  \prod_i(I+t''A_iP_{0,i})P Gz
   =P\prod_i\big[(I+t''A_iP_{0,i})e^{-t''A_i}\big]G e^{t''E_{xy}}z .
\]
In brackets the zero-to-one term cancels, so each increase ends at
occupation at least two. High sets can only grow. Hence one may also
insert $P$ just before the bracketed product acts. A block adding
$h'$ highs to a given high set has norm at most
$(4a^{2\beta}\rho)^{h'}\exp(O(Ra^{2\beta}\rho))$. For a given
initial set there are at most $\binom a{h'}$ possible final sets,
and each final set has at most $\binom R{h'}$ predecessors.
The matrix norm thus costs at most the geometric mean of the two
counts in addition to the block norm. Summing in $h'$ and using
reversed inclusion for high erasure bounds the two products together
by $(1+o(1))a^{12000\delta R}$. The model raising string has length
at most $D'$ and step norm at most $\sqrt{D'(\gamma_1+1)}$ by
binary decomposition. Its exponential costs at most
$a^{6000\delta D'}$ and stays in the maximizing window, so $PG$
still contributes at most $\sqrt p$ on each side.

The outside maps only remove abnormal positions. There were at most
$a-\mu+(1+a^{2\beta})R\le a^{1-.85\tau}$ to begin with.
The Schur complement at each has norm at most $1+O(d'^2u)$, for a
combined cost of $\exp(O(a^{1-.72\tau}u))$. On normal positions the
logarithm of the pivot is $-(3d'-2)u/2+O(d'^2u^2)$. The sum of the
two-plane degrees over all positions is $\mu+\nu'$, with only
$O(a^{1-.72\tau})$ on abnormal positions. Thus the physical bound is
\[
 (1+o(1))p\,a^{10^5\delta(R+D')}
       \exp(-(a+3\nu'-O(a^{1-.72\tau}))u/2).
\]
Multiplying by the model bound gives an exponential factor at most
$e^{-(a_0+\nu')u}$, where $a_0=a-a^{1-.7\tau}$.

In the pairing defining $H'$ each $y$-weight contributes with its
multiplicity divided by $D_{\chi'}(n-1)$. Indeed the matrix
coefficient on each such subspace is a trace of the physical and
model compressions divided by this dimension. Denote the resulting
average by $\E_{\nu'}$. On the cap we may replace the exponential
by $(1-u)^{a_0+\nu'}$ at uniform relative cost $1+o(1)$ since
$a\rho^4=o(1)$. Extending the resulting positive integral to $u<1$
and applying \eqref{eq:narrow-beta} with $l=1$, $d'=n-1$ in polar
coordinates gives
\[
 \E_{\nu'}\int_0^1(n-1)u^{n-2}(1-u)^{a_0+\nu'}\,du
   =(n-1)!\prod_{i=1}^{n-1}(a_0+\chi'_i+n-i)^{-1}.
\]
This is at most $(1+o(1))(n-1)!\,a^{-(n-1)}\Pi(\gamma_{>1})^{-1}$
by $\chi'_i\ge\gamma_{i+1}$ and $na^{-.7\tau}=o(1)$.
Including the kernel, the loss besides $p$ and this factorial
product is at most $(1+o(1))a^{q'\tau^2+2\cdot10^5\delta(R+D')}$.

Set $b_*=a^{-\tau/2}$. For $\rho^2\le u<b_*$ the model bound $a^{3D'}(1-u)^{|\mu-\nu'|/2}$ suffices at $\nu'<.7a$, and otherwise use the two-plane penalty. For $u,1-u\ge b_*$ sum all abnormal lists against the occupation-one decay. In the remaining exchange cap write $D''=\gamma_1-\nu'$ and let $S'$ count positions of plane degree at least three. The model costs at most $a^{3D'-\tau|D''-D'|/4}$. On the physical side the perfect swap vanishes between occupations at most one at every such position, giving $\min(1,a^{4R-.2\tau(S'-2R)_+})$. This discards $D''>a^{1000\delta}$ and $S'>a^{2000\delta}$ with room to spare.

For smaller $D'',S'$ the squared mass on that sector of $H'$ is at most
\[
 p\,a^{O_C(1)}8^{S'}n^{5D''}(n-2)!a^{-(n-2)}.
\]
Indeed condition on the actual first-axis occupations in the physical input. Each branch map is a scalar times an isometry on the complementary group, with squared scalars summing to $p$. A second-axis high off the prescribed exceptions forces plane degree at least three. Apply the one-axis coarse price with that exceptional list, together with the child-type count. This is the precise use of the longer-list variant above. For $S'>100R/\tau$ the physical bound absorbs $8^{S'}$, and for $D''>100D'/\tau$ the model absorbs $n^{5D''}$. Below these cuts the losses are at most $a^{.01eR+500\tau D'}$ eventually. Taking $q'$ a sufficiently large constant depending on $C$ divided by $\tau$ pays for the remaining polynomial loss on the exchange cap, while $q'\tau^2$ can be made $<e/10$. This gives the small-rank estimate at the maximizer with slack. For any other branch use maximality and the dimension ratio $\le n^{D'+D_{\rm other}}$ by one-box Pieri.

To return from the shifted estimate to rank $n$ use the first $k'=\min(n,\lfloor a^{\tau^2}\rfloor)$ coordinates. On the branch highest vector the possible types there have total defect at most $D'$ from the first $k'$ shifted parts. There are at most $(2k')^{D'}$ choices. On their specified interlacing line the vector selects an isometry. Cauchy and the small-rank estimate cost this count and at most $n^{3D'}$ in dimension replacements.
Indeed we replace the child by the unshifted tail, the short parent
by the first $k'$ shifted parts and the short child by shifted parts
$2,\ldots,k'$. Each change involves at most $D'$ boxes and hence
costs at most $n^{D'}$ by branching and tensoring with the natural
module or its dual. Determinant shifts preserve dimension.

The remaining dimension product on the unshifted parts is
\[
 \prod_{i>k'}^n\frac{i-1}{\gamma_1-\gamma_i+i-1}
 \le\frac{(n-1)!}{(k'-1)!}a^{-(n-k')}
       e^{2\sum_{i>k'}\gamma_i/a+o(1)} .
\]
Here $\gamma_i=o(a)$ in the tail and $n|\gamma_1-a|/a=o(1)$ on the unshifted type. Restoring the full $\Pi$ factor costs at most $\exp((\sum_{i>k'}\gamma_i+k't'+D')/a)$, with $k't'=o(a)$. This is where the low-mass interval was used.

Iterate in a path basis for the tested frame, applying the sharp estimate to the original unshifted branch at each step. Each successful test is a scalar times a new isometry preserving the sparse highest and remaining mixed kernels. The sum of step defects is at most $D_0$, the tail mass increases by at most $D_0$ and the smallest ordinary part stays at least $k$. The number of paths is at most $(mv)^{D_0}$ by allocating the $D_0$ tokens $A-\mu_i$ to steps, then adding at most that many boxes to the tail there. Dimension factors telescope. With $\alpha=e=\epsilon/10$, the $R$ and $D_0$ sums converge geometrically since $\omega>V\epsilon$ and $m^2v a^\epsilon t_0=o(1)$. This proves \eqref{nar-pressure}.

\subsection{Lists of positions and cancellation}
We now impose the occupation tests while retaining the order and
length of the lists. Taking absolute values of the activation counts
at this stage would destroy the signed exponential.

\topic{The middle operator}
Mark the union of the two marker placements and leave these positions unfactored. Elsewhere pivot on matched occupations all one. If $M^0$ is the normalized position operator, its diagonal middle $M'$ has blocks $M^0_{00}$ and $M^0_{11}-M^0_{10}(M^0_{00})^{-1}M^0_{01}$ with 0 the normal pivot. The outside factors on the two vectors are identity plus maps from abnormal to normal. Before normalization, after removing the residual unitary, the normal block is
\[
 I-fI-\tfrac12\tr L_0\,I-\tfrac32\widehat L_0+O(a^{20\delta}\eta^3).
\]
In the second-order expansion an off-diagonal matched substitution has coefficient $\sqrt2$, while the two possible matched-residual returns give $\delta_{xx'}+3x'\partial_x$. The degree bound controls the remainder. The outside maps restore $d'$ missing matched letters at cost $(a^{15\delta}\eta)^{d'}$ on fresh exponents zero or one. A single vacancy or double has linear part replacing a residual letter by a matched one or the reverse, with constant coefficients bounded by $a^{5\delta}\eta$, and remainder $O(a^{20\delta}\eta^2)$.

At full match the normal block after normalization is $I+O(a^{30\delta}\eta^3)$. On a partial cell let $P$ project on the large old input plane and $Q=I-P$ on the residual space. We have $H_-=PL_0P+O(a^{15\delta}\eta^4)$ and $W'^*H_+W'=H_-+O(a^{15\delta}\eta^4)$.

Indeed the fresh projection of the large plane lies in the large left spectral space of $F_{\rm fr}$, so its unmatched rows have an extra factor $O(a^{3\delta}\eta)$, and the polar isometry on this plane differs from $W'$ there by $O(a^{6\delta}\eta^2)$. Normalization leaves the contraction
$\Gamma(W')(I-3\widehat{QL_0Q}/2)$
plus the cross term $-3\Gamma(U_0)\widehat{QL_0P+PL_0Q}/2$ and a remainder $O(a^{40\delta}\eta^3)$. The cross term vanishes between positions where tested and unmatched exponents are all one on both sides, since it changes total $Q$ degree. There are at most $a^{120\delta}$ failures per side and $a^{4\delta}$ abnormal positions. The latter have combined norm $1+o(1)$ by comparison with the unitary. The cross terms sum geometrically with ratio at most $O(a^{20\delta}\eta^2\sqrt{ba^{120\delta}})$ by splitting according to the side that fails and applying Cauchy to the squared location projections. Thus the middle has compressed norm at most two on any subset of positions.

Flag a position with tested or unmatched excess. Count flags $s_0$, flags with all fresh exponents one $f_0$, and positions with unmatched excess $z_0$, using primes on the opposite side. On any subset of the unmarked positions, with these counts taken on just that subset, the stronger bound is
\[
 2 a^{.0001(s_0+s'_0)-.01(f_0+f'_0)+.02(z_0+z'_0)} .
\]
The reference exchange vanishes on one-sided flags and common flags without unmatched excess. Each costs $a^{25\delta}\eta$. A one-sided full flag costs $a^{25\delta}\eta^2$ because one first-order move cannot repair the excess. A matched coordinate is protected by the pivot, the tested output already has one, leakage to the old complement is zero and the other unmatched axes have second-order entries.

At fixed intersection size $j$ of the two flag sets, a fixed input leaves at most $8^{s_0+s'_0}b^{s'_0-j}$ outputs for the sets and their extra labels. Indeed the intersection can be chosen in $2^{s_0}$ ways, its complement on the output side in at most $b^{s'_0-j}$ ways and the two further labels independently at each output position. The reverse count exchanges primes. The geometric mean pays $\sqrt b$ per one-sided flag. The residual price $a^{25\delta}\eta\sqrt b=(1+o(1))a^{55\delta}$, the constant powers per flag and the at most $2^{s_0+s'_0}$ intersection sizes fit into the $.0001(s_0+s'_0)$ allowance. Beyond the corresponding first powers at least $(f_0+f'_0)/2-z_0-z'_0$ powers of $\eta$ remain. The estimate follows by keeping just $a^{-.02}$ from each such power.

\topic{Squarefree arrays}
For $u$ late labels multiply the old vector by $\prod_j\sum_l v_l y_{j,l}$ in auxiliary commuting variables $v_l$. Squarefree coefficients record exactly the missing locations in one fresh color. The full squared Fischer norm multiplier on a late type $\xi$ on these labels equals
$\prod_{j\le u}(a+j-1-\xi_j)$.
Indeed for a unit auxiliary vector the squared operator projects onto zero occupancy of the indicated generators. Its spherical average is the ratio of the dimensions of type $\xi'$ at ranks $a-1,a$ by exterior Cauchy, and radial averaging supplies $\prod_j(a+j-1)$. At intermediate stages the full late type contains the initial one, so $\xi_j\ge\theta_{p+j+q-u}$ by branching. Each removed late pair thus saves $k_L^{-1/2}$ in norm. The nonsquarefree contribution for a full color is at most $aq^4/k_L^2$ relatively in squared norm by taking second derivatives at repeated positions and using the subset bound. Each completed color shifts the late type by one determinant. The no-hit main array therefore has squared norm
$(1+O(a^{-.6}))B_0^2\|G_R\|^2$.
The missing subsets are orthogonal records in the fresh exponents. An optional early pair, applied last, has at most $K_*$ vacancies per input and $q+1$ preimages per record. Removing it saves $K_*^{-1/2}$ relative to its scale. In either case a removed pair saves at least $a^{-1/2+\vartheta}$ apart from the single $\sqrt{q+1}$ allowance on an early list.

Let $q_0$ count old high positions touched by the remaining missing record after designated pairs are removed. The further gain is $a^{-.49q_0}$. Prescribe one responsible pair per touched position, using at most $(1+Rg(q+1))^{q_0}$ choices, remove the pairs and put the specified wedges back last. Sum squares over the old high sets before any operation changing old degrees. This qualification is essential.

\topic{External indices}
Let $\mathsf P_l=\sum z_{c,l}\partial_{y_l}v_{cy}$ with $y$ sparse and $v_{cy}$ exterior variables anticommuting with odd operators. Restrict to matched colors on unmarked positions, with all fresh exponents one and no tested excess, to obtain $\mathsf B_l$. The ordinary creation there has coefficient $\sqrt2$. Then $\mathsf B_l^2=0$. For the outside triangular factors $T_l$ use the exact expansion
\[
   \Big(\prod_l T_l\Big)e^{\sum_l\mathsf P_l}
   =\prod_l(I+\mathsf B_l)\ \prod_l[(I-\mathsf B_l)T_l e^{\mathsf P_l}].
\]
All factors here are even. The second product supplies $E'$ external indices, $n'$ unmatched, on each side separately. Let $e'$ be their marked-old count and $e_*$ indicate a prescribed early pair at a marked old position. Let $u_0$ count marker hits and $z_d$ ordinary restorations without activation. Counting Hilbert norms over the external sparse indices, and including $a^{-E'/2}$ once, the bound on a side is
\begin{equation}\label{nar-list}
 B_*\|G_R\|\,a^{.0001\vartheta-.40(u_0+e_*+e'+q_0+z_d)
                         -.08(E'-e'-n')_++ .001 n'}.
\end{equation}
The uncharged main term uses the actual squarefree array.

For clarity, the bookkeeping behind \eqref{nar-list} is as follows.
A length $j$ sparse contraction at a fixed position costs at most $a^{\beta j}$ in Hilbert norm by counting existing letters. Each external step costs at most $a^{-1/2+4\delta}$. A free location costs $a$, replaced by $\sqrt{N_-N_+}$ when there are at most $N_-$ input and $N_+$ output possibilities, by the squared projection sums and Cauchy. Known failures save at least $a^{.49}$ from a free location. Peel a specified missing pair where a fresh zero is required. On multiple restorations both the triangular factor and the peeled pair are paid per missing coordinate. On a multiple activation there is either visible excess, a peeled pair, or an off-diagonal factor, saving at least $a^{.49}$ at that location. At a singleton with no zero the matched identity terms cancel except on an old excess, where the input and output savings both apply. An unmatched request may use the $.001n'$ allowance. All second-order errors suffice directly.

Three first-order singletons need actual sums. On the remaining orthogonal record they are, up to signs,
\[
 D_l=c\,y_{j,l}\partial_{x_l},\qquad
 H_l=y_{j,l}\partial_{y_l},\qquad
 E_l=c'\,x_l\partial_{y_l}.
\]
Here $j$ is late or the optional early letter, $y$ sparse, $x$ old, and $|c|,|c'|\le 2a^{5\delta}\eta$. In the last term $x$ is in the complementary old plane. Creation in a tested direction would instead show an excess or require a prior vacancy. Both $D_l,H_l$ have removed a pair. In the $H_l$ case the activated color fills that zero, even in the presence of other zeros. The permitted sets omit at most $a^{5\delta}$ positions after the record and other locations are fixed.

Enforce distinct locations by partition inclusion-exclusion with all $D$ terms acting last. Within each of the two families $D$ and $(H,E)$ the operators supercommute. A singleton $H,E$ sum may act first and equals minus the excluded sum by the original kernels. The remaining record and its $q_0$ test commute with those sums because no tested old letter is created. A singleton $D$ sum acts last with norm at most $\sqrt{a(1+a^{2\beta})}$ before its scalar and peeled-pair saving, by the anticommutator. At a nonsingleton block pay one free location against at most $a^{-1+50\delta+\vartheta}$ per factor. These give a saving $a^{.48}$ per special singleton. Discrete choices and the M\"obius factorial cost at most $a^{5000\delta(u_0+z_d+E'+e_*+q_0)}$ apart from one $a^{20\delta}$ on the early list, using at most 30 indices of size $\le a^{120\delta}$ per charge. Output visibility for the fixed positions is applied to the original distinct-assignment vectors, not to separated inclusion-exclusion terms. The support passed to the middle satisfies
\[
 s_0\le R+2z_d+2E',\qquad f_0\ge R-u-z_d-q_0-E',\qquad z_0\le z_d+E'
\]
where $u$ counts one-sided markers in each orientation.

\topic{The sign and the open indices}
Use $u_{cy},v_{cy}$ for exterior variables on the two sides. Split the dual fresh contraction as $\Delta D'\Delta$ where $\Delta$ is $a^{-.23}$ on unmatched axes, one otherwise. Its entries there were bounded by $\eta$, so $D'$ is bounded entrywise by two. On ordered words use

\[
 \mathcal C_J(u_{i_p}\cdots u_{i_1}v_{j_1}\cdots v_{j_p})
  =(-z/a)^p\det[D'_{c(i_\alpha)c(j_\lambda)}
           {\bf1}_{y(i_\alpha)=y(j_\lambda)}]_{\alpha,\lambda\le p},
\]
and zero at unequal or excessive lengths. The two exterior commutation signs $(-1)^{\binom p2}$ cancel and the bra order gives the positive identity pairing before $(-z/a)^p$. On the unsplit list all determinant terms are equal after relabeling by anticommutativity, leaving one $1/p!$ from the two exponentials.

For $\mathcal R_{ij}=\delta_{ij}+2\sum_{c\le l}u_{ci}v_{cj}$ on the sparse alphabet, and a polynomial type $\tau'$ of size $N'$ within $4J$ of $L$ with first part $\le a^{1-\beta}$, one has
\[
 \mathcal C_J\Gamma_{\tau'}(\mathcal R)
    =e^{-z\mu_l}(I+O(a^{-\beta/8})),\qquad |z|\le32 .
\]
With $p'>0$ extra variables per side the operator bound on their index spaces and the representation is $|e^{-z\mu_l}|a^{-p'}J^{100p'}$. To check this, on a tensor realization let $E=(E_{ij})$ be the matrix of total units. It is positive as a sum of entangled line operators, and both it and its index transpose have norm at most $B'=2(k+\tau'_1+1)$ by adding or removing one box in the Casimir formula. Thus $\|\tr_{\rm index} E^d\|\le N'(B')^{d-1}$.

With $h'$ internal symbols not paired to themselves the graph consists of open paths and cycles. Sum over distinct particles by recursively subtracting collisions. Order totals along paths and cycles by the matrix-unit commutator, restarting the order on each merged graph. Collision subtraction has at most $h'!$ terms and the order corrections at most $(1+2h'^2)^{h'+1}$ by choosing the first interchange with a commutator. For $r'$ remaining vertices, empty cycles $c_0'\le h'-r'$ and nonempty cycles $c_1'\le\min(r',h'/2+h'-r')\le 3h'/4$, since each contraction creates at most one new cycle. Paths give powers of the index transpose and cycles traces of $E$. The price is at most
$(N')^{c_1'}(B')^{r'-c_1'} k^{c_0'}$
per term. With counts this is bounded by $(10J)^{12h'}a^{h'-\beta h'/4}$. This uses total units only after summing the distinct particle actions.

Self-pairings give the exact scalar
\[
 \sum_{s'=0}^{\min(N'-h',J-h'-p')}
   \binom{N'-h'}{s'}
    (-2z\,\tr D'_{[1,l]}/a)^{s'} .
\]
For $h'+p'\le J/2$ the omitted exponential tail is negligible compared with $|e^{-z\mu_l}|$ and the full binomial is $e^{-z\mu_l}(1+O(a^{-\beta/8}))$. Indeed the matched diagonal entries are $1+O(a^{-1/4})$. Beyond this range the relative loss $e^{O(J)}$ is at most a constant to the power $h'+p'$. Counting colors and permutations then costs at most $J^{40(h'+p')}$ against the gain $a^{-\beta h'/4}$ and $a^{-p'}$. This proves the estimates with room for the external indices.

To use the global matrix between the remaining matched steps, expand the identity on the local sparse exterior algebra as
$\Gamma(\mathcal R+(I-\mathcal R))$. The order-$q'$ term consists of $q'$ creations, $\Gamma(\mathcal R)$, $q'$ contractions in reverse order and $(I-\mathcal R)^{\otimes q'}/q'!$ on those indices. At a position with bra and ket steps $b',c'\in\{0,1\}$ the designated contraction numbers are $r'=q'+b'$, $s'=q'+c'$. Sparse restrictions preserve the applicable types by dual branching. At $r'=s'=1$ combine the actual two steps with the correction from $I-\mathcal R$. The ordinary factor is
\[
 b_{c_1} M'_i b_{c_2}^* -2{\bf1}_{c_1=c_2}M'_i
\]
where $b_c^*$ is the restricted fresh creation. It is $O(a^{15\delta}\eta)$ between admitted inputs by comparison with the same unitary fixing the matched letters, since a double creation contributes $\sqrt2$ on each side. The first term has positive sign because the exterior variables cross two odd operators. A failed admission instead saves by counting the $O(a^{120\delta}+a^{4\delta})$ failures.

For $r'+s'\ge3$ even a free location costs at most $2a^{1-(1/2-\beta)(r'+s')}$. With just one hard step the opposite side must be abnormal. The transition gains $O(a^{15\delta}\eta)$ unless that side had matched excess. The latter loss is at most $a^{4\delta}$ and occurs at most $E'_++E'_-$ times. Freezing an actual hard position loses no full flag because its own input is admitted and the opposite side is either admitted or matched-abnormal. The remaining support bounds therefore still apply. Including choices of new words and colors costs at most $J^{150(\sum(r'+s')+E'_++E'_-)}$. The ordinary savings at nonexceptional positions are at least $a^{.12(r'+s')}$ before this cost.

Consequently the contracted middle pays its compressed bounds times $O(1)|e^{-z\mu_l}|$ and, per side, $a^{-.23 n'+2000\delta E'}$, with the $a^{-E'/2}$ already charged in \eqref{nar-list}. With no external steps the leading factor multiplies the original middle coefficient, with error $O(a^{-\beta/10})$ on its norm scale. True markers are sparse-free, so the exterior identity expansion there requires no steps and preserves the marked-position bounds.

\subsection{Assembly and the single exchange}
Combining flags, \eqref{nar-list} and contraction gives, per side apart from the marked transitions, exponential and common angular normalization,
\[
 B_*\|G_R\|a^{.001\vartheta-.008R+.01u
          -.38(u_0+e_*)-.34(e'+q_0+z_d)-.19 n'-.03(E'-e'-n')_+}.
\]
For example the flag exponent before allowing the count sums is bounded by
$-.0099R+.01u+.01q_0+.0302(z_d+E')$.
This verifies slack even when $e'$ and $n'$ overlap. The costs of splitting into exact counts are polynomial in $2+R+2z_d+2E'$ and absorbed by geometric margins.

A pair of colors outside the chosen matching is misaligned, even
if the two unmatched colors have the same name. A common marker
with $t_i$ hits and misaligned colors costs $\eta^{h-t_i}$. A one-sided matched marker costs at most
$(a^{5\delta}\eta)^{(h-t_i-1-e_i)_+}$ since its matched component opposite an old position has degree at most $1+e_i$ with $e_i$ local activations. The one-sided unmatched price is
$(a^{5\delta}\eta)^{(g-t_i-e_{*,i})_+}$ because the opposite old position still needs that many fresh letters. These bounds follow from the binomial factorial moments for a rotated pure power. The odd word forces the required late counts.

Reserve $.37$ per hit or marked early pair and $.32$ per marked
activation. At a common marker the two odd words must agree, so the
hit count $t_i$ is the same on both sides. The reserved factor is
therefore $a^{-.74t_i}$, enough with $\eta^{h-t_i}$ to give
$a^{-.48h}$ for a misaligned pair. The two one-sided prices are
at most $a^{-.32(h-1)}$ and $a^{-.37g}$, respectively. Fixing one
injection cancels the placement normalization after summing that
injection. At $u$ one-sided markers per side and $d'$ misaligned
common positions there are at most $b^u(g+1)^{4(u+d')}$ second
injections. Each one-sided price must cover $b^{1/2}$ and $a^{.01}$.
For $g\ge2$ the two orientations contain $2v$ unmatched labels in
total and give a saving at least $a^{.04gv}$ before small allowances.

At $g=v=1$, a positive order $j$ has only unmatched external indices and saves $a^{.38j}$ against the worst placement cost $a^{.30}$. At zero order retain this last crude price together with $a^{-.008(R+R')}$. A second estimate on the \emph{same} shells uses no triangular factors. On each side the full list after normalized placement has norm $\le a^{.001\vartheta}B_*\|G_R\|$. On the main list marker hits save $a^{.44}$, because the marker is recognizable by exponent $\ge2$ or at least $h-1\ge2$ hits pay for $\sqrt b$.

Without a hit rotate the single fresh axis against the tested old axis with absolute cosine $c\le\eta$. Fix spectator data and restrict to the $N'$ positions with all early letters and no other spectators, including the marker. At any other such position there is just one fresh letter. On the possible marker locations the diagonal entries have modulus $c^h|\phi_h|^{N'-1}$ and off-diagonal entries are bounded by $hc^2(1-c^2)^{h-1}|\phi_h|^{N'-2}$, where $\phi_h=c^{h-2}(1-h(1-c^2))$. Since $h\ge3$, $|\phi_h|\le h\eta\le1/2$. Both row and column sums are $O(h\eta^2)$. This proves a second price $a^{-.40}$ on the main list, and the early list has the elementary price $a^{.002\vartheta}$. Interpolate with the crude bound with weights $1/4$ and $.01\vartheta$, respectively. The result is at most
$a^{-.2-.002(R+R')}$ or $a^{.006\vartheta-.00008\vartheta(R+R')}$.
This is enough for the same positive shell sum in both cases.

Bound $\|G_Rx\|$ by $a^{\omega R/2}\langle L_{\rm ex}x,x\rangle^{1/2}$ and sum both shells. The physical price besides $B_*^2|e^{-z\mu_l}|$ and the geometric mean of the two forms is now $\le a^{-.025gv}$, except on the early lists at $g=v=1$ where it is $\le a^{.012\vartheta}$. Apply the arithmetic mean and \eqref{nar-angular}. At $g\le V$ the angular cost using \eqref{nar-pressure} is bounded by $a^{.0005\vartheta gv}e^{-2vL/a}$. This supplies the missing factors of $e^{-z\mu_g}$ uniformly near one.

At $g>V$ the coarse cost $a^{.004gv}$ and missing exponential $\le a^{.001gv}$ are absorbed by the physical saving. On the large disk simply bound the exponential by $e^{32\mu_g}$.

On full cells every nonleading main term has a mismatch, hit, restoration or external index, hence a power saving. For the leading term the placements agree, phases cancel and the retained arrays have the squarefree norm calculated above. The normalized middle differs from identity by $O(ba^{30\delta}\eta^3+a^{19\delta}\eta)$ on these patterns. Normal positions have cubic error and only the few abnormal and marked positions require first-order control. The equal injections sum to one after normalization. The leading main term is therefore $B_0^2 e^{-z\mu_g}(1+O(a^{-\beta/10}))$ uniformly at the original old singular inputs. The early lists cost at most $a^{.008\vartheta}$ times their respective scales on full cells. Restoring the exact integral proves \eqref{nmain}--\eqref{nlarge} and completes the large-crossing argument.

\subsection{The remaining binary comparison}\label{sec:lastbinary}
Let $a\ge4$, $b=a+1$ and $\lambda\vdash ab$ with
$\ell(\lambda)\le a$ and $J_0=\lambda_a\le2$. Take the cut width
$w=w_0=a+2$, which can be smaller than $\lambda_1$, and write
\[
 \lambda-(w^a)=(\sigma,0,\ldots,0,-\operatorname{rev}\eta),\quad
 \tau=\eta_{>1},\quad N=|\sigma|,\quad A'=|\tau|,\quad K=N+A'.
\]
Then $T\ge S$ if $K+\sigma_1+\tau_1\le a$. Missing parts count as zero. We have $\eta_1=a+N-A'$ and $N-A'=2-J_0$.

Use ordinary letters $U$ of rank $\ell\sigma$ and dual core and trailing letters $X,Y$ of ranks $d',\ell\tau$, with $d'=1,2$ on the two sides. The equal slot weight is $-d'$, with outer sign $\sgn^w$. After the determinant shift the joint label type is the Cartan summand of $S_\sigma$ times the dual of $S_\zeta$ with $\zeta=\eta$ or $(w,\eta)$. It is the joint kernel of contractions between ordinary and dual letters. Indeed the sum of their adjoint squares is minus the cross Casimir. Disjoint supports make this zero on the sum of highest weights, and strict dominance makes it positive on every other constituent. The slot spaces are
\[
 B_{qi}=\Sym^q U\otimes\Sym^{d'+q-i} X\otimes\Sym^iY,\qquad 0\le i\le d'+q.
\]
If $w$ is odd, $a-K\ge2$ source slots repeat the single pure core, so the exterior source is zero. The inequality $a-K\ge2$ also holds when $\sigma_1+\tau_1\le1$, since then $K\le2$.

For even $w$ use the symmetric algebra on the $B_{qi}$. Core contraction $D=\partial_u\partial_x$, cross raising $E=x\partial_y$ and trailing contraction $C'=\partial_u\partial_y$ extend from generators as derivations and generate a two-step translation group. On evaluation tuples with nonzero pure core the source can be normalized to pure value one and entire blocks $10,01,11$ zero, by homogeneity and the three translations. Thus the source is bounded by the highest multiplicity at $(\sigma,\tau)$ in the symmetric algebra on $\Sym^q U\otimes\Sym^i Y$ for $i\le1+q$ excluding these three blocks and $00$. Each multiset in this bound has $j\le K/2$ slots.

At the target fix the pure quadratic $F_0$ extracting $xy$. Its stabilizer is the determinant-one diagonal torus and its coset by the swap. For each multiset insert the core word $x^{q-i+1}y$ in each slot. This is injective, of torus weight $2-J_0$. At $J_0=1$ reflect to supply the other weight. At $J_0=2$ take the reflection-even projection, injective since the reflected content in each block is identical or disjoint. At $J_0=0$ decrease the exponent of $x$ by one and increase that of $y$ in one block with $q-i>0$, averaging over occurrences, before taking that projection. Symmetric comultiplication preserves rank. Coincident reflection content then means one changed $q-i=2$ or two occurrences of $q-i=1$, with all other differences zero. In either case reflection fixes the image. This gives independent stabilizer maps from $S_{(w,\eta_1)}X$ into the raw nonpure target factors.

After tensoring with the dual of the specified core type the resulting representations are polynomial in $X^*$ of degree $2(b-j)$, since $2j+N-A'\le\eta_1$. In an irreducible $\det^v\Sym^u$ on that dual, a fixed line requires both $v,u$ even, and it extends from $F_0$ by $F^{u/2}(\det F)^{v/2}$. These covariants contribute $b-j$ pure slots.

To impose the kernels let $F$ vary over invertible quadratics, $T_\alpha$ the trilinears of block $10$ and $l_\rho$ the linear forms of $01$. Use the successive translation parameters
\[
 b_\rho=-F^{-1}l_\rho,\qquad a_\alpha=-\tfrac14\tr_{F^{-1}}T_\alpha,\qquad
 c_{\alpha\rho}=-\tfrac12\tr_{F^{-1}}\big(z_{11,\alpha\rho}
                                      +T_\alpha(b_\rho,\cdot,\cdot)\big).
\]
They set $01$ to zero and kill the two traces on $10,11$. The trace of the three placements of $a_\alpha\otimes F$ is $4a_\alpha$. The ordered translation and the three equations give uniqueness, hence the normalized tuple is invariant and the construction equivariant for the row groups. Substitute into the nonpure factors.

On $F=\operatorname{diag}(1,t)$ a raw term with $u$ total $x$ letters
in the nonpure slots vanishes to order at least $(a-2j+u)/2$.
Indeed under $\operatorname{diag}(1,t^{-1/2})$ the dual core supplies
at least $\eta_1$ dual $y$ letters against $2j+N-A'-u$ ordinary ones.
In a slot $(q,i)$ with $u'$ copies of $x$, count the occurrences of
$T_\alpha(y,y,y)$ and $l_\rho(y)$ in each substituted term by $c$.
Its pole order $P$ (negative for a vanishing term) satisfies
\[
                        2P\le q+i+u'-2+c.
\]
To check this, assign the current generator degree $q+i+u'-2$.
Each operation of pole order $p_0$ lowers this degree by at least
$2p_0$ minus the number of counted variables in its parameter.
A derivative in $x$ removes an $x$ and may have a simple pole.
A derivative in $y$ needs a counted variable for a pole.
Multiplication by $x$ is regular, and multiplication by $y$ uses
$l_\rho(y)$ at a pole. A central operation lowers $q+i$ by two and
can have a double pole only from $T_\alpha(y,y,y)l_\rho(y)/t^2$.
These inequalities telescope. For the residual generator the degree
can be negative at $q+i=1$ only for the two counted variables.
At $q=i=0$ the values on $x^2,xy,y^2$ are $1,0,t$, respectively,
and the last has pole order $-1$ as required.

After summation to the two trailing highest types, the total count is at most $\sigma_1+\tau_1$ by Pieri in the designated variables, whose separate degrees commute with those row actions. The net vanishing order is at least $(a-K-\sigma_1-\tau_1)/2$. Every nonzero rank-one quadratic is equivalent to $\operatorname{diag}(1,0)$, so a genuine pole on the irreducible determinant divisor would already occur along a translated diagonal curve with arbitrary other coordinates. The covariants are therefore polynomial. On the slice with the three whole blocks zero at $F_0$ they recover the independent original maps, proving the claim. This supplies the last small crossing and concludes the proof of Theorem~\ref{th:narrow}.

\section{A conditional reduction for arbitrary diagrams}\label{sec:proofA}

How far are the two comparisons from a result uniform in the shape?
One part of the problem can already be phrased without the
first-row cutoff in Theorem~\ref{new}.

\begin{corollary}\label{unconditional-range}
Fix $B,C>0$. For all sufficiently large $a$, if $a<b$,
$\ell(\lambda)\le a$, $J_a\le B\log a$, $g\mu\le Ca\log a$
and $\mu\ge2a^{1-10^{-6}}$, then $S\le T$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{new} if $\lambda_1\ge b+2a^{.98}$.
Otherwise $E\le 2a^{1.98}$. At least half the rows are at most
$\mu$, so $\mu\ge b-O(a^{.98})$ by the deficit bound.
Hence $g=O(L)$. All opposite differences are eventually at most
$2a$. By the chord bound for $\log(1+x/a)$ on $[0,2a]$,
\[
 E=\tfrac12\sum_{i=1}^a|\lambda_i-b|
 \le\sum_{i=1}^a|\lambda_i-\mu|
 =\sum_{i\le a/2}(\lambda_i-\lambda_{a+1-i})
 \le\frac{2a}{\log3}J_a.
\]
The inequality uses $a|\mu-b|\le\sum_i|\lambda_i-\mu|$.
Theorem~\ref{main:excess} applies.
\end{proof}

\topic{The conditional argument}
We now ask for a single threshold
\begin{equation}\label{eq:uniform}
 \exists\,a_0\quad\forall\,b\ge a\ge a_0\quad
 \forall\,\lambda\vdash ab,\qquad S\le T .
\end{equation}
Even with such a threshold, stabilization at fixed $a$ would leave
a finite set of possible exceptions unless those orders were
settled separately. The reduction below proves an implication.
Its six hypotheses are preliminary. Several ask for the comparison
itself on restricted families. We state the conclusions needed for
the reduction so that the implication can be checked without any
of the proposed analytic estimates.

\subsection{A test for large spread}
Let $D_n=\dim\mathbf S_\lambda\C^n$ and let $K_n$ be the dimension
at weight as equal as possible, in a fixed order of floors and ceilings
of $ab/n$. At an endpoint $n=a,b$ define $M_n=[s_\lambda]h_n[h_{ab/n}]$.
By Cauchy, $M_n$ counts permutation invariants of the balanced weight
space. For the corresponding Weyl group character, see
\cite[\S4]{Gay}. We use permutation matrices in $\GL_n$ throughout,
so no sign from a choice of lifts to $\SL_n$ is implicit.
Indeed at an endpoint, putting $k=ab/n$, a diagonal correction
to a permutation matrix $P$ contributes
$\det(P)^{-k}=\sgn(P)^k$ on weight $(k^n)$.
At every rank the balanced weight is maximal, by the
$\mathfrak{sl}_2$ strings on pairs of letters. In particular
\begin{equation}\label{eq:cost}
 D_n\le(1+ab)^n K_n.
\end{equation}
Here are the two global bounds used in the reduction.

\begin{hypothesis}[Large ratios]\label{hyp:ratio}
For some fixed $B_0\ge2$ and all sufficiently large $a$ the comparison
$S\le T$ holds for every $b\ge B_0a$ and every $\lambda\vdash ab$.
\end{hypothesis}
Quadratic stabilization alone does not yield this bound.

\begin{hypothesis}[Large spread]\label{hyp:spread}
For fixed $B_0\ge2$ there is a constant $D$ such that, uniformly over
$\lambda\vdash ab$ with $\ell(\lambda)\le a$, for
$a\le n\le b\le B_0 a$ and $J_n\ge D\log n$, one has
\[
 n!M_n=K_n(1+O(n^{-10}))\quad(n=a,b),\qquad
 K_{n+1}\ge n^2K_n\quad(n<b)
\]
for large $a$. Each estimate requires only the indicated rank to have
large spread. In particular growth from $n$ to $n+1$ requires
$J_n\ge D\log n$ alone.
\end{hypothesis}
The difficulty is to estimate traces on a single weight space.
An estimate on the whole Schur module need not survive Fourier
extraction at that weight. A proposed argument requires bounds
uniform in the frequencies on the letters fixed by each permutation.

\begin{lemma}\label{lem:median}
Under Hypotheses~\ref{hyp:ratio} and \ref{hyp:spread}, any sequence
of counterexamples with $a\to\infty$ eventually satisfies
\[
  b\le B_0a,\qquad J_a=O(L),\qquad g\mu=O(aL).
\]
\end{lemma}
\begin{proof}
Padding by zeros and concavity give $J_n\ge (a/n)J_a$. Thus if
$J_a/L$ tends to infinity on a subsequence, multiplying the growth
estimates at all ranks gives $K_b/K_a\ge a^{2g}$.
This exceeds $b!/a!\le(B_0a)^g$ by a diverging factor. Applying the
endpoint estimates contradicts $S>T$.

Put $t=\lfloor a/3\rfloor$ and $c=\log(1+\mu/b)$. At rank $b$ at
least $\min(g,t)$ of the first $t$ rows face zeros. Keeping the
first $t$ rows in Weyl's cross product gives
\[
 J_b\ge c\min(g,t),\qquad
 \frac{D_b}{D_a}=\prod_{j=a+1}^b\prod_{i=1}^a
       \left(1+\frac{\lambda_i}{j-i}\right)\ge e^{ctg}.
\]
Since $\mu\le2b$, $c\ge\mu/(3b)$.
Also $\min(g,t)\ge g/(4B_0)$ eventually. If $g\mu/(aL)$ tends to infinity
on a subsequence, so do $J_b/\log b$ and $ctg/(aL)$. At rank $b$ alone
the first estimate of Hypothesis~\ref{hyp:spread} and \eqref{eq:cost}
give
\[
 T\ge \frac{D_b}{2b!(1+ab)^b}>D_a\ge S
\]
eventually, as the logarithm of the denominator is $O_{B_0}(aL)$.
\end{proof}

\subsection{Several long rows}
In this and the next subsection all sequences have $a\to\infty$,
$a<b\le B_0a$, $\lambda\vdash ab$ and $\ell(\lambda)\le a$.
The constants $B_0>1$ and all implicit constants are fixed.
A row is of quadratic size along a subsequence if the ratio
of its length to $a^2$ has a positive limit.

\begin{hypothesis}[Several quadratic rows]\label{hyp:log}
Suppose $J_a=O(L)$. Then $T\ge S$ eventually in each of the
following two cases.
\begin{enumerate}
\item $1\le g=O(L)$, $g\mu=o(a)$ and $\liminf\lambda_2/a^2>0$.
\item $g/L\to\infty$, $g\mu=O(aL)$, $\mu=o(a/L^2)$ and, for some
fixed $k\ge2$ and $\epsilon>0$,
$\lambda_k\ge\epsilon a^2$ and $\sum_{i>k}\lambda_i=o(a^2)$.
\end{enumerate}
\end{hypothesis}

The first case is a separate proposed comparison at logarithmic
gaps. It would extend Corollary~\ref{unconditional-range} to
$\lambda_2\ge\epsilon a^2$ and $g=O(L)$ without the lower bound
on $\mu$. Indeed the excluded medians satisfy $g\mu=o(a)$.
The result proposed in \cite[Theorem~1]{Cycles} permits arbitrary gaps
at sufficiently small linear height. See also \cite{Strips}.
For two long rows and $o(a)$ boxes below them, compare
\cite[Theorem~A]{Leading} with $r=2$, $c=0$ and $\delta=\epsilon/B_0$.

The second case needs more than the first with a larger constant.
For example, let $t$ count the columns of the residual diagram
below the long rows whose height exceeds half the residual rank.
Removing these columns by determinant shifts in a coefficient
integral requires estimates as $t\to\infty$, both for
$gt/a\to c>0$ and for $gt/a\to0$. Even an odd shift $w\to\infty$
with $wg=o(a)$ must be treated. A bound for a fixed positive
separation between a saddle and the boundary does not cover a
sequence along which that separation vanishes.

\subsection{A single long row}\label{sec:lone}
Write $\lambda=(ab-q-t,q,\tau)$, with $t=|\tau|$,
$\beta=(q,\tau)$ and $U=|\beta|$. Suppose
\begin{equation}\label{eq:lone}
 J_a=O(L),\qquad m=\lambda_{\lceil a/2\rceil}=o(a/L^2),
 \qquad q=o(a^2).
\end{equation}
The estimates we need at the start and end of a descent are
different. At the start, a third row of length at least $a^{1+\eta}$
can be used along with the second row to offset the change of
factorial.

\begin{hypothesis}[A separated group of rows]\label{hyp:prefix}
Suppose \eqref{eq:lone} holds with $q\gtrsim a^2/L^2$ and
$\tau_1\ge a^{1+\eta}$ for some fixed $\eta>0$.
For a fixed $k\ge2$ satisfying $\beta_k\ge a^{1+\eta/4}$
and $\beta_{k+1}\le a^{-\gamma}\beta_k$ for some fixed
$\gamma>0$, put $W=\prod_{i=1}^k(\beta_i/a)$.
On a further subsequence $b!T\ge(cW)^g a!S$ for some fixed $c>0$.
\end{hypothesis}

The proposed estimate compares signed sums of traces after
truncating the supports of permutations. For the exclusion of
this case, \cite[Theorem~1]{Absolute}, if assumed, would suffice
directly since $W/a\to\infty$.

\topic{A descent on the tail}
We need a precise way to recognize the last pair of a descent.
Let $C_{r,h}$ denote the symmetric series
\[
 C_{r,h}=\left(\sum_{i\ge0}(-1)^i e_i\right)
            h_r\left[1+\sum_{j=1}^h h_j\right].
\]
For $rh-|\nu|\ge\nu_1$ one has
$[s_\nu]C_{r,h}=[s_{(rh-|\nu|,\nu)}]h_r[h_h]$.
Indeed, set the first letter to one and multiply by the first-row
Weyl factor. Any other choice of first part in the alternant
would leave a shifted part exceeding $\nu_1$.
Put $B_{N,a}=C_{N,a}-C_{N-1,a}$. Increasing the number of factors
and increasing the degree bound from a common starting pair $(a,a)$
gives
\begin{equation}\label{eq:telescope}
 T-S=\sum_{N=a+1}^b[s_\beta](B_{N,a}-I_N),\qquad
 I_N=\sum_{j=1}^a h_j[h_N]C_{a-j,N-1}.
\end{equation}
Here $U=o(a^2)$ ensures that all restored first rows are legal.
The formula for $I_N$ follows by separating the factors of degree $N$.
Only $jN\le U$ can contribute to $[s_\beta]$, so $j=o(a)$.

Fix $C_0>2B_0$, and an integer $K\ge\max(600,100(2C_0+1))$.
In $I_N$ expose the degrees $N,N-1,\ldots$ successively,
as in the displayed sum. Count an empty degree as a step.
Stop a branch after $s$ steps and $c$ exposed factors when
\[
                    s=c+\min(N-a,Kc).
\]
There is a factor of degree $N$. During the first
$\lceil 2(K+1)U/a\rceil+1=o(a)$ steps every exposed factor
has degree at least $a/2$. Thus $c\le2U/a$ on any branch
that can contribute. The right hand side is nondecreasing,
is at most $(K+1)c$ and is positive at the first step.
Since $s$ increases by one, the stop occurs in this interval.

The remaining series is $C_{a-c,N-s}$ with $N-s\ge a-c$.
Call the pair \emph{terminal} if, for every $N$ and every such
branch contributing to $[s_\beta]$, interchanging the two indices does not decrease the
coefficient at any $s_\nu$ that can contribute to $s_\beta$
after multiplication by the exposed factors.
In particular $\nu\subseteq\beta$. Here and below allow
$b\le C_0a$ at a terminal pair.

\begin{hypothesis}[Linear or larger transverse size]\label{hyp:exchange}
At terminal pairs with $a^2/L^2\lesssim q=o(a^2)$,
$c_*a\le t=o(q)$ for some fixed $c_*>0$ and
$\sum_i(\tau_i-m)_+\le a^{1+o(1)}$ for some $0\le m=o(q/a)$,
each increment in \eqref{eq:telescope} is eventually nonnegative.
\end{hypothesis}

\begin{hypothesis}[Small tails]\label{hyp:packet}
For $a<b\le C_0a$ we have $T\ge S$ eventually if either
$U=o(a^2/L^2)$ or $q=o(a^2)$ and $t=o(a)$.
\end{hypothesis}

The last two hypotheses are stated at the level of coefficients.
For Hypothesis~\ref{hyp:exchange} the proposed proof exchanges the
indices at the stops and bounds the loss on discarding large
transverse degrees relative to the same positive contribution
in $B_{N,a}$. The estimate before applying the alternating factor
is needed at \emph{both} caps $\lfloor\delta a\rfloor$ and
$\lfloor\delta a\rfloor-1$, with fixed small $\delta>0$.
For the first alternative of Hypothesis~\ref{hyp:packet} compare
\cite[eq.~(1)]{Redistribution}, since eventually
$U\le a^2/(10^{14}\log^2 a)$. For $t=o(a)$ the proposed argument
subtracts an exact equality for columns before estimating finite
sums indexed by the transverse degrees. Bounds on each sum
separately lose the sign. The errors after subtraction have to be
small relative to the first surviving term.

\begin{proposition}\label{prop:lone}
Under Hypotheses~\ref{hyp:prefix}--\ref{hyp:packet},
\eqref{eq:lone} implies $T\ge S$ eventually.
\end{proposition}
\begin{proof}
There are $O(1)$ opposite
spreads greater than $a^{3/2}$. Apart from the first pair each costs at most
$q$ in absolute deviation from $m$, since each pair straddles $m$. The
part paired with the first costs at most $m$. On all smaller
spreads use the chord of $\log(1+x/a)$ on $[0,a^{3/2}]$. Thus
\[
 U\le am+O(q+a^{3/2}L)=o(a^2),\qquad \lambda_1\sim ab.
\]
Suppose $T<S$ along a sequence. If $U=o(a^2/L^2)$ along a
subsequence, apply Hypothesis~\ref{hyp:packet}. We may therefore
assume $U\gtrsim a^2/L^2$, so the displayed bound gives
$q\gtrsim a^2/L^2$.
 If $\tau_1\ge a^{1+\eta}$ for some fixed $\eta>0$, the logarithmic bound
limits the number of rows of $\beta$ of length at least $a^{1+\eta/4}$
by a constant $H$. Divide $[\eta/4,\eta/2)$ into $H+1$ equal half-open
intervals. Pass to a subsequence on which one fixed interval $[u,u+\gamma)$
contains no exponent $\log_a(\beta_i/a)$. Selecting above this cut gives
a fixed $k\ge2$ with
\[
 \beta_{k+1}\le a^{-\gamma}\beta_k,\qquad
 W=\prod_{i=1}^k(\beta_i/a)\gtrsim a^{1+\eta}/L^2 .
\]

Hypothesis~\ref{hyp:prefix} gives a contradiction since $W/a\to\infty$
and $b!/a!\le b^g$. Thus $\tau_1\le a^{1+o(1)}$.
Only $O(L)$ opposite differences exceed $a$ and the others sum
to $O(aL)$ by the chord bound. Consequently
$\sum_i(\tau_i-m)_+\le a^{1+o(1)}$ and $t=o(a^2/L^2)$.

If the pair is not terminal, a failed interchange gives a new
counterexample at $(a-c,N-s)$ with tail $\nu\subseteq\beta$.
The restored first row is legal since $2U=o(a^2)$.
The source at a failed interchange is positive, so
$\ell(\nu)+1\le a-c$ by Pieri. Descend until
the pair is terminal. While the smaller order is at least half
its initial value $a_*$, a step reducing the order by $c$ costs
at least $ca_*/3$ boxes of the tail. This follows from the stop
bound, uniformly since the current tail never exceeds the initial
one. Thus the total decrease is at most $3U_{\rm initial}/a_*=o(a_*)$,
which also prevents a first crossing of half the original order.
The larger order never increases.

Keep the original $m$ as an auxiliary cutoff, even if the median changes. Containment preserves both bounds on the
transverse shape, and the final smaller order is asymptotic to $a_*$.
Pass to a subsequence. Hypothesis~\ref{hyp:packet} leaves only
$U\gtrsim a^2/L^2$ and $t\gtrsim a$ in the final variables.
Since $t=o(a^2/L^2)$, we have $q\gtrsim a^2/L^2$,
$t=o(q)$ and $m=o(q/a)$. Hypothesis~\ref{hyp:exchange} and
\eqref{eq:telescope} contradict $T<S$ at the final pair.
\end{proof}

\subsection{Combining the ranges}
\begin{mainthm}[Conditional uniform comparison]\label{main}
Hypotheses~\ref{hyp:ratio}--\ref{hyp:packet} imply \eqref{eq:uniform}.
\end{mainthm}
\begin{proof}
Suppose to the contrary that $S>T$ along a sequence with $a\to\infty$. Necessarily $g>0$.
Apply Lemma~\ref{lem:median}. The constants in the resulting bounds
are fixed throughout the proof.
Corollary~\ref{unconditional-range} gives $\mu<2a^{1-10^{-6}}$.
Write $m_*=\lambda_{\lceil a/2\rceil}$.
For even $a$ each of the $a/2$ opposite differences is at least
$m_*-\mu$, whence $m_*-\mu\le a(e^{2J_a/a}-1)=O(L)$.
For odd $a$ the two parts coincide. Thus $m_*=o(a/L^2)$.

Pass to a subsequence on which every $\lambda_i/a^2$ has a limit.
There are boundedly many opposite differences above $a^{3/2}$ since
each costs at least $L/2$ in $J_a$. The others sum to $O(a^{3/2}L)$
by the chord bound. The rows in the lower half have total $o(a^2)$.
Consequently a fixed number $k\ge1$ of rows have positive limiting
ratios and the others have total $o(a^2)$.
For $k=1$ apply Proposition~\ref{prop:lone}. For $k\ge2$ pass again
to a subsequence on which $g/L$ tends to infinity or stays bounded.
The second case of Hypothesis~\ref{hyp:log} rules out the former. In the latter case
$g\mu=o(a)$, so the first case of Hypothesis~\ref{hyp:log} applies.
Every possibility leads to a contradiction.

\end{proof}

\topic{The logarithmic gap}
A useful intermediate assertion is
\begin{equation}\label{log:result}
  \exists\,C_*>0\quad \forall\,a\ge1,\quad
  b\ge a+C_*\log a\quad\Longrightarrow\quad T\ge S
             \quad(\lambda\vdash ab).
\end{equation}
This is a statement about one absolute constant, with no claim that
every positive $C_*$ will do. It is worth isolating the part of the
argument needed to obtain it.

\begin{corollary}[Logarithmic gap, conditional]\label{cor:log}
Assume Hypotheses~\ref{hyp:ratio} and~\ref{hyp:spread}.
For \eqref{log:result} it suffices to prove
the second case of Hypothesis~\ref{hyp:log} and the conclusion of
Proposition~\ref{prop:lone} on sequences with $g/L\to\infty$.
\end{corollary}
\begin{proof}
If \eqref{log:result} fails, choose failures with arbitrarily
large $g/\log a$ and $a\ge2$. Then $a\to\infty$ by Brion's
theorem \cite{Brion}, since each fixed $a$ admits only finitely
many failures.
Lemma~\ref{lem:median} gives $J_a=O(L)$ and $g\mu=O(aL)$.
Corollary~\ref{unconditional-range} leaves $\mu<2a^{1-10^{-6}}$. The subsequence argument above gives a
nonempty finite set of rows with positive limiting area. For one
such row use the assumed conclusion of Proposition~\ref{prop:lone}
and for at least two use Hypothesis~\ref{hyp:log}. This excludes
the sequence. The case $a=1$ is equality.
\end{proof}

The small gaps encountered \emph{inside} the descent of
Section~\ref{sec:lone} still have to be treated when proving the
one-row assertion. In contrast, no bounded-gap estimate for
several quadratic rows is needed in this corollary.

\section{Outer multiplicities}\label{sec:outer}
Assume $a<b$ and $\ell(\lambda)\le a$. At $n=a,b$ write
\[
 M_n(\rho)=[s_\lambda]s_\rho[h_{ab/n}],\quad
 f^\rho=\dim[\rho],\quad
 R_n(\rho)=\frac{n!M_n(\rho)}{f^\rho K_n}
 \qquad(\rho\vdash n),
\]
where $[\rho]$ is the Specht module. Thus $M_n(\rho)$ counts
copies of $[\rho]$ in the balanced weight space, and the Plancherel
average of $R_n$ is one, since $\sum_{\rho\vdash n}f^\rho M_n(\rho)=K_n$. Is every outer type present? Does the
smallest normalized multiplicity $M_b(\rho)/f^\rho$ dominate the
largest at $a$? The questions differ even when both balanced
weight spaces contain a copy of their regular representation.

\subsection{A boundary where the rule changes}
At $b=a+1$ subtract the width $b$ and write
$\lambda=(b^a)+(\alpha,0,-\beta_{\rm rev})$ with
$|\alpha|=|\beta|=E$. The middle block may be empty. Put
$\widetilde M_n(\rho)=M_n(\rho)$ for even $b$ and
$\widetilde M_n(\rho)=M_n(\rho^\top)$ for odd $b$ to absorb the
determinant twist. Thus an adjusted row represents the ordinary
symmetric power only at even $b$. Let $[n;\tau]=(n-t,\tau)$
for $\tau\vdash t$, when this is a partition.

\begin{proposition}
At rank $a$ the adjusted multiplicity vanishes for $t>E$ and
at rank $b$ it vanishes for $t>2E$. At the respective boundaries
one has
\[
 \widetilde M_a([a;\tau])=g_{\alpha,\beta,\tau}\quad(t=E),
 \qquad
 \widetilde M_b([b;\tau])=c^\tau_{\alpha,\beta}\quad(t=2E),
\]
where $g_{\alpha,\beta,\tau}$ is the Kronecker coefficient and
$c^\tau_{\alpha,\beta}$ the Littlewood--Richardson coefficient.
\end{proposition}
\begin{proof}
Use upper and lower alphabets $X,Y$ as in Section~\ref{split}.
At the source a slot contributes a unit letter or
$\Sym^i X\otimes\Sym^i Y$, $i>0$. At the target separate the
letter $z$ in the new lower direction. A slot contributes
$\Sym^i X\otimes\Sym^j Y$ with $0\le j\le i+1$ and additional
power $z^{1+i-j}$. To extract the first lower row of length $b$
insert $\prod_{y\in Y}(1-y/z)$ and take degree $b$ in $z$.
Indeed $\beta_1\le b$. In the Weyl numerator for a lower type
$\nu$, a term in column $j>1$ of the $z$-row can contribute
only if $\nu_j=b+j-1$. Its remaining first part is then
$\nu_1+1>b$, so it cannot contribute to $s_\beta[Y]$.
The incidence factors from Section~\ref{split} have constant term
one and otherwise positive degree in $X,Y$. Equal degrees in
$X,Y$ force the required degree in $z$ even with these corrections,
so we may put $z=1$. Each alphabet of slots has one unit letter.

On removing that letter from $s_{[n;\tau]}$, the branching rule
leaves shapes $\xi$ with $\xi/\tau$ horizontal and $\xi_1\le n-t$.
There are at least $t$ boxes to fill at a total cost $2E$.
The minimum degree for a nonunit letter is two on the first side
and one on the second. At equality only $\xi=\tau$ contributes,
all corrections have degree zero, and the two terms are
$s_\tau[XY]$ and $s_\tau[X+Y]$. Extract $s_\alpha[X]s_\beta[Y]$.
\end{proof}

The same-tail comparison can fail. At $(a,b)=(3,4)$,
$\lambda=(8,4)$ and $\tau=(1)$ the adjusted multiplicities
are two and one. Indeed the two-row multiplicity at depth four
is the difference of the weight counts at four and three.
Branching gives $s_{(n-1,1)}=h_{n-1}h_1-h_n$.
At either rank the difference for $h_n$ is one.
For $h_{n-1}h_1$ it counts partitions of four in the
$(n-1)$ by $ab/n$ rectangle, less the partitions of
$4-ab/n-1$ there. These counts give $3-0$ and $3-1$.

\subsection{Two conditional comparisons}
Suppose for $a<b\le B_0a$ and $J_n\ge D\log n$ that a permutation
of support $l\ge2$ at a constant weight has absolute trace at most
$K_ne^{-clJ_n}$, and that $K_{n+1}\ge K_ne^{cJ_n}$ for $n<b$.
These quantitative hypotheses are stronger than
Hypothesis~\ref{hyp:spread}. Then for sufficiently large $a$ and
$J_a\ge D'\log a$,
\[
 \min_{\rho\vdash b} M_b(\rho)/f^\rho
 \ge e^{c' gJ_a}\max_{\sigma\vdash a}M_a(\sigma)/f^\sigma>0 .
\]
Indeed $J_n\ge J_a/B_0$. In character inversion each normalized
character has modulus at most one, and at most $n^l$ permutations
have support $l$. Thus $R_n=1+O(n^{-10})$ uniformly at both
ends for large $D'$. The product of the growth estimates pays
the factorial ratio and leaves the indicated gain for some $c'>0$.

This argument controls a large set of diagrams. In fact, for fixed
$D>0$ and $a\le b\le B_0a$,
\[
 \log\#\{\lambda\vdash ab:\ell(\lambda)\le a,\ J_a\le D\log a\}
  =(2\pi/\sqrt3+o(1))\sqrt{Da\log a}.
\]
Indeed set aside the $O_D(L^2)$ pairs of spread above $a/L$, recording them at logarithmic cost $O_D(L^3)$. The remaining paired deviations from the median give two partitions of combined size at most $(1+o(1))DaL$. The Hardy--Ramanujan formula \cite{HR} gives the upper bound, maximized at equal masses. Placing two partitions of $\lfloor DaL/2\rfloor$ in opposing corners at the rectangular center gives the lower bound. Restricting each to a square of side $\lfloor a/3\rfloor$ loses a vanishing fraction by the same formula.

At unequal inner degrees the relevant group is the stabilizer
of the content $\gamma$. Here $\gamma$ has $n$ nonnegative
integer entries of sum $|\lambda|$, and
$K_\gamma=\dim(\mathbf S_\lambda\C^n)_\gamma$. Put $m_j=\#\{i:\gamma_i=j\}$.
If the trace bound above holds with the weight dimension
$K_\gamma$ in place of $K_n$ for permutations preserving $\gamma$,
the same argument gives
\[
 [s_\lambda]\prod_j s_{\rho_j}[h_j]
 =(1+O(e^{-c'J_n}))K_\gamma\prod_j\frac{f^{\rho_j}}{m_j!},
             \qquad \rho_j\vdash m_j .
\]
Here we require $J_n\ge D_C\log n$ with $cD_C>1$ so that
the factor $n^l$ is absorbed by the trace bound.
A proposed range has $|\lambda|\le Cn^2$, $J_n\ge D_C\log n$
and $\max\gamma_i-\min\gamma_i\le\delta\sqrt{J_n}$ for small
fixed $\delta$. Consider two such contents, with the equal-degree classes
of the second strictly refining those of the first and the sum
in each old class preserved. For arbitrary outer labels the
predicted gain after division by the product of their Specht
dimensions is at least the square root of the ratio of the old
and new stabilizer orders. This also
requires a local continuity bound for $K_\gamma$. A range given
by a small multiple of the standard deviation instead of
$\delta\sqrt{J_n}$ needs a stronger trace estimate.

\topic{A limitation at twice the logarithm}
Even at adjacency, $J_a\ge D\log a$ cannot force every target
type to occur if $D<2$. Put $b=a+1$, $\Delta=a-2$ and
\[ \lambda=(3+\alpha_1,3+\alpha_2,3^{a-2}),\qquad
   |\alpha|=a\Delta,\qquad
   d=\binom{\Delta}{2}+3 .\]
For $\alpha_2=d-1$ both ordinary multiplicities vanish.
For $\alpha_2=d$ they are zero and one. In both cases
$J_a=2\log a-2\log2+o(1)$ since
$\alpha_i\sim a^2/2$. The choices are legal for large $a$,
as $a\Delta-2d=3(\Delta-2)$.

Indeed remove the determinant of degree three. This changes the
ordinary outer row into a column. For $X=\C^2$ we must find the
multiplicities of $\alpha$ in
\[
 \bigwedge^a\Sym^\Delta X,\qquad
 (\det X)^{\binom{\Delta}{2}}\otimes
          \bigwedge^3\Sym^\Delta X .
\]
The first space is zero by dimension. At the second rank the
available upper letters with lower degree $j$ form
$\Sym^{\Delta-1+j}X$. Total lower degree three forces all
$\Delta$ letters of degree zero and exactly three distinct letters
of degree one. The former contribute the displayed determinant.
An incidence relation would need a wedge of lower degree two,
which is impossible. The smallest second weight in the triple
wedge is $0+1+2=3$, achieved once, giving both assertions.

\topic{Changes of content}
For a weight drawn with probability proportional to multiplicity,
put $q=|\lambda|/n$. The common coordinate variance is
\[
 \sigma^2=
 \frac{\sum_i(\lambda_i-q)^2+\sum_{i<j}(\lambda_i-\lambda_j)}
      {n(n+1)} .
\]
Indeed the centered quadratic Casimir has the numerator as its
eigenvalue. The diagonal contribution to its normalized trace is
$n\sigma^2$. Conjugating $E_{ii}-E_{jj}$ to $E_{ij}+E_{ji}$
shows that each off-diagonal term contributes $n\sigma^2/(n-1)$,
since the sum of the coordinates is fixed.
Suppose $n\ge2$. For some sufficiently small absolute
$\epsilon>0$ and all sufficiently large $\sigma$, consider fixing
any number of coordinates to prescribed integers,
leaving at least two free, with each prescribed value and the
remaining mean within $\epsilon\sigma$ of $q$.
A proposed local estimate gives positive probability to this
event and conditional variance comparable to $\sigma^2$ on
each free coordinate. The corresponding proposed multiplicity
bound for content $\gamma$ wholly inside the same window and
any other content $\gamma'$ differing at $h$ entries is
$0<K_\gamma$ and $K_{\gamma'}\le C^hK_\gamma$. One needs
local probability estimates uniform in the number of fixed entries.

\topic{How large is the first row?}
Suppose a normalized character $\varphi$ of $\mathfrak S_n$
satisfies $|\varphi(\pi)|\le p^{|\operatorname{supp}\pi|}$
for $0\le p\le1$. Draw $\rho$ from the mixture of normalized
irreducible characters defining $\varphi$. For either
$L_*=\rho_1$ or $L_*=\ell(\rho)$ one has
\[
             \E(1+t)^{L_*}\le e^{npt+2\sqrt{nt}}\quad(t\ge0).
\]
For the first row, the relative dimension of
$\mathfrak S_m$-invariants in $[\rho]$ is the chance that the
first $m$ entries of a uniform standard tableau lie in that row.
This probability is at least $\binom{L_*}m/\binom nm$.
Indeed fix the standardized tableau below the row.
The allowable sets of first-row entries are closed under moving
entries earlier in componentwise order. A uniform $L_*$-subset
conditioned to contain $[m]$ can be sampled by inserting the
missing elements of $[m]$ and deleting equally many uniformly
chosen elements outside it. This moves entries earlier, proving
the claim by conditioning on the allowable sets. For $m>L_*$
the bound is immediate. Averaging the projector therefore gives
\[
 \E\binom{L_*}m
 \le\frac{\binom nm}{m!}\sum_{\pi\in\mathfrak S_m}p^{|\operatorname{supp}\pi|}
 \le\binom nm\sum_{i=0}^m p^{m-i}/i! .
\]
Summing against $t^m$ gives at most $e^{npt}\sum_i(nt)^i/(i!)^2$.
The last sum is at most
$(\sum_i(\sqrt{nt})^i/i!)^2=e^{2\sqrt{nt}}$.
The sign twist gives the column assertion.

For $p\sqrt n\to q<\infty$ the proposed sharp upper bound
in probability on $L_*/\sqrt n$ is $2+o(1)$ for $q\le1$
and $q+q^{-1}+o(1)$ otherwise. The predicted lower bound
is $2-o(1)$ for bounded $p\sqrt n$. These refinements need
exponential moment estimates and a count of products of
transpositions with a common center.
For $np^2<1$ orthogonality already bounds the chi-squared distance
to Plancherel measure by
$\sum_{\pi\ne1}|\varphi(\pi)|^2\le(np^2)^2/(1-np^2)$.
Thus total variation tends to zero as soon as $p\sqrt n\to0$.

\subsection{Preliminary extensions}
Here we give the proposed asymptotics and the points where the
proofs are incomplete. None of these estimates is used above.

\topic{Occurrence and comparison}
For fixed $g>0$ count diagrams of $ab$ with $\ell(\lambda)\le a$.
Let $N_g$ count those missing a target type and $P_g$ those
failing the normalized comparison between the two ranks.
The predicted scales are
\[
         \log N_g=\Theta_g(\sqrt a),\qquad
         \log P_g=\Theta_g(\sqrt{a\log a}).
\]
The second order is expected even on restricting to diagrams
containing a regular copy at both ranks. The proposed upper bounds
for bounded ratios are $\exp(O(\sqrt a))$ exceptions to regular
containment at either rank and $\exp(O(\sqrt{a\log a}))$ to the
comparison. The latter follows from the preceding conditional
argument. The former requires interpolation on permutation orbits
at small spread. For fixed $g$ the lower bound below is unconditional.
The proposed upper bound requires stronger interpolation estimates.
\[
  2\pi\sqrt{2/3}\le\liminf\frac{\log N_g}{\sqrt a}
       \le\limsup\frac{\log N_g}{\sqrt a}\le2\pi\sqrt2.
\]
To prove the lower bound, take $E=b-\lceil b^{3/4}\rceil$.
Choose both deviations $\alpha,\beta$ of size $E$ from the rectangle
$(b^a)$ inside squares of side $\lfloor b^{2/3}\rfloor$. Their
lengths $r,s$ satisfy $r+s\le a$ for large $a$. Subtract $b$
from each of the $b$ padded parts. The upper type is $\alpha$,
the lower type $(b^g,\beta)$ and the charge at each slot is $g$.
The alternating type after this determinant twist requires $b$
distinct monomials, even before imposing the harmonic equations.
Indeed a transposition of two equal monomials kills their alternation.

If the degrees in the $\alpha$ and $\beta$ rows at a slot are
$p,q$, the $g$ rectangular rows have total degree $g+p-q$.
Put $h_i=\dim\Sym^i\C^g$. Only $h_g$ monomials have $p+q=0$,
and at most $rh_{g+1}+sh_{g-1}$ have $p+q=1$. Summing their
costs would give $2E\ge2b-O_g(b^{2/3})$, a contradiction.
Hence this type is absent. As in the preceding partition count,
the two choices give $\exp((2\pi\sqrt{2/3}+o(1))\sqrt b)$
distinct diagrams.

For $1\le g=o(\log a)$ the proposed lower bound for $\log P_g$
is $(2\pi/\sqrt3-o(1))\sqrt{a\log a}$.

\topic{Fixed ranks}
Use the adjusted labels at adjacency as above. For $t\le E$ and
$u=\tau_1$ a proposed sufficient condition for
$\widetilde M_b([b;\tau])\ge\widetilde M_a([a;\tau])$ is
$E-t\ge6(2E+u-b)_+$. Beyond stable width the outstanding step
is to replace the lost horizontal strips disjointly.
For the empty tail set $u=0$. In this case the stronger proposal
is $\widetilde M_b((b))\ge2\widetilde M_a((a))$ for $E\ge3$ and $b\ge11E/6$.
For deviations of fixed positive lengths $r,s$ whose parts divided
by $E$ have positive limits as $E\to\infty$, put $D=r+s$.
The predicted orders of the logarithms of the adjusted row
multiplicities are $E^{(D-1)/D}$ and $E^{D/(D+1)}$ respectively.
The extra lower coordinate changes the dimension of the cone of
equal-degree monomials from $D-1$ to $D$. Deriving the leading
constant still requires two steps. One must realize the limiting
moments at finite width in the incidence quotient, and show that
the optimization reduces to a single tensor in
$\C^r\otimes\Sym^2\C^s$.

More precisely, for positive definite $P,Q$ of sizes $r,h$
with equal trace and eigenvalue lists $u,v$, put $d=r+h-1$ and
\[
 \mathcal F_{r,h}(P,Q)=
 \inf_{\lambda_i+\mu_j>0}
 \left(\lambda\cdot u+\mu\cdot v+
 \zeta(d+1)\int_{|I|=|J|,\ I,J\ge0}
 e^{-\lambda\cdot I-\mu\cdot J}\,dI\,dJ'\right).
\]
The integration variables are real and $J'$ omits the last
coordinate of $J$. Set $\mathcal F=0$ at singular semidefinite
pairs. Write $A,B$ for the diagonal matrices of the limiting
proportions in $\alpha,\beta$. For
$v_1\in\C^r\otimes\Sym^2\C^s$ write $M_X,M_Y$ for its
partial moments. Thus $\tr(HM_X)=\langle v_1,(H\otimes1)v_1\rangle$
for Hermitian $H$, and $M_Y$ counts the action on both
symmetric factors. Put $t=\|v_1\|^2$. The proposed constants are
\begin{align*}
 E^{-(D-1)/D}\log\widetilde M_a((a))
    &\longrightarrow \mathcal F_{r,s}(A,B),\\
 E^{-D/(D+1)}\log\widetilde M_b((b))
    &\longrightarrow
     \max_{v_1}\mathcal F_{r,s+1}(A-M_X,t\oplus(B-M_Y)),
\end{align*}
subject to $t\le B_{11}$ and positive semidefinite residuals.
For odd $b$ the ordinary multiplicities eventually vanish in
this regime. Indeed each exterior power requires distinct
letters. Since $E\le sb$ a linear number of them would have
bounded upper degree, but the dimensions are fixed.

\topic{Spectral separation and long rows}
For eigenvalues $z_i$ of a unitary matrix $W$ and
$F(t)=\sum_{i\le n/2}\log(1+t(\lambda_i-\lambda_{n+1-i})/n)$,
a proposed estimate at large rank is
\[
 \frac{|s_\lambda(W)|}{s_\lambda(1^n)}
 \le \exp\left(-\frac c n\sum_{j<l}F(|z_j-z_l|^2)\right).
\]
This would give exponential decay in $dJ_n$ when $d$ eigenvalues
are separated by a fixed distance from a positive fraction of
the spectrum. Passing to prescribed weights still requires a
bound on the largest weight probability and uniform Fourier
estimates on the other letters.

For a fixed number $k\ge3$ of leading rows of length at least
$\epsilon a^2$, with $\lambda_{k+1}=o(a^2)$ and $b\le B_0a$,
the prediction at $n=a,b$ is $R_n(\rho)=1+o(1)$ uniformly for
$k\ge4$. For the rest of this calculation take $k=3$.
Transpositions can now contribute to the main term. Write
$d=n-k$, $\nu=\lambda_{>k}$ padded to $d$ parts,
$m=\nu_{\lfloor d/2\rfloor+1}$, $r_i=|\nu_i-m|$ and let $h_j$
run through the column heights of both partitions of deviations
from $m$. The proposed correction is
\[
 R_n(\rho)=\exp(C_n\theta_\rho\Psi/2)+o(1),\qquad
 \Psi=(-1)^m\prod_j(1-2h_j/d)e^{2h_j/d}
                     \prod_i(1+2r_i/d)^{-1}.
\]
Here $\theta_\rho$ is the normalized transposition character.
For $l=ab/n-\lfloor|\nu|/d\rfloor$ and $H=(\lambda_1,\ldots,\lambda_k)$,
choose $p$ to minimize
$n\log h_l(e^{p/n})-(H+\varrho)\cdot p/n$
on $\sum p_i=0$, with $\varrho_i=(k+1)/2-i$.
Then $C_n=n^2h_l(e^{2p/n})/h_l(e^{p/n})^2$.
With repeated long rows cancellation must be checked separately
at each permutation before summing absolute errors.

\topic{A related transposition estimate}
For $\theta,\psi\vdash 2n$ put $V_\theta=[\theta]^{(\mathfrak S_2)^n}$
with $\mathfrak S_n$ permuting the pairs. Write $c_\xi$ for the
normalized transposition character at shape $\xi$. If the widths
and heights of both shapes are at most $n^{.50001}$, the proposed
relative estimate for $\rho\vdash n$ is
\[
 \frac{n!\operatorname{mult}_\rho(V_\theta\otimes V_\psi)}
      {f^\rho\dim V_\theta\dim V_\psi}
 =\exp\!\left(2n^2 c_\theta^2 c_\psi^2 c_\rho+o(1)\right).
\]
The point is the error in the exponent even when the exponent
grows. The missing step is uniform control of centered moments
and of long cycles.

\topic{Thin deviations}
Consider the rational Schur module at rank $n$ with upper label
$\alpha$ and lower label $(n^g,\beta)$, at weight $(-g)^n$.
Suppose $\alpha,\beta$ have common size $E$ and both height and
width at most $n^{1-\delta}$, $0<\delta<1/2$, $0\le g\le C\log n$.
Use $R(\rho)$ for the same regular ratio at this weight.
For $A_\delta n\le E\le Cn\log n$ the proposed minimum is at
least $\exp(-O_{\delta,C}(n\log\log n))$ for sufficiently large
$A_\delta$. If $2E/(n\log n)\to c>0$ and $g/\log n\to\tau$, the
proposed maximum satisfies
\[
 \frac{\log\max_\rho R(\rho)}{n\log n}
 \longrightarrow \sup_{0\le x<1}
 \{(1-\tau\log4)x+c\log(1-x)\}.
\]
For $g=0$ this is $1-c+c\log c$ when $c<1$, and zero otherwise.
Between ranks $a,b$ at fixed positive gap the proposed transition
from failure to success of the normalized comparison occurs near
\[
 E/a=\tfrac12\log a-\tfrac12\sqrt{2g\log4}\sqrt{\log a}
                    +O_g(\log\log a).
\]
The last prediction needs stronger errors in both extrema,
including estimates uniform in the number of occupied positions.

The proposed transposition estimate would allow
$E\ge(2+\epsilon)n$ in the minimum bound when the widths and
heights are at most $n^{.500002}$, provided the reconstruction
from the remaining positions retains the full factor $4^{gn}$
in the dimension estimate.

At $g=0,1$ a related occurrence criterion is suggested for
$(1+\epsilon)n\le E\le Cn\log n$. Take
$M=\lceil n^{1-\delta/30000}\rceil$ and restrict $[\rho]$ to
$\mathfrak S_{n-M}$. If a constituent $[\xi]$ of dimension at
least $n^{-M} f^\rho$ has tail $\nu=(\xi_2,\xi_3,\ldots)$ and
some $\gamma\subseteq\alpha$, $\omega\subseteq\beta$ satisfy
$g_{\gamma,\omega,\nu}>0$, we expect $[\rho]$ to occur.
Completing the prescribed type requires a character estimate
conditioned on the remaining letters, including large supports.
One positive coefficient would suffice for occurrence. A lower
bound on the multiplicity needs additional control of the
Plancherel mass of the contributing pairs.

\section{Concluding remarks}

How large can the gain in Theorem~\ref{new} be made uniformly?
A family with one source copy puts a constraint on any proposed
improvement of Corollary~\ref{cor:gain}.

Take $b=a+1$ and $\lambda=(ab-(a-1)w,w^{a-1})$, with $w$ even
and $2a^{1-10^{-6}}\le w\le a$. Then $\mu=w$ and
$J_a=\log(1+b-w)\le\log a$, so \eqref{eq:central} holds with
$B=C=1$ for large $a$. The source has just one upper row. The charge
forces degree $b-w$ at each position and the determinant twist
is trivial, so $S=1$. For odd $w$ the sign twist would instead give $S=0$.
At the target there is one row in each
alphabet. The degrees in each column are $(j+a-w,j)$ with the $j$'s
summing to $w$. Before imposing the incidence equation, the orbits
are indexed by partitions of $w$ since $b>w$. Multiplication by
the invariant equation is injective and removes the corresponding
count at $w-1$. Thus $T$ counts the partitions of $w$ without ones.

In fact $\log T\sim\pi\sqrt{2w/3}$. Write $p_{\ge2}(w)$ for
the count without ones. It is nondecreasing from $w=2$ onwards,
by increasing the largest part. Sorting unrestricted partitions
by their number of ones gives
\[
 p_{\ge2}(w)\le p(w)=\sum_{j=0}^w p_{\ge2}(j)
                 \le(w+1)p_{\ge2}(w).
\]
The Hardy--Ramanujan formula \cite{HR} now gives the assertion.

In the range of Theorem~\ref{new}, with $S>0$, is
$\log(T/S)\ge c_{B,C}\sqrt\mu$ valid for some $c_{B,C}>0$?
This family shows why the median appears in the question.
It gives an upper constraint on a uniform gain, but provides
no lower bound when both multiplicities grow.

\topic{A dimension bound without a trace hypothesis}
At bounded ratio the proof of Lemma~\ref{lem:median} suggests a
more specific question. For each $B_0>1$, can one prove, without Hypothesis~\ref{hyp:spread}, that there
exist $C,K>0$ depending only on $B_0$ such
that, for all large $a$, $a<b$, $\lambda\vdash ab$ and $\ell(\lambda)\le a$,
\[
 b\le B_0a,\qquad g\mu\ge K a\log a
 \qquad\Longrightarrow\qquad M_b\ge D_b\exp(-C a\log a)?
\]
The Weyl product in that lemma gives
$\log(D_b/D_a)\ge g\mu/(12B_0)$ for $a$ large.
Increasing $K$ beyond $12B_0 C$ with $C$ fixed would therefore give strict comparison
in this range. A direct dimension argument would avoid the need for
individual trace estimates in this part of the proof.

When $\lambda_2\ge\delta a^2$ there is an alternative route to a
bound on $g\mu$ for counterexamples. Theorem~1 of the research draft
\cite{Thin}, if assumed, gives
$\sum_{i=3}^b|\lambda_i-c|=O_\delta(a)$ for some $c\ge0$.
The $g$ padded zeros cost $gc$, and the rows up to the median cost
at least $(\lfloor a/2\rfloor-2)(\mu-c)_+$. This forces
$g\mu=O_{\delta,B_0}(a)$, but gives no comparable lower bound
on the fraction of the ambient dimension occupied by the invariants.

\par\smallskip\noindent\textbf{Which comparison is sensitive to the outer shape?}\ 
For ordinary multiplicities a single outer type is prescribed at
each rank. If instead we ask that every normalized multiplicity
at the larger rank be at least every one at the smaller rank, the
estimates proposed in Section~\ref{sec:outer} predict a larger
exceptional set. For fixed positive gap,
does the number of $\lambda\vdash ab$ with $\ell(\lambda)\le a$ and
\[
 \min_{\rho\vdash b}\frac{M_b(\rho)}{f^\rho}
   <\max_{\sigma\vdash a}\frac{M_a(\sigma)}{f^\sigma}
\]
have logarithm asymptotic to a constant times $\sqrt{a\log a}$?
Here $M_n(\rho)$ is the multiplicity with outer label $\rho$
and $f^\rho$ is the dimension of its Specht module.
The proposed lower bound uses two nearly independent deviation diagrams.
An upper bound with the same constant would have to account for
their common columns as well as their areas.

\section*{AI statement}
AI models assisted with the proofs, calculations, writing and review
(OpenAI GPT-6.3 Astra in Codex, Anthropic Claude Fable 5.2,
and Google Gemini Carbon).
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\appendix
\section{Simultaneous estimates for the small maximum}\label{expansion}

The estimates here concern projections on the same tensor, before any
independent bounds on its two sides. In the list argument $\theta$
denotes the exponent $\vartheta$ of Section~\ref{narrow}. All other
parameters are specified locally.

We prove the estimates used in \eqref{nmain}--\eqref{nlarge} in the following order.
\begin{enumerate}
\item Move the list operations on the original isometry, including residual-energy indices, before imposing angular cuts. The exact scalar below and the matrix beta integral apply to full cells. For partial cells freeze the singular weights and the two tested frames of the same unitary.
\item Retain the old failure shells on the two inputs, using the original isometries for both occupancy prices. In particular the exchange cap of the sharp price uses the extended bound below. This argument does not require an independent distribution for any singular vector inside a cluster.
\item Fixing the two marker placements, apply the list calculation to the two sides separately. Keep input and output projections on that same side. The inclusion--exclusion terms do not have to satisfy output visibility individually. Use the open-index norm and the last position calculation on the actual resulting vectors with their recorded flag counts. Then apply Section~\ref{narrow}'s position, shell and cell sums on the two disks before inverting the polynomial.
\end{enumerate}

\subsection{Exchange-window bound with a long prescribed list}\label{exp:condition}

We need a bound uniform in the prescribed list of previously tested positions.
We give the conditioning explicitly since its length can exceed the number
of directions.

\subsubsection{The assertion, including the conditioning}

Take $C\ge1$, $0<\delta<10^{-8}$, $0<\tau\le\delta/2$ and $0<\beta<\tau^2/100$. All estimates hold for sufficiently large $a$ for these fixed constants. Use $a$ ordinary polynomial positions with Fischer inner product, each of total degree at most $a^{2\beta}$, possibly with other spectator coordinates and orthogonal sums of degrees. The rank here is $2\le n\le a^{\tau^2}$, the first two directions are $x,y$, and

\[
|\gamma|\le Ca\log a,\qquad |\gamma_1-a|\le3a^{1-.9\tau}.
\]

In an equivariant isometric embedding $G$ of type $\gamma$, let $\chi$ be a branch upon removing $x$, at $x$-degree $\mu=\gamma_1-D$, $0\le D\le a^{300\delta}$. Test at most $R\le a^{300\delta}$ positions of $x$-degree exceeding one. Write $P_R$ for this projection, $p$ for the squared norm of $P_RG$ on a unit vector of the branch, and

\[
H=D_\chi(n-1)^{-1/2}\sum_i P_R G z_i\otimes\overline{z_i}
\]

for an orthonormal weight basis of that branch. Here $D_\lambda(r)=\dim S_\lambda\mathbb C^r$. For $\nu=\gamma_1-D'$ with $0\le D'\le a^{1000\delta}$ restrict both factors to $y$-degree $\nu$ (use the underlying degree on the conjugate factor). Further restrict the physical factor to at most $S\le a^{2000\delta}$ positions with two-plane degree at least three. The squared norm on this sector is at most

\[
p\, a^{20(C+1)} 8^S n^{5D'} (n-2)!\,a^{-(n-2)} .         \tag{A.1.E}
\]

This includes a sector with \emph{exactly} $S$ such positions.

Resolve $P_R G|_\chi$ into orthogonal maps by the exact vector of $x$-occupations. Each projection commutes with $U(n-1)$, hence each map is a scalar times an isometry by irreducibility. The sum of squared scalars is $p$. Conditional on this vector, the known list $\mathcal H$ of positions with $x$-occupation different from one has size

\[
|\mathcal H|\le a-\mu+(1+a^{2\beta})R\le a^{1-.85\tau}.
\]

Outside it, $y$-occupation above one forces two-plane degree at least three. Thus it suffices to test at most $S$ such $y$-highs \emph{outside} this fixed list, with no enumeration of its identities. The test is an enlargement inside a squared norm. Orthogonality of the conjugate basis makes the desired bound the normalized trace bound on each isometry of type $\chi$. We prove this uniformly for every $\mathcal H$ of the displayed size.

\subsubsection{Angular estimate for one tested direction}

Consider an invariant finite-dimensional subspace $F$ under a unitary group on $k$ of the remaining directions, containing $y$ among these directions. Suppose every two-plane in them has total degree at least $1.49a$ on $F$, meaning support on just those eigenvalues of its total number operator. For each unit direction $z$ in this group let $P_z$ project onto degree exactly $\nu$ there and at most $S$ high positions there outside $\mathcal H$. We claim

\[
\frac{\operatorname{tr}_F P_y}{\dim F}
 \le 4^S 1600^{k-1}(k-1)!\,a^{-(k-1)}.                       \tag{A.1.A}
\]

Here the trace is that of the compression. For $k=1$ use the trivial bound. For $k\ge2$ let $Q_z$ be the orthogonal projection onto $P_z F$. It acts as $P_z$ on $F$, since $f-P_z f$ is orthogonal to $P_z F$ for $f\in F$. It need not preserve $F$.

For two directions with squared sine $u\le1/2$, the required overlap bound is

\[
\|Q_z Q_{z'}\|\le 4^S e^{-au/100}.       \tag{A.1.B}
\]

The identical-direction case is immediate. Their ranges have the two-plane total lower bound, since the two tests separately commute with this total. Both tests in their respective bases preserve the individual plane degrees $d_i$ and the spectator coordinates. We bound inner products in each common sector, without needing individual sector projections to preserve $F$. The two bases differ by a tensor product of planar rotations of cosine $c=\sqrt{1-u}$, up to diagonal phases. The sector bounds will be uniform, so Cauchy sums the sectors without a factor. For either tested vector the number of vacancies is at most

\[
a-\nu+a^{2\beta}(|\mathcal H|+S).
\]

Consequently the number of positions outside normal occupation one, together with $\mathcal H$, is $O(a^{1-.84\tau})$ and their plane degree is $O(a^{1-.8\tau})$. These bounds are uniform on the actual monomial supports. They follow from $\nu=\gamma_1-D'$, the degree bound, $2000\delta<.001$ and $2\beta<\tau^2/50$.

\textbf{Small angles.} Take $0\le u\le a^{-\tau/2}$. On each position outside $\mathcal H$ let $P_0,P_1,P_+$ be its projections to occupations zero, one and above one along the reference direction in the chosen basis. In the degree-$d$ plane sector use

\[
B=P_0+P_1+\tfrac12P_+,\qquad T=B U B,
\]

where $U$ is the local rotation. On $\mathcal H$ take $B=I$. For $d=0$ the operator is identity. Else, for sufficiently large $a$,

\[
T^*T\le (1+d^2u^2)P_0+
             (1-(d-1)u/8)P_1+\tfrac7{16}P_+.                 \tag{A.1.C}
\]

Indeed, writing $f=f_0+f_1+f_+$,

\[
\|Tf\|^2=\|f\|^2-\tfrac34\|f_+\|^2-\tfrac34\|P_+UB f\|^2.
\]

Apply $\|v+w\|^2\ge\frac12\|v\|^2-\|w\|^2$ first to separate $f_+/2$ and then $f_0$. The last squared norm is at least

\[
\tfrac14\|P_+U f_1\|^2-\tfrac12\|P_+U f_0\|^2-\tfrac14\|f_+\|^2.
\]

The vacancy transition has squared norm at most $\binom d2 u^2$ by the binomial second factorial moment. For $d\ge2$ the amplitude from one to two is, up to sign,
$\sqrt{(d-1)u/2}\,c^{d-3}(2-du)$, by expanding the normalized monomial with one distinguished letter. Since $du\le a^{2\beta-\tau/2}=o(1)$, its square is at least $(d-1)u$. These estimates give (A.1.C), including $d=1$.

Factor the full rotation as

\[
\bigotimes_i U_i
   =\big(\bigotimes_i B_i^{-1}\big)
     \big(\bigotimes_i B_iU_iB_i\big)
     \big(\bigotimes_i B_i^{-1}\big).
\]

The outside factors have norm at most $2^S$ on their respective tested vectors and leave the supports unchanged. Take the tensor product of the positive inequalities (A.1.C) on the input. For each allowed monomial the normal positions outside $\mathcal H$ contribute

\[
\sum_{\rm normal}(d_i-1)\ge1.49a-o(a)-a\ge.48a.
\]

The positive logarithmic errors are at most $u^2\sum d_i^2\le u^2a^{1+4\beta}=o(au)$ uniformly. Thus the squared norm of the middle factor on the indicated support is at most $e^{-.05au}$ for large $a$. Taking square roots proves (A.1.B) in this range without counting any of the unknown locations.

\textbf{Other angles.} For $a^{-\tau/2}\le u\le1/2$, split each vector according to its list of abnormal positions. On each side the number of possible lists is at most $\exp(O(a^{1-.84\tau}\log a))$. On the common normal positions outside $\mathcal H$ the rotation compresses to the scalar

\[
c^{d-2}(1-du),\qquad d\ge1.
\]

Its absolute value is at most $e^{-u/2}$. This follows for $d=1$ from $c$, and for $d\ge2,du\le1$ from $1-du\le e^{-du}$. When $du>1$, use $(du-1)e^{-du/2+u}\le2/e\le e^{-u/2}$. On all other positions use contraction. There are $a-o(a)$ common normal positions, and $au\ge a^{1-\tau/2}$ dominates the logarithms of both list counts. Even the triangle inequality over both lists gives (A.1.B).

Average $Q_z$ over the complex projective cap where the sine to $y$ is at most $1/4$. Pairwise squared sines are at most $1/4$, by the norm distance of the rank-one projections. The cap has probability $16^{-(k-1)}$ since the squared sine has cumulative distribution $u^{k-1}$ under a uniform unit direction (normalize independent complex Gaussians). With normalized cap measure the norm of the average is bounded by the largest row integral of $\|Q_zQ_{z'}\|$. Indeed the synthesis operator $f\mapsto\int Q_z f(z)$ has this average as its product with its adjoint, and the reversed product has the displayed matrix kernel. Cauchy or the row and column bound gives the claim. Enlarge the row integral to the whole sphere and apply (A.1.B), obtaining

\[
16^{k-1} 4^S\int_0^1 e^{-au/100} d(u^{k-1})
 \le 4^S 1600^{k-1}(k-1)!\,a^{-(k-1)} .
\]

The compressed trace fraction is constant over the cap by invariance, and $Q_z$ acts as $P_z$ on $F$. This proves (A.1.A).

\subsubsection{The branch dimension factors}

Let $N=n-1$, $\alpha=\chi$, and fix one of the conditional isometries in \S A.1.1. We have $\alpha_1\le\gamma_1$, $|\alpha|\le Ca\log a$. If degree $\nu$ occurs, then $e=\alpha_1-\nu$ lies between $0$ and $D'$. Each child $\xi$ on $N-1$ directions at this degree satisfies $\xi_i\ge\alpha_{i+1}$, and has exactly $e$ added boxes over this tail. Thus there are at most $n^e$ possibilities. Rank $N=1$ needs only the trivial bound. Otherwise put

\[
k=\#\{i:\alpha_i\ge .75a\},\qquad 1\le k\le(4C/3)\log a .
\]

Choose the first $k$ coordinates to include $y$, which is taken first. Write $\xi=(\rho,\eta)$ with lengths $k-1,N-k$. On this branch the squared test is scalar because it commutes with the complementary unitary group. Denote the value by $p_\xi$. A highest vector of $\xi$ generates on the first $k-1$ complementary coordinates a copy of $\rho$, still highest of type $\eta$ on the last $N-k$ coordinates. Enlarge to the whole space $F$ of such last-block highest vectors inside the isometric image. It is $U(k)$ invariant, and

\[
\dim F\le n^{2e}D_{\alpha_{[1,k]}}(k).
\]

To see this, the top first-block degree gives the tensor of the two highest block types of $\alpha$. The loss in first-block degree is $e_0=|\eta|-|\alpha_{>k}|\le e$. Ordering the enveloping algebra with cross-block lowerings applied last shows that the space of this degree is covered by the top two types tensored with $e_0$ copies of $(\mathbb C^k)^*\otimes\mathbb C^{N-k}$. This follows directly by commuting within-block lowerings past the cross-block ones, whose commutators are again cross-block lowerings. On the last block the multiplicity is at most $n^{e_0}$ by iterated Pieri, and the first block grows in dimension by at most $n^{e_0}$. The minimum weight in any first-block direction is at least $\alpha_k-e_0$ by the same tensor bound. Thus the two-plane degree in \S A.1.2 is at least $1.5a-2e\ge1.49a$. Empty blocks are allowed with dimension one.

Now $p_\xi D_\rho(k-1)$ is bounded by the trace on $F$ in (A.1.A). Furthermore

\[
D_\xi(N-1)\le n^e D_{\alpha_{>1}}(N-1),\qquad
 D_{\alpha_{[2,k]}}(k-1)\le n^e D_\rho(k-1)
\]

by one-box tensoring with the standard representation or its dual. Consequently

\[
\frac{p_\xi D_\xi(N-1)}{D_\alpha(N)}
 \le 4^S 1600^{k-1} n^{4e}(k-1)!\,a^{-(k-1)}
               \prod_{d=k+1}^N\frac{d-1}{\alpha_1-\alpha_d+d-1}.
\]

The product is exactly the remaining Weyl ratio. Since $\alpha_d<.75a$ there and $\alpha_1\ge a-3a^{1-.9\tau}-D'$, its upper bound is

\[
\frac{(N-1)!}{(k-1)!}a^{-(N-k)}
 \exp\left(\frac5a\sum_{d>k}\alpha_d+o(1)\right).
\]

Indeed $N(3a^{1-.9\tau}+D')/a=o(1)$ and $-\log(1-t)\le5t$ on $[0,.76]$. Also $1600^k\le a^{10C}$. Summing over the at most $n^e$ children, then over the original exact $x$ lists with their squared scalar weights, proves (A.1.E). In particular no constant in the power of $a$ in front depends on $\tau$ or $\delta$.

The use of the plane-degree sector to define $S$ precedes this positive bound. In the subsequent exchange estimate $S$ is again an exact count. The simultaneous normal-position contraction at fixed $S$ can be applied to that sector because rotations preserve each two-plane degree. Nothing here assumes a $y$ test after rotation on a vector known only to pass the original $x$ test.

\subsection{Normalization and open paths}\label{exp:norm}

The scalar computed below belongs to the main term. It weights a sum
of coefficients that need not be constant on a weight space. We then
give the operator norm estimate with open indices.

\subsubsection{Exact scalar, with no fixed-rank condition}

Take a full cell. In the paired model and physical list, simultaneously change the ordinary fresh coordinates on one side by a monomial unitary. The input before extra covariant operations has the character $\det^A$ there. In fact a permutation acts on the $g$ new blocks by $\operatorname{sgn}^w$, an interchange of their $p$-letter exterior words gives $\operatorname{sgn}^p$, and a permutation of the $qg$ late operations gives $\operatorname{sgn}^q$. Thus the total exponent is congruent to $A=w-p-q$ modulo two. Each fresh letter has degree $a+h-q=A$. These scalar actions cancel against the conjugate model action. When there are extra operations their dual or defining indices must be transformed at the same time by equivariance. Similarly, arbitrary old unitaries preserve the paired tensor by the definition as the sum of an isometry paired with its conjugate basis. These are statements on the original pairing. They allow the removal of phases and the residual unitary before the support cuts.

Let $L=I-B^*B$ locally in this calculation, $H=-\log L$ and $f=2\sum_{i<j}|K_{ij}|^2$. Here $K$ is the skew-Hermitian zero-diagonal matrix in the matched coordinates. Work after the gauges. The old block of $U$ is $L^{1/2}$ and $\det U=1$ since $\operatorname{tr}K=0$ and the other factor is a product of determinant-one planar rotations in singular coordinates.

In the determinant-dual model the highest fresh weight means all slots of the dual Schur functor use old coordinates. Compression to that subspace applies the old block in the Schur functor. In a basis diagonalizing $H$, the complement of old weight $\mu$ has weight $(A-\mu_i)_i$ in the dual polynomial factor. The scalar from the model and its conjugation is real and positive,
\[
         \exp(-A\operatorname{tr}H/2+\mu\cdot\operatorname{diag}H/2).
\]
Every nonzero simplified activation, extra early operation or late replacement has left the old ordinary exponents alone, as shown by the highest equations on the uncut vector. For an ordinary-to-early operation the old component vanishes on the source before late operations. Moving it past a sparse-to-ordinary operation gives only a sparse-to-early substitution, which kills the source and graded-commutes with the remaining operations. Likewise the old component of a sparse activation commutes through all late actions and kills the source. These identities hold at the level of the full isometry by old unitary covariance. Thus on both physical sides the old weight is still $\mu$. Undoing the normalizers gives
\[
 \exp(-b f-b\operatorname{tr}H/2-3\mu\cdot\operatorname{diag}H/2).
\]
Multiply the two expressions. The sum of these products divided by $D_\gamma(m)$ is precisely the scalar integral in the angular estimate, with the normalized trace evaluated at $L$. Errors uniform at each old input can be integrated against the same positive weights. At $m=0$ all the traces and determinant factors have their empty-alphabet values. The small-angle estimates and the sum over cells are separate and use the chart volumes of Section~\ref{narrow}.

\subsubsection{The open sparse graph}

Fix all colors and a bijection on the remaining $h+p$ symbols of
each kind. The sparse alphabet has rank $k$ and type $\tau$ in the
stated window, with $N=|\tau|$. Sparse indices run from $1$ to $k$,
whereas particle labels run from $1$ to $N$. For one-particle maps
$A_j$ let $A_j^{(s)}$ act at particle $s$, put
$E(A)=\sum_s A^{(s)}$, and define
\[
 I_h(A_1,\ldots,A_h)=
   \sum_{s_1,\ldots,s_h\ {\rm distinct}}
       A_1^{(s_1)}\cdots A_h^{(s_h)}, \qquad I_0=I .
\]
Separate the terms where the last particle repeats an earlier one:
\[
 \begin{aligned}
 I_h(A_1,\ldots,A_h)
 &= I_{h-1}(A_1,\ldots,A_{h-1}) E(A_h)\\
 &\quad-\sum_{j<h} I_{h-1}(A_1,\ldots,A_jA_h,\ldots,A_{h-1}).
 \end{aligned}
\]
Multiplication in $A_jA_h$ has this order because actions at distinct
particles commute. The sum over injective particle labels is thus a
sum of at most $h!$ signed products of total units and preserves the
type before any operator norm is taken.

Regard a vertex $E_{ij}$ as an arrow from the leg with value $j$ to the leg with value $i$. Matched legs carry equality constraints. A merge in the recurrence or a commutator replaces two arrows by one and connects their other legs by a Kronecker delta. A delta closing on itself costs exactly $k$ and leaves an empty circle. To see the component count, retain an extra short identity arrow in place of that delta until after reconnecting. Reconnection exchanges two destinations in an oriented wiring with entries and exits of fixed polarities. One exchange splits a component in two, joins two components or interchanges two terminal segments. Removing the identity arrow then either contracts an edge or records its empty circle. With $r$ surviving total units there have been $h-r$ such exchanges. Initially no one-cycle occurs. Hence for $c_1$ nonempty and $c_0$ empty circles,
\[
 c_1+c_0\le h/2+h-r,\qquad c_1\le r,\qquad c_0\le h-r.
\]
In particular $c_1\le3h/4$. This argument also allows paths consisting solely of a Kronecker delta between external legs. These paths act by the identity on one index.

Along an open path the initial column is fixed by a bra endpoint and the final row by a ket endpoint. Put the total factors in traversal order. The index operator has entries $\sum E_{i_1j}E_{i_2i_1}\cdots E_{i i_{d-1}}$ in row $j$, column $i$ and is a power of the index transpose. On a closed path take reverse traversal order, giving $\operatorname{tr}_{\rm ind} E^d$. This order may be chosen separately on each component. Every adjacent exchange either preserves the graph or gives two terms with fewer units. To bound the count, at each level with $r$ units use one deterministic sorting word of length $\le r^2$ for the chosen order. Keep its sorted term and sum the terms with first commutator at any one exchange, then start a new sorting word only for those reduced terms. This costs at most $(1+2h^2)^{h+1}$ beyond the $h!$ terms from distinct particles.

Independent permutations of the two endpoint lists are unitary. Ordered path operators act on separate index legs and the same representation, so the product norm bound uses no commutation of their total units. Writing $B=2(k+\tau_1+1)$, the cost without the sorting factors is at most
\[
 k^{c_0} N^{c_1} B^{r-c_1}
       \le (1+N/a)^{c_1}6^h a^{h-\beta(h-c_1)}.
\]
Here $k,B/6\le a^{1-\beta}$ and $r+c_0\le h$. The empty representation case has no surviving $h>0$. This gives the graph bound, including its open-index interpretation, with the indicated $(10J)^{12h}$ allowance. In particular a sparse alphabet dimension is never charged for a pair of external endpoints already carried in the Hilbert sums.

\subsection{Simultaneous restrictions and the three singleton sums}\label{exp:list}

We prove the list bound \eqref{nar-list} using the pivot expansion,
the shell restrictions and the insertion arrays in Section~\ref{narrow}.
Every input restriction refers to the same side of the matrix coefficient
as the corresponding output restriction.

\subsubsection{Where the estimates are taken}

Fix a unitary in one of the retained cells, the two marker placements and the side of the pairing. The tested old frame and its orthogonal complement are now fixed, independently on each side. On this side the residual old space is denoted by $Y_0$. The sparse letters range in $S$, and the old letters outside $Y_0$ are called tested. The old input is already restricted to its exact shell $G_R$, including the coarse failure test. All these restrictions are diagonal in the tested frame and independent of $Y_0$ and the odd alphabets. They commute with

\[
\sum_\ell y_{j,\ell}\partial_{y_\ell},\qquad
 \sum_\ell x_\ell\partial_{y_\ell}\quad(x\in Y_0),
\]

where $y\in S$ and $j$ is a late or exceptional early label. The sums range over all the old positions of the placement. These two sums kill the input. The second identity will never be used for a tested $x$.

In the expansion of

\[
\prod_\ell (I-\mathsf B_\ell)T_\ell e^{\mathsf P_\ell}
\]

we retain the ordered external sparse indices in a Hilbert sum. Their normalization here is $a^{-1/2}$ apiece. The first, positive hard product has not yet acted. We distinguish two groups of spatial variables.

\par\noindent$\bullet$ A \emph{fixed assignment} $\alpha$ assigns locations to all groups of operations other than the three special singleton sums below. They are distinct, unmarked, subject to the separate rules on marked positions. Any input test used to reduce the number of choices of $\alpha$ concerns \emph{only tested old coordinates}. It gives a diagonal projection $I_\alpha$. On the output of the full distinct sum at $\alpha$, all required visible failures give a projection $O_\alpha$.
\par\noindent$\bullet$ At this stage we have a vector $V_\alpha$ defined with the three remaining families summed over distinct allowed positions. In particular $O_\alpha V_\alpha=V_\alpha$. This is an identity about the original expression. All later inclusion--exclusion is used only to bound the norm of this vector.

For any uniform estimate $\|V_\alpha\|\le M\|I_\alpha G_R\|$, the precise rule for the count is

\[
\left\|\sum_\alpha V_\alpha\right\|
 \le M \big\|\sum_\alpha O_\alpha\big\|^{1/2}
          \big\|\sum_\alpha I_\alpha\big\|^{1/2}\|G_R\|.          \tag{A.3.1}
\]

This follows by duality and Cauchy on $\sum_\alpha\langle O_\alpha z,V_\alpha\rangle$. On the output we include the common support cutoff of at most $a^{4\delta}$ fresh failures and $a^{120\delta}$ tested failures. The latter includes unmatched coordinates when needed. These cutoffs follow by counting at most $gq+1$ insertions and $z+E$ altered positions in addition to the old failures and marks. On the input use the common shell support cutoff as well. All projections are diagonal in fixed orthonormal occupation bases on their respective sides. Thus the two projection norms in (A.3.1) are bounded separately by multiplying the position counts on a single monomial. For a side with no failure requirement at a given location one uses $a$, the number of old positions. Distinctness can only lower these nonnegative counts. In particular one failure requirement costs at most $a^{.51}$ for that location instead of $a$. A failure requirement on both sides costs at most $a^{120\delta}$. A lone output fresh failure costs at most $a^{1/2+2\delta}$. Restrictions on \emph{fresh input} are handled by removing an insertion, never by these old input counts.

\subsubsection{The exhaustive choices at one unmarked position}

Let $d$ be the number of external variables here. The local term is one of

\[
T\mathsf P^d/d!,\qquad
             -\mathsf B T\mathsf P^{d-1}/(d-1)!\quad(d\ge1),
\]

with $T=I+T^{\rm off}$ and the first term alone for $d=0$. Before these operators, every fresh exponent is zero or one. A zero means precisely a missing coordinate in the insertion record. When using such a zero as a witness, choose a specified one by its color, remove the responsible pair and keep its prescribed odd wedge to put back later. A single color can have at most one such pair at that position. The label choice is counted. The gain per removed pair is at least $a^{-1/2+\theta}$ relative to its appropriate reference scale, apart from the one-time early-list allowance. At a fixed position the entire local external list costs at most $a^{(-1/2+4\delta)d}$, excluding any extra triangular gain. Indeed the indexed map of $h$ successive sparse derivatives has squared norm at most the $h$-th falling factorial of the local sparse occupancy, by summing its adjoint products. Each ordinary creation contributes at most $2a^\beta$ and each restricted creation at most $\sqrt2$. Hilbert sums on different positions tensor, with signs of modulus one.

\textbf{No external variables.} Keep the identity intact. The off-diagonal is possible only if at least one matched fresh letter is absent. If $r\ge2$ are absent, all must be restored, giving $(a^{15\delta}\eta)^r$ and $r$ removed pairs, at one free position. If exactly one is absent, remove its pair. The remainder beyond first order costs $a^{20\delta}\eta^2$. The first-order operator restores that color by differentiation of a residual letter. An unmatched fresh derivative gives an output zero there or vanishes. An old derivative gives the special sum $D$. Other unmatched zeros are allowed. A matched excess cannot be created in this case.

\textbf{At least two external variables.} A final $\mathsf B$ gives a visible fresh excess. With no final $\mathsf B$, an off-diagonal term contributes $a^{15\delta}\eta$. For the identity term, a requested color initially present gives visible excess, and if every requested color was absent choose one as a witness. This covers every possibility, including repeated requests in different sparse indices. For each such position one of the three savings is at least $a^{.49}$. Its net power is at most $.51-d/2+4\delta d$.

\textbf{One external variable, some initial zero.} In $T^{\rm off}\mathsf P$ and $-\mathsf B T^{\rm off}$ one has both the off-diagonal gain and one removed witness. The term $-\mathsf B$ is zero. If the requested color of $\mathsf P$ was present, use a different initial zero as witness and the visible output excess. If absent, $\mathsf P$ restores that color and gives the special sum $H$. In this last case there is \emph{no condition on the other fresh colors}.

\textbf{One external variable, no initial zero.} Here $-\mathsf B T^{\rm off}=0$. On a matched request the identity terms $\mathsf P-\mathsf B$ cancel except at a tested old excess, where there is also a visible doubled fresh output. For an unmatched request the remaining ordinary creation gives only a fresh output failure. This costs at most $a^{6\delta}$ net, and is counted as an unmatched external variable. The remaining term $T^{\rm off}\mathsf P$ can occur only for a matched request. Its remainder beyond first order costs $a^{20\delta}\eta^2$. The linear term transfers the new letter to an unmatched fresh coordinate, giving visible excess, or to an old coordinate. For a tested old recipient its initial occupation is zero, giving an old input requirement, or positive, giving visible old excess. For a residual old recipient one obtains the special sum $E$ with no condition on the old occupancies.

This is the whole unmarked expansion. In particular the only old input requirements for (A.3.1) are a \emph{tested} vacancy or a \emph{tested} excess. For marked old positions $T=I$, $\mathsf B=0$ and each external step has its fixed-position price. The optional early insertion at a marked old position is taken out for its removed-pair gain. At true markers there is no sparse activation, and each late hit costs at most $\sqrt h$ in addition to the removed-pair factor. Choices of these positions are among at most $2g$ places.

\subsubsection{Building the input to the three families}

At a fixed $\alpha$ and fixed choices of colors and designated pair labels, remove the true marker hits, the optional prescribed early marked pair, the pairs at ordinary restorations, the fixed witnesses just used and the pairs in $D,H$ (the pair for $D$ is already an ordinary restoration). Each is removed once. All nonremoved pairs form the remaining array. Apply this array to $I_\alpha G_R$. Denote a missing-coordinate record of this array by $M$, and the corresponding vector by $A_M$. The fresh exponents distinguish $M$ orthogonally and all tested old occupations are still unchanged. All conditions that simply read remaining missing coordinates are diagonal selections here. The assignment of removed pairs to positions is not yet performed.

Use $q_0$ for the exact number of old high positions touched by $M$, without including any removed pairs. In the direct sum over $M$, apply this test together with any restrictions reading only $M$ and the tested old occupations. The insertion-array bounds of Section~\ref{narrow} give the norm bound of the remaining array, with its removed-pair savings, times $a^{-.49q_0}$ on this vector. To spell out the simultaneous use, split $I_\alpha G_R$ orthogonally by the actual set $B$ of old high positions before applying the array. On each $B$ choose one missing coordinate per touched position in a deterministic order and sum over its responsible label. There are at most $(1+Rg(q+1))^{q_0}$ choices of positions, colors and labels. Remove them temporarily. With these choices fixed the original $M$ is recovered from the shortened record by putting back precisely those coordinates. Put their odd wedges back as contractions in norm, after estimating the shorter array. Because the shortening was at specified positions in specified colors the record map is injective for those choices. There is at most a one-time early factor $\sqrt{q+1}$ in this entire argument. Since $R\le a^{110\delta}$, the count is absorbed by the removed-pair savings. Sum squared norms over $B$ while they remain orthogonal, and forget $B$. No later location bound uses recoverability of $B$.

For every resulting $A_M$ the two global annihilations from \S A.3.1 remain valid. The sparse-to-early or sparse-to-late and sparse-to-residual-old operators graded-commute with the inserted odd wedges, since they differentiate only sparse letters. They commute with every restriction just imposed. No fixed-position derivative, triangular term or hard term has yet been applied. In particular these are identities \emph{per remaining record}, after testing $q_0$.

\subsubsection{Ordering the remaining sums}

On each $M$, the factors at the variable positions are precisely

\[
D_\ell=c\,y_{j,\ell}\partial_{x_\ell},\qquad
 H_\ell=y_{j,\ell}\partial_{y_\ell},\qquad
 E_\ell=c'\,x_\ell\partial_{y_\ell}.
\]

Here $x$ in $D$ is any old coordinate, $x$ in $E$ lies in $Y_0$, and $|c|,|c'|\le2a^{5\delta}\eta$ are independent of $\ell$. In $D$ one removed letter has been restored from a matched zero and in $H$ the requested absent letter has been recreated, both with normalized creation coefficient one. For $E$ the double creation and subsequent removal contribute two. Thus on these positions the fresh exponents of the answer are exactly those of $M$.

Their allowed sets exclude the marked positions and every other fixed group position. For $D$ all matched colors must be present in $M$ there, including the removed one. For $H$ only the requested color must be present in $M$ there. For $E$ every fresh color must be present in $M$ there. These conditions ensure that another pair in the same color was not already inserted there. They depend on $M$ and $\alpha$ alone. Each excluded set has size at most $a^{5\delta}$, counting $gq+1$ possible remaining omissions and the fixed positions. The further constraint is just pairwise distinctness of these variable positions. Every assignment satisfying these rules restores exactly the operations previously expanded, with zero contributions allowed when a repeated odd wedge or absent derivative kills the term.

The global exterior algebra permits moving all fixed-position operators to the left and putting the $D$ operators left of the $H,E$ operators. Operators at different positions graded-commute. The sign of this reordering depends only on the chosen order of labeled operations and their parities, not on the locations. In particular no sign depending on an ordering of the chosen positions is introduced. Keep that fixed algebraic order for the following inclusion--exclusion, also on the collision terms.

For $r$ variable positions use the partition formula for distinctness. A block of size $d$ imposes one common position in the intersection of its allowed sets, with coefficient $(-1)^{d-1}(d-1)!$. The total absolute coefficient over the partitions is $r!$ by the cycle count of permutations. Within the $H,E$ family the operators graded-commute even at a repeated position, since all derivatives are sparse and none of the creations are sparse. This allows every singleton $H,E$ block to act first. Their allowed sums can \emph{all} be replaced by the negatives of their excluded sums. Indeed expand each as global minus excluded. In every term with a global factor, commute that global through all other $H,E$ factors to the input, where it kills $A_M$. No commutation through a $D$ is used. Similarly the $D$ operators anticommute among themselves, so singleton $D$ blocks can be put last. At a mixed nonsingleton block use its given order, with all the $D$ factors to the left. Do not commute a $D$ past an $E$ at a collision.

The prices now follow with the Hilbert sum over sparse labels retained. Each factor, including its scalar, removed-pair gain where applicable and external normalization where applicable, has fixed-position norm cost at most $a^{-1+50\delta+\theta}$. Indeed $D$ uses a removed pair and $\eta$, $H$ uses a removed pair and $a^{-1/2}$, and $E$ uses $\eta$ and $a^{-1/2}$. The local degree after auxiliary collisions is at most $a^{2\beta}+2gq+2J+2\le a^{4\delta}$, sufficient for all the local operator bounds by the same falling factorial estimate as in \S A.3.2. A nonsingleton block costs at most $a$ locations. A singleton $H,E$ block costs at most $a^{5\delta}$ locations. For a singleton $D$ block, on any allowed set $I$,

\[
\left\{\left(\sum_{\ell\in I}y_{j,\ell}\partial_{x_\ell}\right)^*,
              \sum_{\ell\in I}y_{j,\ell}\partial_{x_\ell}\right\}
       =\sum_{\ell\in I}(N_{x,\ell}+N_{j,\ell}).
\]

This follows by the ordinary and exterior one-letter relations, the cross-position terms canceling. Its norm cost before scalars and gains is at most $\sqrt{a(1+a^{4\delta})}$. The saving is therefore at least $a^{.48}$ per variable factor even including common-position choices, before the factorial and discrete choices.

These operations do not require summing the norms of the individual $M$ by triangle. On each $M$ they preserve that fresh record, so their norm on the direct sum is bounded by the largest bound just obtained. Now put back the prescribed wedges and all the fixed-position maps, including their local fresh projections. At a fixed assignment their dependence on the incoming record is exactly a local projection by the incoming fresh occupancies, followed by the indicated local maps. Any extra selection of records, including which missing coordinate witnessed a case, was made earlier. Thus these are ordinary maps on the direct sum, even though their outputs may no longer distinguish the record. The Hilbert sums over their additional sparse indices are bounded by the same local estimates. This proves the estimate $M\|I_\alpha G_R\|$ needed in (A.3.1), with $M$ there denoting the common bound.

\subsubsection{Summing and passing the support forward}

Apply (A.3.1) on the \emph{distinct} vectors. In particular an inclusion--exclusion collision may alter a coordinate at a fixed position, but its individual output support has not been used. The sums over discrete choices other than positions have costs bounded by $a^{10^4\delta(E+z+u_0+e_*)}$ up to the one-time early allowance. To see this, ordered groups, partitions, colors, marked labels, and coordinates for a first-order residual direction require boundedly many choices per counted operation from sets of cardinality at most $a^{5\delta}$. More explicitly the number of operations being prescribed is at most $3E+2z+2u_0+2e_*$. A grouping of labeled operations and an order within groups cost at most the square of the factorial of that bound. The M\"obius coefficient sum adds at most one more factorial. Each operation can be assigned its status, its color, a witness label where needed, and a residual coordinate in at most $a^{30\delta}$ ways eventually. Unassigned insertion labels and the sparse-letter indices are not counted here. They are included in the Hilbert estimates. Any early factor $\sqrt{q+1}$ is within $a^{.0001\theta}$.

Thus every hit, prescribed early marked pair, marked activation, remaining touched position and ordinary restoration gains at least $a^{-.40}$ in norm. Every unmarked matched activation gains at least $a^{-.08}$ in norm, since even the two-activation case in \S A.3.2 gives more than $.2$ per activation in exponent. Each unmatched activation may instead be charged $a^{.001}$. This gives exactly \eqref{nar-list}, including when a marked activation is unmatched. With no charges and a main list there is no extra allowance.

Finally, on the original vectors an old high away from the one-sided markers, positions of ordinary restorations and activation positions remains a full flag unless touched by $M$. The only omitted coordinates outside $M$ were at the just enumerated positions or true markers. A matched excess can only occur at an activation position. Thus the lower bound $f_0\ge R-u-z-q_0-E$ and the upper bounds of Section~\ref{narrow} hold after all sums. These assertions use the actual distinct expressions, with the same fixed angular frame as the positive norm estimates.

\subsection{The simultaneous contraction at fixed positions}\label{exp:contract}

We now return to the original sums over distinct assignments after
the three families have been evaluated. No inclusion--exclusion terms
remain. We first keep all positions fixed and only then sum their costs.

\subsubsection{The operator remaining after the insertions}

Fix the two placements, angular matrix, ordered colors, old shells and all the external and flag counts of Section~\ref{narrow}. Here $X_\pm$ are the two actual outside vectors \emph{before} the positive hard product. They include their ordered external sparse indices in the Hilbert norm, with external degrees $E_\pm$ and unmatched counts $n_\pm$. We use unnormalized activation coefficients on $X_\pm$ so the factor $a^{-1/2}$ in \eqref{nar-list} will appear below exactly once. Let $\mathcal M$ denote the product of the available marked bounds and the unmarked norm bound from the angular estimate, using two on a full cell.

At an unmarked position let $A_\pm$ be the respective admission projections onto all fresh exponents one and no tested excess on the corresponding side. A hard creation $b_c^*$ uses a matched color, is zero off $A_\pm$, and on that projection raises the color exponent from one to two with coefficient $\sqrt2$. For the position operator $M_i$ we keep its ordinary middle action at whatever ordinary degree occurs. It is identity on the exterior data. Such a convention is possible before restriction to total degree, by direct sum over the ordinary degrees. The degree bounds used in the middle estimates remain valid with an additional unit of degree.

Write $R=I+2(\sum_{c\le l}u_{ci}v_{cj})_{ij}$ with the exterior indices of Section~\ref{narrow}. Between the two hard factors at each position insert the identity obtained by expanding the identity matrix as $R+(I-R)$ on the sparse exterior algebra. Its proof on a simple wedge is to expand the exterior action of $R+(I-R)$. Select $q_i$ factors on which $I-R$ acts, contract them on the input in their chosen order, apply $R$ to the other factors and put the selected ones back on the output. The reversal of derivative order gives the wedge sign. Summing over orders divides by $q_i!$. This is a polynomial identity over the even part of the exterior algebra and holds \emph{before} applying $\mathcal C_J$.

Use indicators $b_i,c_i$ for an actual bra or ket hard step, each zero or one. The two indexed derivative counts are

\[
r_i=q_i+b_i,\qquad s_i=q_i+c_i.
\]

The additional variables in this expansion are all matched pairs, since $(I-R)_{hj}=-2\sum_{c\le l}u_{ch}v_{cj}$. Each actual hard step gives one matched variable. Put

\[
E=E_++E_-,\qquad d=\sum_i(r_i+s_i),\qquad
 p=E_++\sum_i r_i=E_-+\sum_i s_i=(E+d)/2 .
\]

Only equal numbers of variables on the two sides survive, with $p\le J$. The contraction on the remaining positions is the single global $\Gamma(R)$ since the sparse algebra is the exterior direct sum over the positions. All exterior reordering signs for a fixed word order are determined by the degrees of the operators. Using globally anticommuting derivatives leaves their wedge signs inside the corresponding vectors. In particular no sign depending on the numerical value of a sparse index is extracted outside its indexed derivative.

At a marked position one of the two vectors has no sparse letter, and both hard steps are disallowed. There is no $q_i>0$ term. The central $\Gamma_i(R)$ preserves sparse degree there, forcing the opposite sparse degree to be zero as well. Projecting to degree zero on that position commutes with the sparse group. This retains the marked norm estimates from Section~\ref{narrow}, including restrictions on degrees and odd words at those positions.

\subsubsection{The indexed norm and local cancellation}

For prescribed distinct positions and word orders the indexed derivatives define two maps $\mathcal D_\pm$ from $X_\pm$ into the physical spaces with $p$ exposed sparse indices on each side. For arbitrary diagonal restrictions $P_\pm$ reading the ordinary occupations,

\[
\|\mathcal D_+P_+X_+\|\le a^{\beta\sum r_i}\|P_+X_+\|,\qquad
 \|\mathcal D_-P_-X_-\|\le a^{\beta\sum s_i}\|P_-X_-\| .       \tag{A.4.A}
\]

Indeed the sum over all ordered sparse labels of the adjoint products at a position is the falling factorial of the local sparse occupancy. This is diagonal and bounded by $(a^{2\beta})^{r_i}$ or its ket analogue. The same estimate holds on arbitrary linear combinations and with the previously exposed indices as spectators. Derivatives at distinct positions tensor in squared norm.

The resulting sparse types are contained in $\nu$ and have size $L-p$. For each sparse derivative this is dual defining branching on the polynomial components. Fixing its position and individual index chooses a vector in that sum of types. Multiplications and tests in ordinary letters commute with the sparse group. Consequently the bound for the contraction of $\Gamma(R)$ on the $p$ exposed indices applies to the two vectors in (A.4.A). It is an \emph{operator norm}, so there is no further count of the sparse alphabet or of particle labels. Namely for $p>0$ the norm bound is

\[
|e^{-z\mu_l}|\,a^{-p}J^{100p}.                 \tag{A.4.B}
\]

The unmatched factors $a^{-.23(n_++n_-)}$ are separate. When $p=0$ use the scalar contraction for zero external indices. In either case the operator between the indexed vectors commutes with the remaining ordinary middle, and acting with it preserves all ordinary support restrictions. By direct sums over ordinary degrees and sparse isotypic spaces its norm multiplies the available compressed norm bound on that middle. This use of (A.4.B) takes place before summing any chosen positions.

For $r_i=s_i=1$ two terms have exactly the same exposed sparse indices and derivative orders. One has $q_i=1$ and no hard step, and the other has $q_i=0$ and two hard steps. In the latter the exterior product is $u\,y^\dagger\Gamma_i(R)\partial_y v$ with even ordinary operators suppressed. Moving $v$ to $u$ crosses two odd operators and preserving their order leaves a plus sign. The former term has $(I-R)_{hj}=-2\sum_c u_{ch}v_{cj}$. Thus the common derivative pair sandwiches the ordinary factor

\[
b_\alpha M_i b_\lambda^* -
                            2{\bf1}_{\alpha=\lambda}M_i .       \tag{A.4.C}
\]

This equality is in the exterior algebra before any ordering with factors on other positions, and before truncation. Either choice has the same local bidegree, so cancellation is preserved by $\mathcal C_J$.

On $A_+,A_-$ both terms of (A.4.C) have the same leading operator when the colors agree, and the first term has zero leading operator otherwise. In fact the comparison unitary $\Gamma(U_0)$ fixes every matched coordinate, hence its matrix element between two doubled sectors is zero for different colors and is exactly the matrix element on the undoubled sectors for identical colors, after removing the two $\sqrt2$ factors. This compares two ordinary degrees. No assertion is made that $\Gamma(U_0)$ preserves $A_\pm$. Use the Schur complement estimate of Section~\ref{narrow} on the doubled sector of ordinary degree one higher as well. Its correction is second order and $\|\Gamma_m(U)-\Gamma_m(U_0)\|\le m\|U-U_0\|$ for $m\le a^{2\beta}+1$ by telescoping the tensor power. The middle thus differs from the common comparison unitary on both sectors by at most $O(a^{15\delta}\eta)$, so the sandwich of (A.4.C) has this bound. Off either admission projection the first term vanishes. The other term is then an ordinary middle acting between the specified admission statuses.

\subsubsection{Combining support, positions and powers}

At a position with an actual hard step the corresponding side is admitted, hence unflagged before the step. If there is no hard step on the other side, its matched tuple must be abnormal for a nonzero transition, since the ordinary middle preserves the matched normal and abnormal sectors separately. Therefore neither side can have a \emph{full} flag at a position being taken out of the middle for a hard step. This applies also to (A.4.C) when both sides are admitted. Removing those positions can only decrease the upper exponent

\[
.0001(s+s')-.01(f_0+f'_0)+.02(z_0+z'_0)
\]

of the remaining unmarked product. To use this observation, prescribe the local flag statuses of the positions being removed at a constant cost per position. Retain all ordinary middle factors at positions with no hard step, including (A.4.C) off admission. On the remaining positions the normal pattern can be resolved by the same orthogonal decomposition as in the angular estimate, since it is invariant under the middle. All counts in this paragraph are ordinary support restrictions on the two original $X_\pm$. They commute with the sparse derivatives in (A.4.A) and with the matrix in (A.4.B). The bounds thus use exactly $\mathcal M$ besides any displayed local gains and absolute constants to the power $d$.

For fixed local status choices let $P_{\alpha,\pm}$ denote the required ordinary projections at the positions in assignment $\alpha$. If the local gains on a given class are uniform, the remaining sum has the bound

\[
\sum_\alpha\|P_{\alpha,+}X_+\|\,\|P_{\alpha,-}X_-\|
 \le \|\sum_\alpha P_{\alpha,+}\|^{1/2}
       \|\sum_\alpha P_{\alpha,-}\|^{1/2}\|X_+\|\|X_-\| .        \tag{A.4.D}
\]

We include the common support restrictions on both sides. On each side the sum is diagonal. On a monomial each location has at most $b\le2a$ choices, at most $a^{4\delta}$ if matched abnormality is required, or at most $a^{120\delta}+a^{4\delta}$ if admission fails. Products of these counts suffice by dropping distinctness only in the \emph{nonnegative} counts in (A.4.D). The square roots of the two counts multiply. We use $a^{-E/2}$ globally and $a^{-(r_i+s_i)/2}$ per position, exactly $a^{-p}$ from (A.4.B).

\par\noindent$\bullet$ For $r_i+s_i\ge3$ the unrestricted remaining cost at that position is $2a^{1-(1/2-\beta)(r_i+s_i)}$.
\par\noindent$\bullet$ For $r_i=s_i=1$ with both sides admitted, use (A.4.C) with the unrestricted price $2a$ for the position and $a^{-1+2\beta}$ from (A.4.A) and (A.4.B). The result is at most $a^{-.4}$ for large $a$. When a side fails admission, the position price is at most $(2a(a^{120\delta}+a^{4\delta}))^{1/2}$. This again gives at most $a^{-.4}$ after normalization. There is no other pattern of total degree two.
\par\noindent$\bullet$ At $r_i+s_i=1$ there is one hard step. The other side has a matched abnormality as proved above. This gives at most $(2a\,a^{4\delta})^{1/2}$ for the assignment price. If that side has no matched excess, its matched tuple cannot agree with the doubled tuple, so the comparison unitary gives zero, saving $O(a^{15\delta}\eta)$ on the transition. The remaining cost after $a^{-1/2+\beta}$ is again below $a^{-.4}$. A matched excess of a different color also gives zero comparison. Even counting all matched excesses, the cost after normalization is at most $a^{4\delta}$ including constants. These exceptional positions number at most $E$, because the opposite distinct-assignment vector has at most its own original external count of positions with matched excess.

This list exhausts all nonempty patterns. In particular there is no restriction asking for a visible failure of a vector after a derivative or a rotation. The restrictions used in (A.4.D) are on the ordinary tuples \emph{before} both.

\subsubsection{Summation}

If $w$ counts the exceptional single steps, $w\le\min(d,E)$, the product of the above prices is at most $a^{4\delta w-.12(d-w)}$. Remaining local pattern and order counts, colors and constants are at most $J^{30d}$. Indeed there are at most $d\le2J$ positions, each with an integer order, two bits and a bounded choice of statuses, at most $d$ matched color choices of size $g\le J$, and reordering the two exposed lists costs at most $(2J)!$ if $d=2J$ or $(2J)^d$ by specifying positions for just the new indices. No additional sparse labels are enumerated. With (A.4.B) the total extra count is bounded by $J^{150(d+E)}$. For large $a$ this is at most $a^{\delta(d+E)}$. Thus the sum over $d$ is $O(a^{2000\delta E})$ by summing a geometric series in $(d-E)_+$ and allowing the first $E+1$ terms. Restoring the scales gives

\[
O(1)\,|e^{-z\mu_l}|\,a^{-E/2-.23(n_++n_-)}
       a^{2000\delta E}\mathcal M\|X_+\|\|X_-\|,
\]

as required for the signed estimate of Section~\ref{narrow}. When $E=0$, the $d>0$ terms are smaller by a fixed power since $w=0$. The $d=0$ term has the stated leading value by the identity-plus-error estimate for the single global $\Gamma(R)$. If there are no matched colors, only $d=0$ can occur, including on the empty sparse algebra.

\section{The finite cofactor comparison}\label{app:cofactor}
\begin{lemma}\label{cofactor} Let $\lambda\vdash ab$ have at most $a$ rows. In either of the cases $g=b-a=1$ with $\lambda_a\ge3$, or $g=2$ with $a\ge5$ and $\lambda_a\ge5$, we have $[s_\lambda]h_b[h_a]\ge[s_\lambda]h_a[h_b]$.

\end{lemma}
\begin{proof}

Use $s=\lambda_a$ at gap one and $s=5$ at gap two. Put $d=b-s$, $\mu=\lambda-(s^a)$, $N=ad$, $L=N+s$, $m=N-d$, $r=a-d-1$. At gap one $r=s-2\ge1$. At gap two $d=a-3\ge2$ and $r=2$. If $d=0$ at gap one the only partition is a rectangle, with source zero unless $b$ is even. In that case the scalar highest copy of $\operatorname{Sym}^b$ after complementing in width $b$ is the product of the $b$ entries of the single top row, a target vector of the right weight and symmetry. Assume $d>0$.

Cauchy and determinant shift express the source as the dimension of
\[
 B=(S_\mu U^*)_{(-d)^a}^{\operatorname{sgn}^s},\qquad U=\mathbb C^a .
\]
After complementing in width $L$ the target counts highest polynomials of row shape $(L^g,\theta)$ with $\theta=(N-\mu_a,\ldots,N-\mu_1)$, degree $L-a=m+g$ in each of $b$ columns and permutation character $\operatorname{sgn}^L$. Use $g$ upper rows $H$ and $a$ lower rows $Y$. Label the final $g$ columns by roots $z_1,\ldots,z_g$. Put $P_i=\partial_{Y_i}\det\binom{Y}{H}$. Each lower cofactor omits column $i$ and is linear in every other column, transforms by $\det\otimes U^*$ on the lower rows, by determinant on the upper ones and gains one sign under column permutation. It is invariant under adding upper rows to lower rows. Choose an equivariant surjection $p:(U^*)^{\otimes N}\to S_\mu U^*$.

Choose arbitrary, possibly overlapping, $(d+1)$-sets $S_1,\ldots,S_g\subset[a]$. In the projected tensor of $N$ cofactors use $d+1$ copies of each root and $d-\#\{j:i\in S_j\}$ copies of each ordinary column $i$, in arbitrary order. These counts are nonnegative. If $\Delta$ is the top minor on the roots, let $\Delta_{j,i}$ be the same minor with column $z_j$ replaced by $i$. Multiply by
\[
                   \Delta^{s-gr}\prod_{j=1}^g\prod_{i\notin S_j}\Delta_{j,i}.
\]
The exponent is two at gap one and one at gap two. The marker has degree $s-r=g+1$ at each root and degree $g-\#\{j:i\in S_j\}$ at each ordinary column. Thus the required degrees hold. The row transformations and upper invariance give the claimed type upon taking a lower highest coordinate. Average with $\operatorname{sgn}^L$ on columns.

Evaluate at $Y_{z_j}=0$, $H_{z_j}=e_j$ and an invertible ordinary lower matrix $X=(Y_1,\ldots,Y_a)$. Extract the coefficient of $\prod_{j\le g,i\le a}H_{ji}$. Every permutation moving a root to an ordinary column vanishes since that block of marker degree $g+1$ cannot contribute to degree $g$. At the identity,
\[
 P_i=\det(X)e^i X^{-1},\qquad P_{z_j}=-\sum_i H_{ji}P_i.
\]
The marker is the product of the $H_{ji}$ with $i\notin S_j$. Hence the places labeled by each root must be filled by an independent bijection to $S_j$. In the stabilizer the ordinary character is $\operatorname{sgn}^{L-N}=\operatorname{sgn}^s$. A permutation of roots permutes the upper coordinates, preserving the extracted coefficient, and gives the additional marker sign to power $s$ which cancels this character on roots. Thus up to the nonzero scalar $(-1)^{g(d+1)}/\binom bg$ the extracted vector polynomial is
\[
 \det(X)^N \rho_{S_\mu U^*}(X)
 \operatorname{Av}^{\operatorname{sgn}^s}_{S_a}
       \sum_{\text{fillings }\alpha}
               p(e^{\alpha_1}\otimes\cdots\otimes e^{\alpha_N}).
\]
A highest coordinate detects any nonzero vector in this formula by irreducibility and variation of $X$. Therefore it suffices to show the averaged coefficients span $B$.

If the span fails, extend a nonzero annihilator by its weight and signed projections and $p$. This gives a nonzero tensor of slot type $\mu$ in $U^{\otimes N}$ of equal weight $d$ and permutation character $\operatorname{sgn}^s$. With coefficients $c_\alpha$ encode it as $f=\sum c_\alpha\prod_{j=1}^N x_{\alpha_j,j}$ in $a$ independent vector variables $X_i\in\mathbb C^N$. Write $E_{ij}=X_i\cdot\partial_{X_j}$ and $D_{Z,S}=\prod_{i\in S}(Z\cdot\partial_{X_i})$ for a new receiver $Z$. The missing span gives
\begin{equation}\label{eq:cofactor-missing}
                     \prod_{j=1}^g D_{Z_j,S_j} f=0
\end{equation}
for all the chosen sets. Indeed the coefficient at each prescribed list of receiver places and other ordinary labels is precisely the sum over those bijections, even for overlapping donors. A slot contributing to two receivers supplies different letter positions.

\topic{The transfer calculation}

Transferring one unit from a donor to a receiver is injective on fixed degrees when the donor has higher degree, by the two-slot $\mathfrak{sl}_2$ strings. At equality, if the forward transfer kills a vector then the reverse kills it too, also by the strings. In particular if $D_{Z,S}f=0$ for all $(d+1)$-sets, pick a $d$-set avoiding two prescribed distinct slots $i,j$. The first $d$ transfers to the empty $Z$ are injective, leaving receiver degree $d$. Either extra transfer kills the result, and the reverse from $Z$ to $i$ kills it as well. Commuting the latter with the transfer from $j$ to $Z$ gives $E_{ij}$. This root commutes with the initial $d$ transfers, which remain injective after changing the two untouched degrees. Thus all $E_{ij}f$ vanish and the slot type is $(d^a)$. This settles $g=1$, since $\mu_a=0$ there.

At gap two fix $S$ and put $f_S=D_{Z,S}f$. It has two high slots of degree $d$ outside $S$ and $d+1$ lows of degree $d-1$. For every high $i$ and low $j$,
\begin{equation}\label{eq:cofactor-high}
                              E_{ij} f_S=0 .
\end{equation}
Indeed transfer $d-1$ other lows and then the other high to the empty second receiver $W$. This is injective step by step. Both extra transfers from $i,j$ now kill the result by \eqref{eq:cofactor-missing}, and the high $i$ is at equality. Use the preceding reverse-transfer commutator again.

If $d$ is even, fix distinct $i,j$, put $h=E_{ij} f$, $I=[a]\setminus\{i,j\}$ of size $d+1$. For every $d$-set $C\subset I$, \eqref{eq:cofactor-high} with $S=C\cup\{j\}$ says $D_{Z,C\cup\{j\}}h=0$, since the first transfers commute with $E_{ij}$. For any distinct $u,v\in I$ transfer first $j$, which has degree $d-1>0$, then the $d-1$ members of $I\setminus\{u,v\}$. These transfers are injective. Both remaining transfers kill the result and are at equality. The commutator gives $E_{uv}h=0$ for every such pair, so $h$ transforms by $\det^d$ on $I$. But it alternates on $I$ since $s=5$. Thus $h=0$. All roots on $f$ now vanish, also inconsistent with alternation since $d$ is even.

If $d$ is odd, use the high and low groups on $f_S$ directly, taking $Z$ as spectator. In any irreducible slot type $\xi$, the joint kernel in \eqref{eq:cofactor-high} is the parabolic top of type $\xi_{1:2}$ on the high slots and $\xi_{3:a}$ on the lows. Indeed the kernel is stable under both groups and each of its block highest vectors is a full highest vector when the high slots are ordered first. Thus the high type must be $(d+c,d-c)$ with $c\ge0$, and the low type has width at most $d-c$ and average $d-1$, so $c\le1$. The balanced high line transforms by $\operatorname{sgn}^{d-c}$, by writing the representation as $\det^{d-c}\operatorname{Sym}^{2c}$. The highs alternate because $s=5$, so $c=0$. Complement the low type inside width $d$ on $d+1$ slots. The equal degrees become one and the alternating character becomes trivial because $d$ is odd. At weight one per slot the permutation representation is the Specht module of the complementary shape by ordinary multilinear Schur--Weyl duality. A trivial vector would require a row of length $d+1$, impossible in width $d$. Hence $f_S=0$.

This holds for every $S$, so the two untouched slots in the first transfer calculation force $f$ to have type $(d^a)$. The only remaining shape is the rectangle $\lambda=(b^a)$ with $a,b$ even. The source then has dimension one. A nonzero real highest polynomial of type $\lambda/2$ at content $(a/2)^b$ exists by the tableau dominance criterion, since every partition of this total size with at most $b$ rows dominates the balanced content. Squaring and averaging over column permutations gives a nonzero target highest vector, by nonnegativity on real inputs. This handles the whole exceptional label separately and completes both claims.\qedhere
\end{proof}

\section{A second way to add the whole block}\label{block}

For small displacement we propose adding all markers at once,
even at equal degrees. One must check that projection to the
required rectangle remains injective after symmetrization.

Use the initial data of Section~\ref{long} with $r_*=g-i\ge1$ and make the same $q$ removals. Adjoin all $r_*$ markers at once with weights $(0,w)$. In full type $(\alpha,\Lambda_g)$ the old multiplicity is preserved by unique Pieri removal of each full strip, using naturality of the core quotient. The marker group has total degree $r_*w$ in types of width at most $w$, hence acts by $\det^w$. Its permutation character is already $\chi$.

\subsection{A projected transfer for a rectangle}\label{sec:rectprojection}
On the free lower positions take an invariant metric. For the marker set $A$ and a disjoint set $J$, project onto the kernel of
\[
          \mathcal L=\sum_{v\in A,j\in J} E_{jv}E_{vj}.
\]
Assume $w\to\infty$. Start with marker weights all $w$, do $o(w)$ transfers from markers to positions outside $A\cup J$, and assume both the total on $J$ and every recipient degree are $o(w)$. The product followed by projection is injective.

Indeed the complement of the kernel is the sum of the images of $E_{jv}$ and is preserved by all the transfers, so we may insert projections between steps. The starting space lies in the kernel by the width bound. For a type $\sigma$ on $A\cup J$ and restricted types $\nu,\mu'$ on the two groups, the eigenvalue of $2\mathcal L$ is
\[
 C_n(\sigma)-C_n((\nu,\mu')),\qquad
 C_n(\theta)=\sum_j\theta_j(\theta_j+n+1-2j),\qquad n=|A|+|J|.
\]
This follows by expanding the Casimir and commuting the cross terms. If $J$ is empty the projection is the identity. Otherwise $\nu_{r_*}\ge w-o(w)$, while $\mu'_1=o(w)$, so the concatenation is decreasing. It is a weight and thus dominated by $\sigma$. Equality of partial sums at $r_*$ forces the first $r_*$ rows to be $\nu$ by containment and the remaining skew to be straight of shape $\mu'$. Otherwise summation by parts gives at least $\sigma_{r_*}-\sigma_{r_*+1}+\nu_{r_*}-\mu'_1+2$ for the difference. Thus the positive spectrum of $\mathcal L$ is at least $w/3$ eventually.

For a unit vector $v_0$ in the kernel with weights $n_j$, a step $E_{uv}$ has squared norm at least $n_v-n_u\sim w$ on this vector. Its $\mathcal L$ energy by commutation is
\[
      \sum_{j\in J}\|E_{uj}v_0\|^2
              \le (n_u+1)\sum_{j\in J}n_j=o(w^2),
\]
using two-letter strings. Thus projection loses only $o(w)$ in squared norm. This gives the assertion. The same projection annihilates a competing product supplying any member of $J$ from a marker.

\topic{Simultaneous dense transfer}
Choose $t$ as in Section~\ref{den} with at most $t-q-\epsilon-r_*$ old occurrences. Use the same $e_l$ and $U$ with
\[
    d'=d-r_*(q+\epsilon)-\sum_l(e_l-g_l),
\]
excluding $d'+r_*,e_q+r_*$ from the fillers. From the donor give $e_l-g_l$ upper and $e_l-g_l+r_*$ lower units to each removed slot, and $q+\epsilon$ upper units to each marker. Each member of $U$ gives one upper unit to \emph{every} marker. Start with the degree $t$ class. While using it each outgoing transfer starts at degree at least $t-r_*+1$ and the receiving degree is at most $t-r_*-1$ by the extra slack. The other suppliers stay above $t$. The markers are now exactly the class of degree $t$.

From each marker give one lower unit to each of the $M-|U|$ unchanged high positions. The projection estimate in Section~\ref{sec:rectprojection} applies with $J$ equal to $U$, donor and removed positions. The number of transfers is $O(a^{.999}L^2)=o(w)$ and the other bounds are those of Section~\ref{den}. Products are symmetric in the markers, preserving $\chi$. The same averaging and projection on the remaining high classes distinguish the orbits of $J$. Each marker retains $m+t+p$ lower units. Complete one lower transfer from each marker to each low position on the incidence quotient by the same gap estimate, now with every intermediate charge in $[c,p]$. The product on the quotient is equivariant in both the markers and low positions. Reversing $U$ now adds $r_*$ units. The same count and reservation checks hold.

\topic{Simultaneous sparse transfer}
At a vacant interval $[l,l+r_*]$ as before, the donor supplies $q+\epsilon$ upper units to each marker and $r_*$ lower units to each removed position. Each of the $B'$ positions above the interval supplies $r_*$ upper units to the first removed slot. Each marker then supplies $B'$ lower units to that slot and one to every ordinary high slot below $l$. The marker retains $w-M=m+q+\epsilon+p$ lower units, so each can complete all low transfers. All are injections since $K+r_*B'=o(l)$ and $l=o(d)$. Now balance the donor, markers and removed positions as in Section~\ref{chain}. Their upper sum is $d+\sum g_j+r_*B'\sim d$ and every position except the donor has degree $o(d/q)$, giving both majorizations and the same counting margins. This avoids splitting a repeated small class.

With the rank and area bounds of Theorem~\ref{new}, this gives
the single-marker test of Section~\ref{far} for $o(w)$ transfers
and degrees $o(w)$. Section~\ref{rotation} still requires its radial estimates.

\subsection{A single distinguished position}
Suppose $b=a+1$,
$w=b+k$, $2\le k=o(\log a/\log\log a)$ and
$\lambda=(w^a)+(\alpha,0,-\beta_{\rm rev})$. Assume
\[
 N=|\alpha|\le Ca,\quad r=\ell\alpha=o(a),\quad\alpha_1=o(a),
 \quad a-r-\ell\beta\ge a/(\log a)^5,\quad\beta_1\le w .
\]
On the support of a unit highest input $P$ assume all pairs of degrees
$d_i,d_i+k$ are at most $a^{o(1)}$. Pad the second alphabet to
$s=a-r-\lfloor a/(2\log^5 a)\rfloor$ and add the new letter $z$.
Multiply $P$ by $z_0^{k+1}\prod_{i=1}^a z_i/\sqrt{(k+1)!}$
and average the $b$ placements with character $\sgn^w$ and
normalization $b^{-1/2}$. Pair the old lower type with its
complement in $(w^s)$ and project onto $\det^w$ in $s+1$
dimensions. Call the result $f$. Let $\mathcal P$ project onto
harmonics for contractions summed over $0,\ldots,a$ only, excluding
the auxiliary columns. We propose, uniformly for unit inputs,
\[
 f\ne0,\qquad \|\mathcal P f\|^2/\|f\|^2=e^{-N/(2a)}+o(1).
\]
If the degree bound holds for all inputs, this estimate would give $T\ge S$.
For $N/a\to\gamma>0$ we expect a Poisson limit of mean $\gamma/2$ for
$\mathcal D^*\mathcal D/(2a)$ in $f$, where $\mathcal D$ is the mixed
contraction. This requires uniform angular bounds on the iterates.
To recover the atom at zero one must also control small positive eigenvalues.

\end{document}